\documentclass[11pt,reqno]{amsart}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{microtype}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{pdftitle={Hastings's (2011) 2D Thermal Triviality Question Reduces to a Single Corner Inequality}, pdfauthor={Dave Goel}}
\usepackage[nameinlink,noabbrev]{cleveref}

\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{assumption}[theorem]{Assumption}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Tr}{\operatorname{Tr}}

\newcommand{\Id}{I}
\newcommand{\Sep}{\mathrm{SEP}}
\newcommand{\Herm}{\operatorname{Herm}}
\newcommand{\ad}{\operatorname{ad}}

\newcommand{\dist}{\operatorname{dist}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\diam}{\operatorname{diam}}

\newcommand{\poly}{\operatorname{poly}}
\newcommand{\polylog}{\operatorname{polylog}}
\newcommand{\ket}[1]{\lvert #1 \rangle}

\newcommand{\braket}[2]{\langle #1 \vert #2 \rangle}
\newcommand{\ketbra}[2]{\lvert #1 \rangle\langle #2 \rvert}
\newcommand{\norm}[1]{\left\lVert #1 \right\rVert}
\newcommand{\opnorm}[1]{\left\lVert #1 \right\rVert}
\newcommand{\trnorm}[1]{\left\lVert #1 \right\rVert_{1}}
\newcommand{\hsnorm}[1]{\left\lVert #1 \right\rVert_{2}}
\newcommand{\abs}[1]{\left\lvert #1 \right\rvert}

\newcommand{\R}{\mathbb{R}}

\newcommand{\Z}{\mathbb{Z}}

\newcommand{\cH}{\mathcal{H}}
\newcommand{\cB}{\mathcal{B}}

\newcommand{\cR}{\mathcal{R}}

\newcommand{\eps}{\varepsilon}
\newcommand{\dd}{\,\mathrm{d}}

\title[2D thermal triviality reduces to a corner inequality]{Hastings's (2011) 2D Thermal Triviality Question Reduces to a Single Corner Inequality}
\author{Dave Goel}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$First version: December 18, 2026.\footnotemark[1]\quad This version: December 18, 2026.
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
Hastings proved that every two-dimensional finite-range commuting quantum spin Hamiltonian has a thermally trivial Gibbs state at every nonzero temperature $T > 0$---meaning it is close in trace norm to a classical mixture of states prepared by polylogarithmic-range local quantum circuits from product states---and raised the open question of what happens for arbitrary noncommuting two-dimensional Hamiltonians. We do not resolve this question in full generality. We prove a \emph{global two-dimensional reduction theorem}: $(\polylog(n/\eps), \eps)$-triviality of a two-dimensional Gibbs state at fixed $\beta > 0$ reduces to a single local corner inequality for the pre-weighting separable distance $d_{\rho_D}((Q_X + Q_Y)/2) \le \poly(g + \log H_{\mathrm{side}}) e^{-cg}$ on pairs consisting of a shielded input transfer weight $Q_X$ and an unshielded penalty transfer weight $Q_Y$, both obeying a local ball-conjugation bound (or, alternatively, to a two-sided Loewner factorization of the contact marginals). For \emph{every} finite-range Hamiltonian at every $T > 0$, without perturbative assumptions, we also prove: (a) multipartite trace-norm separability of separated macroscopic regions (with no Hilbert-space dimension penalty, retaining only a polynomial site-count prefactor in general geometry) and of the marginal of the thermofield double $|\sqrt{\rho}\rangle$ on separated doubled regions, together with $O(w + \log(n/\eps))$-range triviality of quasi-one-dimensional strips and grid skeletons carrying their own finite-range Hamiltonians (Theorem~A); and (b) boundary locality of filtered modular Hamiltonians $V(H,R) = -\log(R e^{-H} R) - H$, uniform filtered Markov recovery under arbitrary (even entangling) transfer tilts, arbitrary remote-terminal insensitivity with no volume cost under a local ball-covering condition, exponential suppression of macroscopic off-diagonal coherences along lines, and a doubled-bridge local information bound with no polynomial volume prefactor (Theorem~C). For completeness, an appendix reproduces Kim's proof of the all-temperature global Markov and one-leaf Markov entropy decomposition bounds and extends it to the arbitrary-exterior one-leaf form used here.
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (all times UTC).\\
2026-12-18, 08:00 UTC --- v1 (Zenodo / DataCite DOI): Registered \href{https://doi.org/10.5281/zenodo.25371876}{doi:10.5281/zenodo.25371876} (latest version at \href{https://doi.org/10.5281/zenodo.25371875}{doi:10.5281/zenodo.25371875}); GitHub (tag v1): \url{https://github.com/david44hello/paper_2d-thermal-triviality-corner-reduction}}
\setcounter{footnote}{1}

\setcounter{tocdepth}{1}
\tableofcontents

\section{Introduction and Summary of Main Results}
\label{sec:intro}

A central question in quantum many-body physics is whether intrinsic topological order can survive at nonzero temperature in two spatial dimensions. In~\cite{Hastings2011}, Hastings formulated a circuit-based definition of thermal triviality---a Gibbs state $\rho_\beta = e^{-\beta H}/Z$ is $(\ell,\eps)$-trivial if it is $\eps$-close in trace norm to a classical mixture of states prepared from product states by local quantum circuits of interaction range at most $\ell$---and proved that every two-dimensional finite-range \emph{commuting} spin Hamiltonian is $(\polylog(n/\eps),\eps)$-trivial at every $T = \beta^{-1} > 0$, while also giving a conditional argument that the four-dimensional toric code remains nontrivial below a critical temperature, based on the expected existence of suitably localized logical operators. Hastings explicitly raised the question of what happens for arbitrary noncommuting two-dimensional Hamiltonians~\cite{Hastings2011}, and this question has remained open for over a decade, even as recent breakthroughs established all-temperature global Markov properties~\cite{Kim2026,NishikawaKuwahara2026}, all-temperature one-dimensional rapid mixing~\cite{LKim2026,RouzeStilckFranca2026}, high-temperature unentangledness and uniform Markovianity~\cite{BakshiLiuMoitraTang2024,KimYangLee2026}, and perturbative mixing around uniform strong-spatial-mixing or quadratic fermionic references~\cite{RouzeStilckFranca2026,TongZhan2025,SmidMBB2025NatComm,SmidMBB2025Rapid,BakshiMoitraTan2026}.

\paragraph{Logical status of the present work.}
We do \emph{not} resolve Hastings's question in full generality. The work is presented in three papers that share one numbering of sections, theorems and equations. This paper contains the framework, at every fixed positive temperature $T > 0$:
\begin{enumerate}[label=(\roman*)]
  \item a \emph{global two-dimensional reduction theorem} (\Cref{sec:engine}) reducing $(\polylog(n/\eps),\eps)$-triviality of any two-dimensional finite-range spin Gibbs state to a single local corner inequality for pairs consisting of a shielded input transfer weight and an unshielded penalty transfer weight; and
  \item \emph{non-perturbative all-temperature structural theorems} valid for \emph{every} finite-range Hamiltonian at every $T > 0$ (\Cref{thm:A-intro,thm:C-intro}, \Cref{sec:separability,sec:modular}).
\end{enumerate}
The companion paper~\cite{GoII} (Sections~5--6 and Appendix~C) proves \emph{unconditional all-temperature two-dimensional thermal triviality} in two broad noncommuting model classes---weak arbitrary noncommuting perturbations of arbitrary commuting spin Hamiltonians (Theorem~B1) and weak arbitrary parity-even interactions added to arbitrary quadratic Majorana fermion Hamiltonians, including complex-hopping chiral Chern insulators and Bogoliubov--de~Gennes superconductors (Theorem~B2). The companion paper~\cite{GoIII} (Sections~8--9 and Appendix~B) proves exponential joint multi-test separability on arbitrarily long lines (Theorem~D)---which handles structured families of weightings, though not yet the full family of joint transfer weights produced by the reduction engine---and develops a \emph{dimension-free variational reduction and ten-item catalogue of structural barriers} showing precisely which proof strategies fail, why black-box deductions from single-test separability cannot close the remaining corner input, and what microscopic Gibbs input remains open.

Throughout the paper, $\beta > 0$ is fixed and absorbed into $H$ whenever convenient; \emph{finite-range} means uniformly bounded interaction range and uniformly bounded interaction strength on a finite lattice of bounded local dimension $d$; and $(\polylog,\eps)$-triviality refers to Hastings's Definition~3 in its unbounded classical-Hamiltonian (incoherent-sum) form~\cite{Hastings2011} (detailed in \Cref{sec:setup}). To keep the manuscript self-contained, \Cref{app:kim} presents a complete exposition and reproduction of Kim's global Markov and one-leaf Markov entropy decomposition (MED) bounds~\cite{Kim2026} (noting the independent two-dimensional route of~\cite{NishikawaKuwahara2026}), including the arbitrary-exterior one-leaf extension used in our proofs.

\subsection{Summary of Main Results}
\label{sec:main-results}

We state the three main theorems of this paper informally below and point to their complete statements and proofs.

\begin{theorem}[Global 2D Reduction Engine; \Cref{sec:engine}]
\label{thm:engine-intro}
Let $H$ be a finite-range bounded-strength Hamiltonian on a two-dimensional open square of $n$ sites with bounded local dimension, let $\beta > 0$ be fixed, and let $\eps \in (0,1/2)$. Set $\ell = \log(100 n/\eps)$ and $b = \lceil a \log \ell \rceil$ for a sufficiently large constant $a$ (with $n/\eps \ge n_0$). Suppose the \emph{corner input} holds on every tile rectangle $T$ of side $\asymp H_{\mathrm{side}} = \poly(\ell)$ carrying the restricted Hamiltonian $H_D$ on a notched core $D \subseteq T$ (padded by isolated zero-interaction sites on $T \setminus D$) and $p \le 6$ side-anchored boundary contact strips $K_1,\dots,K_p$ (at most two along each vertical side and one along each horizontal side, of thickness $t_K \le 4\lfloor b/100\rfloor$, mutual separation $\ge g = b/4$, and fixed aspect ratio, obeying the corner neighborhood count~\eqref{eq:setup-corner-count}). Specifically, either:
\begin{enumerate}[label=\textup{(\alph*)}]
  \item \emph{Two-sided Loewner corner input:} $e^{-\beta H_D}$ admits a positive decomposition $e^{-\beta H_D} = \sum_u \omega_u$ with $\Tr_{D \setminus K}(\sum_{\mathrm{bad}} \omega_u) \le q\,\Tr_{D \setminus K}(e^{-\beta H_D})$ (for a sufficiently small constant $q$) and $(1-\delta)\bigotimes_{i=1}^p \sigma_{iu} \le \Tr_{D \setminus K}\omega_u \le (1+\delta)\bigotimes_{i=1}^p \sigma_{iu}$ for every good $u$, with $\delta \le c_0\,\ell^{-3}$; or
  \item \emph{Relaxed shielded joint pre-weighting input:} on the $1/3$-ratio widening contact cells $U_i = V_i(1/3) \supset K_i$ (defined in \Cref{sec:setup-widening}), the core Gibbs state $\rho_D$ satisfies
  \begin{equation}
  \label{eq:intro-corner-24}
    \begin{aligned}
      d_{\rho_D}\!\left(\frac{Q_X + Q_Y}{2}\right)
      &:= \inf_{\sigma \in \Sep_+(U_1:\dots:U_p)}
          \trnorm{\sqrt{\frac{Q_X + Q_Y}{2}}\,(\rho_{D,U} - \sigma)\,\sqrt{\frac{Q_X + Q_Y}{2}}} \\
      &\le \poly(g + \log H_{\mathrm{side}})\, e^{-c g}
    \end{aligned}
  \end{equation}
  with polynomial and decay rate $c > 0$ fixed before choosing $a$, uniformly over the actual pairs $(Q_X, Q_Y)$ produced by the tiling construction (or, as a construction-independent sufficient condition, over all normalized transfer weights $Q_X, Q_{X'}$ arising from arbitrary positive leg inputs), where $Q_X$ is a normalized shielded input transfer weight and $Q_Y$ is a normalized unshielded penalty transfer weight (both supported on $K$ and satisfying the local ball-conjugation bound~\eqref{eq:setup-ball}; the weighted Markov recovery step on $\rho_D[Q_X]$ is supplied unconditionally by \Cref{cor:C-recovery} in \Cref{sec:modular}).
\end{enumerate}
Then $\rho_\beta = e^{-\beta H}/Z$ is $(\polylog(n/\eps),\eps)$-trivial.
\end{theorem}

\noindent\textbf{Where two-dimensionality enters.}
While every axis-parallel line meets any $\ell^1$-sphere in at most two sites in every dimension, two-dimensionality is used in two essential places: (i) the cut interfaces and contacts are unions of one-dimensional lines, enabling our one-dimensional interval-moment shell bounds; in $D \ge 3$ the cuts are $(D-1)$-dimensional membranes meeting $\ell^1$-spheres in unbounded sets; and (ii) tiles meet at isolated vertices (point corners), whereas in $D \ge 3$ junctions have dimension $D-2$. We do \emph{not} prove~\eqref{eq:intro-corner-24} for general $H$ and all engine weights $(Q_X, Q_Y)$; we establish thermal triviality directly (and also supply the $\delta = 0$ operator-order corner criterion via a Voronoi argument) for perturbed commuting spin Hamiltonians in \cite[Theorem~B1]{GoII}, prove the two-sided Loewner corner input (and hence fermionic thermal triviality via \Cref{thm:engine-intro}) for perturbed quadratic fermions in \cite[Theorem~B2]{GoII}, and prove~\eqref{eq:intro-corner-24} for structured weight families in \cite[Theorem~D]{GoIII}.

\begin{theorem}[Theorem~A: Dimension-Free All-$T$ Separability and Quasi-1D Triviality; \Cref{sec:separability}]
\label{thm:A-intro}
Let $H$ be any finite-range bounded-strength Hamiltonian on a $D$-dimensional lattice at any fixed $T > 0$, with $p$ regions at pairwise distance at least $r$ (or $g$). Let $\delta_{\mathrm{sep}}$ denote the unhalved trace-norm distance of the joint marginal to the fully separable set.
\begin{enumerate}[label=\textup{(A\arabic*)}]
  \item \emph{General regions:} For fixed $p$ on an $n$-site lattice, $\delta_{\mathrm{sep}} \le C(1+n)^q e^{-cr}$, with no dependence on the regions' Hilbert-space dimensions (retaining only a polynomial site-count prefactor).
  \item \emph{Corner geometry, arbitrary in-arm terms, or single product tilts:} In the 2D widening corner geometry (gap $g$, side $H_{\mathrm{side}}$, fixed $p$, with target regions inside the $1/3$-ratio cells $V_i(1/3)$), $\delta_{\mathrm{sep}} \le C(1+g+\log 2H_{\mathrm{side}})^q e^{-cg}$. This persists either under arbitrary Hermitian terms of arbitrary finite strength added separately inside each arm, or (for an ordinary local Hamiltonian) under any product filter $R = \bigotimes_i R_i$ on the contacts obeying the ball bound~\eqref{eq:setup-ball} (with unnormalized separable comparison $R^{-1}\tau R^{-1} \in \Sep_+$).
  \item \emph{Thermofield double:} For fixed $p$, in the purification $\ket{\sqrt{\gamma}}$, the joint marginal on separated doubled regions $D_1 D_1', \dots, D_p D_p'$ satisfies the same dimension-free separability bounds across $(D_1 D_1') : \dots : (D_p D_p')$.
  \item \emph{Growing $p$ and quasi-1D triviality:} For the ordinary single-copy estimate, one may take $p \le n$ once $r \ge C \log 2n$. Consequently, the Gibbs state of any width-$w$ strip or two-dimensional grid skeleton (with specified junction spacing) carrying its own finite-range bounded-strength Hamiltonian is $(O(w + \log(n/\eps)), \eps)$-trivial. Moreover, in 2D, a positive answer to Hastings's question for the full lattice Gibbs state is equivalent to $\polylog$-triviality of its marginal $\rho_E$ on a thick skeleton grid (which \textup{(A4)} does \emph{not} cover).
\end{enumerate}
\end{theorem}

\begin{theorem}[Theorem~C: Non-Perturbative Filtered Modular Locality, Recovery, Mirror Suppression, and Doubled-Bridge Provenance; \Cref{sec:modular}]
\label{thm:C-intro}
Let $H$ be any dimensionless finite-range bounded-strength Hamiltonian on a finite 2D lattice (with \textup{(C1)}, \textup{(C4)}, \textup{(C5)}, and the single-bond switch and ordinary-geometry splitting in \textup{(C3)} valid in any fixed dimension $D$), and let $R > 0$ on contacts $K$ obey the ball bound~\eqref{eq:setup-ball}, with \emph{no} bound on $\opnorm{R}\opnorm{R^{-1}}$. Set $V(H,R) := -\log(R e^{-H} R) - H$. Then:
\begin{enumerate}[label=\textup{(C\arabic*)}]
  \item \emph{Boundary locality:} For any site $x$ farther than twice the interaction range from $K$, $\opnorm{[V(H,R), A_x]} \le C' e^{-c \dist(x,K)}\opnorm{A_x}$, and $V(H,R)$ is exponentially localized near $K$.
  \item \emph{Uniform filtered Markov recovery:} For every transfer tilt $Q_X$ (including entangled leg inputs $X \ge 0$), $\rho[Q_X] := \sqrt{Q_X}\rho\sqrt{Q_X}/\Tr(Q_X\rho)$ obeys $I(K:O \mid N)_{\rho[Q_X]} \le C_8 e^{-c_8 g}$ uniformly in $H_{\mathrm{side}}$ and $X$, yielding a recovery channel $N \to NO$ commuting with $\sqrt{Q_X}$ of error $\le 2\sqrt{C_8} e^{-c_8 g/2}$.
  \item \emph{Switch and product splitting:} Adding a bounded local term $h$ at sufficiently large distance $r$ from $K$ shifts $V(H,R)$ by at most $C e^{-cr}$ in operator norm; for a product filter $R = \bigotimes_i R_i$ on planar widening cells $L_i = V_i(1/8)$,
  \[
    \opnorm{V(H,R) - \sum_i V(H_{L_i}, R_i)} \le C e^{-cg}
  \]
  (with a polynomial site-count prefactor in ordinary separated geometry).
  \item \emph{Arbitrary remote terms:} Let $M$ be at sufficiently large distance $h$ from $U = \supp(R)$ such that for every $r \ge h$ the set $\{x \in U : \dist(x, M) \le r\}$ is covered by $O(1)$ balls of radius $O(r)$ (for instance, $M$ lying outside a strictly larger distance-ratio cell in the corner geometry). Then for any Hermitian $Y$ supported in $M$, of arbitrary finite strength and arbitrary internal range, $\opnorm{V(H+Y,R) - V(H,R)} \le C' e^{-ch}$ with no volume or diameter cost.
  \item \emph{Thermal mirror coherence suppression:} If $A = \sum_{j=1}^m A_j$ is a sum of fixed-radius Hermitian contractions on boundedly many lines with bounded multiplicity, $[A,R] = 0$, and $\gamma = R\rho R / \Tr(R^2\rho)$, then $\trnorm{\mathbf{1}_{A \le u}\,\gamma\,\mathbf{1}_{A \ge u+\alpha m}} \le C_\alpha e^{-c_\alpha m}$ for every $\alpha > 0$, allowing classical long-range order and spectators.
  \item \emph{Doubled-bridge local information provenance:} In the 2D widening geometry with hub $AV$, $p$ gaps $X_i$, collars $B_i = M_i N_i$, central bands $D_i \subset X_i$, and Gibbs state $\gamma$ (allowing arbitrary finite exceptional terms well inside $A$ and $V$ away from the collars), there exists $|t| \le 1$ ($s = \frac{1}{2}+it$) such that for \emph{any} product of local measurements on the doubled bands $D_i D_i'$ in $\ket{\gamma^s}$ with outcomes $L = (L_1,\dots,L_p)$, the labelled state $\xi$ obeys
  \[
    b_*(\xi) := \sum_{i=1}^p I(L_i : AV \setminus B_i \mid B_i L_{<i})_\xi \le C (1 + g + \log n)^q e^{-cg},
  \]
  with no polynomial volume penalty in $n$ (and reference-only measurements on $D_i'$ additionally preserve the full unconditioned physical Gibbs state $\gamma$).
\end{enumerate}
\end{theorem}

\subsection{Litmus Tests and Prior-Art Boundaries}
\label{sec:litmus-prior}

Every step of the paper has been audited against five physical litmus tests: \textbf{L1} (4D toric code below $T_c$ is expected to be nontrivial~\cite{Hastings2011}, so any valid global proof must fail in 4D), \textbf{L2} (2D toric code ground state at $\beta = \infty$ has zero CMI across every topologically trivial buffering tripartition yet is nontrivial, so our constants and proved stability thresholds must degrade as $\beta \to \infty$), \textbf{L3} (2D Ising below $T_c$ is thermally trivial despite long-range classical order and must pass), \textbf{L4} (2D Kitaev honeycomb at $T > 0$ is noncommuting and should not be obstructed by structural theorems), and \textbf{L5} (3D toric code at $T > 0$ is a dimensional scope check: our 2D global claims must not accidentally assert a $D=3$ proof; note~\cite[Appendix~B]{Hastings2011} already addresses the commuting 3D toric code). \Cref{tab:litmus,tab:prior-art} summarize our litmus status and exact positioning relative to prior literature.

\begin{table}[ht]
\centering
\footnotesize
\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}lccccc@{}}
\toprule
Result & L1 (4D TC) & L2 ($\beta\to\infty$) & L3 (Ising $T<T_c$) & L4 (Honeycomb) & L5 (3D TC) \\
\midrule
Engine (\Cref{sec:engine}) & 2D step fails & degrades w/ $\beta$ & consistent & consistent & 2D only \\
Thm~A (\Cref{sec:separability}) & local, any $D$ & degrades w/ $\beta$ & consistent & consistent & no global claim \\
Thm~B1 (\cite[Section~5]{GoII}) & corner fails in 4D & $\lambda_0(\beta)\to 0$ & covered & not in class & 2D only \\
Thm~B2 (\cite[Section~6]{GoII}) & not in class & $\lambda_0(\beta)\to 0$ & N/A (fermion) & not in class (spin) & 2D only \\
Thm~C (\Cref{sec:modular}) & local & degrades w/ $\beta$ & consistent & consistent & no global claim \\
Thm~D (\cite[Section~8]{GoIII}) & local, any $D$ & degrades w/ $\beta$ & mixture-stable & consistent & no global claim \\
\bottomrule
\end{tabular}
\caption{Audit of all main results against the five physical litmus tests L1--L5.}
\label{tab:litmus}
\end{table}

\begin{table}[ht]
\centering
\footnotesize
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{3.4cm}>{\raggedright\arraybackslash}p{5.6cm}>{\raggedright\arraybackslash}p{5.7cm}@{}}
\toprule
Reference & What it establishes & Relation to the present work \\
\midrule
Hastings~\cite{Hastings2011} & Commuting 2D Hamiltonians are $(\polylog,\eps)$-trivial at all $T>0$ & \cite[Theorem~B1]{GoII} extends to commuting $H_0$ + weak noncommuting $V$; general 2D remains open \\
Hwang--Jiang~\cite{HwangJiang2024} & Reduction to classical Gibbs sampling for 2-local commuting qudit Hamiltonians and 4-local 2D commuting-qubit Hamiltonians without classical qubits, or subject to the uniform-correctability hypothesis (Assumption~38) when classical qubits occur & Complementary algorithmic reduction (exact commuting case) \\
Bakshi et al.~\cite{BakshiLiuMoitraTang2024} & High-$T$ Gibbs states are unentangled and efficiently preparable & \Cref{thm:A-intro,thm:C-intro} (and Theorems~B1, B2 of~\cite{GoII} and Theorem~D of~\cite{GoIII}) hold at \emph{every} fixed $T > 0$ \\
Kim--Yang--Lee~\cite{KimYangLee2026} & High-$T$ Gibbs states are uniformly Markovian and mixed-state trivial & No high-$T$ threshold required in our results \\
Kato--Brand\~ao~\cite{KatoBrandao2019}, L.~Kim~\cite{LKim2026}; Kuwahara et al.~\cite{KuwaharaKatoBrandao2020} & 1D all-$T$ Markov/rapid mixing and $O(\polylog(n/\eps))$-depth 1D circuits~\cite{LKim2026}; high-$T$ CMI clustering (2025 erratum to~\cite{KuwaharaKatoBrandao2020} invalidated the CMI clustering proof; independent high-$T$ CMI proved in~\cite{KimYangLee2026}) & \Cref{thm:A-intro}(A4) yields $O(w + \log(n/\eps))$ range on fixed-width strips/grids; \Cref{thm:C-intro} proves filtered modular locality at all $T > 0$ in 2D under the ball bound~\eqref{eq:setup-ball} alone (cf.~\cite{NishikawaKuwahara2026} for 2D QBP quasi-locality) \\
Rouz\'e--Stilck Fran\c{c}a~\cite{RouzeStilckFranca2026} & (i) 1D all-$T$ mixing; (ii) weak perturbations of references obeying a quantum finite-block condition; Thm~1.1: log mixing for real-hopping Hubbard ($\omega_{\max} \le \omega_*$) + weak on-site $U$ & \cite[Theorem~B1]{GoII} needs no SSM (covers Ising $T \le T_c$). \cite[Theorem~B2]{GoII} covers complex hopping (Chern bands), BdG, and general even $V$. Our output is circuit existence (no sampler) \\
Tong--Zhan~\cite{TongZhan2025}, \v{S}m\'id et al.~\cite{SmidMBB2025NatComm,SmidMBB2025Rapid}, Bakshi et al.~\cite{BakshiMoitraTan2026} & Spectral gaps ($O(N)$ mixing)~\cite{TongZhan2025} and logarithmic mixing~\cite{SmidMBB2025Rapid} (v3 Thm~IV.9) for general quasi-local quadratic Majorana references (incl.\ complex hopping and pairing) + weak even $V$; small-hopping Hubbard~\cite{BakshiMoitraTan2026} & \cite[Theorem~B2]{GoII} establishes two-sided Loewner contact factorization (no condition-number loss) and explicit $\polylog(n/\eps)$-range parity-even circuit triviality (\cite[Appendix~C]{GoII}) \\
Kim~\cite{Kim2026}, Nishikawa--Kuwahara~\cite{NishikawaKuwahara2026}, Jeronimo--Wu--Xu~\cite{JeronimoWuXu2026} & All-$T$ global Markov / one-leaf MED; 2D Gaussian-gauge QBP; full-LOCC de~Finetti & Used as inputs; \Cref{app:kim} gives a self-contained exposition of Kim's MED/Markov proof with arbitrary exterior terms \\
\bottomrule
\end{tabular}
\caption{Positioning of our results relative to prior literature.}
\label{tab:prior-art}
\end{table}

\paragraph{Organization of the paper.}
\Cref{sec:setup} sets up notation, definitions, the widening corner geometry, and the external inputs. \Cref{sec:engine} proves the Global 2D Reduction Engine (\Cref{thm:engine-intro}). \Cref{sec:separability} proves \Cref{thm:A-intro}. \Cref{sec:modular} proves the non-perturbative filtered modular locality, recovery, mirror, and doubled-bridge provenance bounds (\Cref{thm:C-intro}). \Cref{app:kim} provides a self-contained proof of Kim's global Markov and one-leaf MED inequalities. The three papers share one numbering, so that cross-references stay stable: Sections~5--6 and Appendix~C are in~\cite{GoII}, and Sections~8--9 and Appendix~B are in~\cite{GoIII}.

\section{Preliminaries, Definitions, and Geometry}
\label{sec:setup}

\subsection{Lattice Hamiltonians and Norms}
\label{sec:setup-lattice}

Let $\Lambda \subset \Z^D$ be a finite lattice of $n = \abs{\Lambda}$ sites equipped with the Manhattan ($\ell^1$) distance $\dist(x,y) = \norm{x-y}_1$. Each site $x \in \Lambda$ carries a finite-dimensional Hilbert space $\cH_x$ with $\dim(\cH_x) \le d$ (bounded local dimension), and for any subset $S \subset \Lambda$ we set $\cH_S = \bigotimes_{x \in S} \cH_x$. In \cite[Section~6]{GoII}, $\cH_S$ is replaced by the graded fermionic Fock space generated by an even number $m_0$ of Majorana operators per site.

A \emph{finite-range bounded-strength Hamiltonian} on $\Lambda$ is a Hermitian operator
\[
  H = \sum_{X \subset \Lambda} h_X, \qquad h_X = h_X^\dagger, \quad \supp(h_X) \subseteq X,
\]
such that $h_X = 0$ whenever $\diam(X) > r_H$ (for a fixed interaction range $r_H \ge 1$) and $\sup_{x \in \Lambda} \sum_{X \ni x} \opnorm{h_X} \le J$ (or equivalently $\opnorm{h_X} \le J_0$ with bounded degree). For an inverse temperature $\beta > 0$, the Gibbs state is
\[
  \rho_\beta = \frac{e^{-\beta H}}{Z(\beta H)}, \qquad Z(\beta H) := \Tr e^{-\beta H}.
\]
In sections where $\beta > 0$ is fixed, we frequently absorb $\beta$ into $H$ and write $\rho = e^{-H}/Z$ and $\Omega = \sqrt{\rho} = e^{-H/2}/\sqrt{Z}$, noting explicitly whenever $\beta$-dependence matters (in particular for Litmus Test~L2).

For any operator $A \in \cB(\cH)$, $\opnorm{A}$ denotes the operator (spectral) norm, $\trnorm{A} = \Tr\abs{A}$ the \emph{unhalved} trace norm, and $\hsnorm{A} = (\Tr A^\dagger A)^{1/2}$ the Hilbert--Schmidt norm. Throughout, we use natural logarithms and measure von Neumann entropy $S(\rho) = -\Tr(\rho \log \rho)$, quantum relative entropy $D(\rho\Vert\sigma) = \Tr[\rho(\log\rho - \log\sigma)]$, and conditional mutual information $I(A:C \mid B)_\rho = S(AB)_\rho + S(BC)_\rho - S(B)_\rho - S(ABC)_\rho$ in nats; $h_2(x) := -x\log x - (1-x)\log(1-x)$ denotes binary entropy in nats. We write $\tau_z^H(A) := e^{izH} A e^{-izH}$ for real and complex time evolution, $\ad_H(A) := [H, A]$, and $\Herm(A) := (A + A^\dagger)/2$.

\subsection{Thermal Triviality (Hastings Definition~3, Unbounded Form)}
\label{sec:setup-triviality}

Following Hastings~\cite[Definition~3 and subsequent remark]{Hastings2011}, we define thermal triviality in its unbounded classical-Hamiltonian (incoherent-sum) form.

\begin{definition}[$(\ell,\eps)$-Thermal Triviality]
\label{def:triviality}
A density matrix $\rho$ on $\cH_\Lambda$ is \emph{$(\ell,\eps)$-trivial} if there exist a finite probability distribution $\{p_\alpha\}$, product density matrices $\sigma^{(\alpha)} = \bigotimes_{x \in \Lambda} \sigma_x^{(\alpha)}$ (possibly including local ancilla registers initialized in product states and traced out at the end, with no uniform bound imposed on ancilla dimension or classical-input correlations, matching~\cite[Definition~3 and subsequent remark]{Hastings2011}), and local unitary circuits $U_\alpha = U_{\alpha,L}\cdots U_{\alpha,1}$ whose layers $U_{\alpha,k}$ consist of disjoint unitary gates of diameter $r_k$ with total range $\sum_{k=1}^L r_k \le \ell$ such that
\begin{equation}
\label{eq:def-trivial}
  \trnorm{\rho - \sum_\alpha p_\alpha \Tr_{\mathrm{anc}}\!\bigl(U_\alpha \sigma^{(\alpha)} U_\alpha^\dagger\bigr)} \le \eps.
\end{equation}
A family of Gibbs states on $n$-site lattices is \emph{$(\polylog,\eps)$-trivial} (at fixed $\beta > 0$) if it is $(\ell,\eps)$-trivial with $\ell = \polylog(n/\eps)$.
\end{definition}

\begin{definition}[Fermionic $(\ell,\eps)$-Thermal Triviality]
\label{def:fermionic-triviality}
On a lattice $\Lambda$ where each site carries an even number $m_0$ of Majorana modes with graded algebra $\mathrm{Cl}(\Lambda) = \bigotimes_{x \in \Lambda}^{\mathrm{gr}} \mathrm{Cl}(x)$, a parity-even density matrix $\rho \in \mathrm{Cl}^+(\Lambda)$ is \emph{fermionically $(\ell,\eps)$-trivial} if there exist a finite probability distribution $\{p_\alpha\}$, parity-even local ancilla registers (each carrying an even number of Majorana modes per site), product density matrices $\sigma^{(\alpha)} = \bigotimes_{x \in \Lambda}^{\mathrm{gr}} \sigma_x^{(\alpha)}$ whose single-site factors $\sigma_x^{(\alpha)}$ commute with local fermion parity (i.e.\ $\sigma_x^{(\alpha)} \in \mathrm{Cl}^+(x \cup \mathrm{anc}_x)$), and parity-even local fermionic unitary circuits $U_\alpha = U_{\alpha,L}\cdots U_{\alpha,1}$ whose layers $U_{\alpha,k}$ consist of disjoint parity-even unitary gates (including local fermionic swaps) of diameter $r_k$ with $\sum_{k=1}^L r_k \le \ell$ such that
\begin{equation}
\label{eq:def-fermionic-trivial}
  \trnorm{\rho - \sum_\alpha p_\alpha \Tr_{\mathrm{anc}}\!\bigl(U_\alpha \sigma^{(\alpha)} U_\alpha^\dagger\bigr)} \le \eps,
\end{equation}
where $\Tr_{\mathrm{anc}}$ denotes the mode-grouped fermionic partial trace over the ancilla modes. Note that even if one restricts to globally even pure inputs, parity-even gates with discarded ancillas can generate arbitrary odd-parity system weight (for example, at $H = 0$, preparing $\frac{1}{\sqrt{2}}(\ket{00}+\ket{11})$ on each physical mode and its ancilla and tracing out the ancilla).
\end{definition}

\begin{remark}[Range convention and Hastings's unbounded-resource equivalence]
\label{rem:setup-hastings-range}
In~\cite{Hastings2011}, circuit range is measured as depth times maximum gate diameter, whereas \Cref{def:triviality,def:fermionic-triviality} use the sum of layer diameters $\sum_{k=1}^L r_k$. The two agree up to a constant factor for all bounded-depth circuits in this paper (and in general up to $\ell \mapsto \ell^2$), so all $\polylog(n/\eps)$- and $O(\log(n/\eps))$-range statements are unaffected. Moreover, on any connected lattice (or with ambient ancillary connectivity), any finite mixture $\sum_\alpha p_\alpha \Tr_{\mathrm{anc}}(U_\alpha \sigma^{(\alpha)} U_\alpha^\dagger)$ can be compiled into a single circuit $U$ acting on a classical input $\rho_{\mathrm{cl}}$ with unbounded classical couplings and ancillas (matching~\cite[Definition~3 and subsequent remark]{Hastings2011}) by copying the classical label $\alpha$ to every site via a local classical equality constraint (with arbitrarily small approximation error for finite-strength classical couplings) and controlling each local gate layer on the local copy of $\alpha$; when the gate layouts depend on $\alpha$, blocking each layer into squares comparable to the maximum gate diameter and coloring their enlargements yields a common controlled circuit layout preserving the stated range up to a constant factor for bounded-depth constructions.
\end{remark}

\subsection{Separable Cone, Pre-Weighting Distance, and the Ball Bound}
\label{sec:setup-dQ}

For disjoint regions $U_1, \dots, U_p$ with $U = \bigcup_{i=1}^p U_i$, let $\Sep_+(U_1 : \dots : U_p)$ denote the closed convex \emph{cone} of unnormalized positive semidefinite separable operators on $\cH_U$:
\[
  \Sep_+(U_1 : \dots : U_p) := \left\{ \sum_\alpha \bigotimes_{i=1}^p \sigma_{i,\alpha} : \sigma_{i,\alpha} \ge 0 \right\},
\]
and let $\Sep(U_1 : \dots : U_p)$ be the subset of trace-one separable states. An operator $W = W^\dagger$ on $\cH_U$ is \emph{block-positive} (written $W \in \Sep_+^*$) if $\Tr(W \sigma) \ge 0$ for all $\sigma \in \Sep_+(U_1 : \dots : U_p)$.

\begin{definition}[Pre-Weighting Separable Distance $d_\rho(Q)$]
\label{def:dQ}
Let $\rho_U$ be a state on $U = \bigcup_{i=1}^p U_i$ and let $Q > 0$ be a positive definite weight operator supported on contacts $K \subseteq U$. The \emph{pre-weighting separable distance} is
\begin{equation}
\label{eq:def-dQ}
  d_\rho(Q) := \inf_{\sigma \in \Sep_+(U_1 : \dots : U_p)} \trnorm{\sqrt{Q}\,(\rho_U - \sigma)\,\sqrt{Q}}.
\end{equation}
\end{definition}

Note that $\sigma$ ranges over the full cone $\Sep_+$ (not normalized to trace~$1$), and $d_\rho(t Q) = t\, d_\rho(Q)$ for $t > 0$, so normalization of weights (typically $\Tr(\rho_K Q) = 1$) is essential. By standard convex duality (proved in \Cref{sec:engine}),
\begin{equation}
\label{eq:dual-dQ}
  d_\rho(Q) = \max\bigl\{ -\Tr(\rho_U W) : W \in \Sep_+^*,\; -Q \le W \le Q \bigr\}.
\end{equation}

The class of admissible transfer weights generated by our tiling construction is controlled by a single local conjugation estimate that imposes \emph{no} global condition-number bound on $\opnorm{R}\opnorm{R^{-1}}$.

\begin{definition}[Ball-Conjugation Bound]
\label{def:ball-bound}
An invertible positive operator $R > 0$ supported on $K \subset \Lambda$ satisfies the \emph{ball bound} with constant $C > 0$ if for every lattice ball $B_m(x)$ of Manhattan radius $m \ge 0$ and every operator $O$ supported in $B_m(x)$,
\begin{equation}
\label{eq:setup-ball}
  \opnorm{R^{\pm 1} O R^{\mp 1}} \le e^{C(1+m)}\,\opnorm{O}.
\end{equation}
A weight $Q > 0$ satisfies the ball bound if $R = \sqrt{Q}$ satisfies~\eqref{eq:setup-ball}.
\end{definition}

By Loewner monotonicity of operator congruence ($O^\dagger Q O \le e^{2C(1+m)}\opnorm{O}^2 Q$) and adjunction (giving the inverse conjugation bound), any positive linear combination or positive partial expectation of the form $Q_X = \Tr_B[(Y \otimes \Id) F_0^\dagger F_0]$ (a positive bimodule map over the retained algebra $\cB(\cH_K)$, with strict positivity preserved or regularized) inherits~\eqref{eq:setup-ball} with the same constant $C$.

\subsection{Two-Dimensional Side-Anchored Corner Geometry}
\label{sec:setup-widening}

In the two-dimensional tiling construction (\Cref{sec:engine}), we consider a rectangle $T = [1, L_x] \times [1, L_y] \subset \Z^2$ with both side lengths comparable to $H_{\mathrm{side}}$, carrying $p \le 6$ disjoint \emph{side-anchored boundary contact strips} $K_1, \dots, K_p \subset T$: specifically, at most two strips along each vertical side and at most one along each horizontal side, each contained in the inner boundary collar of thickness $t_K = O(g)$ of its assigned side, with \emph{disjoint longitudinal intervals} separated by at least $g$ whenever two strips share the same side, overall pairwise $\ell^1$-separation $\dist(K_i, K_j) \ge g$ for all $i \neq j$, and $\log(2H_{\mathrm{side}}) = O(g)$. (When $p = 1$, all multi-contact factorization statements hold vacuously.)

\begin{lemma}[Corner Neighborhood and Pair Count]
\label{lem:setup-corner-count}
For any side-anchored boundary contact strips $K_1, \dots, K_p \subset T$ of thickness $t_K \le C_K g$ at pairwise distance $\ge g$ on a rectangle $T = [1, L_x] \times [1, L_y]$ of bounded aspect ratio ($L_x, L_y \asymp H_{\mathrm{side}}$) with $p \le 6$ as above, there exists a universal constant $C_{\mathrm{geom}}$ depending only on $C_K$ and the fixed aspect-ratio bound---independent of $H_{\mathrm{side}}$ and $g$---such that for every $i \neq j$ and every $s \ge g$,
\begin{equation}
\label{eq:setup-corner-count}
  \abs{\{x \in K_i : \dist(x, K_j) \le s\}} \le C_{\mathrm{geom}}\, s^2,
  \qquad
  \abs{\{(x, y) \in K_i \times K_j : \dist(x, y) = s\}} \le C_{\mathrm{geom}}\, s^3.
\end{equation}
More generally, letting $d_1(x) \le d_2(x)$ denote the $\ell^1$-distances from $x \in T$ to the nearest and second-nearest contacts among $\{K_1,\dots,K_p\}$ (so $d_1, d_2$ are $1$-Lipschitz and $d_1 + d_2 \ge g$), for every $r \ge c_0 g$ the set $\{x \in T : d_2(x) \le r\}$ is covered by $O(1)$ $\ell^1$-balls of radius $O(r)$ and has cardinality at most $C' r^2$ (independent of $H_{\mathrm{side}}$).
\end{lemma}

\begin{proof}
Fix distinct strips $K_i, K_j$. There are three possible relative positions on the boundary of $T$:
\begin{enumerate}[label=(\alph*)]
  \item \emph{Same side:} $K_i$ and $K_j$ lie along the same vertical side with disjoint longitudinal intervals separated by a gap of length $\ge g$. Any $x \in K_i$ with $\dist(x, K_j) \le s$ lies within longitudinal distance $O(s)$ of the facing endpoint of $K_j$ and within depth $t_K \le C_K s$ of that side, so there are at most $O(s^2)$ such sites.
  \item \emph{Adjacent sides:} $K_i$ lies along a vertical side and $K_j$ along an adjacent horizontal side. Any $x \in K_i$ with $\dist(x, K_j) \le s$ must lie within $\ell^1$-distance $s + 2t_K = O(s)$ of the shared corner of $T$, giving at most $O(s^2)$ such sites.
  \item \emph{Opposite sides:} $K_i$ and $K_j$ lie on opposite sides of $T$, so $\dist(K_i, K_j) \ge \min(L_x, L_y) - 2t_K$. If $s < \dist(K_i, K_j)$ the set is empty; otherwise $H_{\mathrm{side}} = O(s)$ (since $L_x \asymp L_y \asymp H_{\mathrm{side}}$) and the entire rectangle $T$ has area $O(H_{\mathrm{side}}^2) = O(s^2)$.
\end{enumerate}
This proves the first bound in~\eqref{eq:setup-corner-count}. For each $x \in K_i$ with $\dist(x, K_j) \le s$, the $\ell^1$-sphere $\{y \in \Z^2 : \dist(x,y) = s\}$ has at most $4s$ sites, giving the second bound $O(s^3)$. The same three cases cover $\{x \in T : d_2(x) \le r\}$ by at most $\binom{p}{2}$ balls of radius $O(r)$ centered at the gap midpoints, corners, or tile center.
\end{proof}

Note that the side-anchored layout is essential: two parallel strips of length $H_{\mathrm{side}}$ separated by $g$ would contain $\Omega(H_{\mathrm{side}})$ facing pairs at distance $g$, violating~\eqref{eq:setup-corner-count}. Writing $d_i(x) := \dist(x, K_i)$ and $b_i(x) := \min_{j \neq i} \dist(x, K_j)$, for any fixed ratios $0 < a < b < 1$ the \emph{distance-ratio cells} $V_i(a) := \{x \in T : d_i(x) < a b_i(x)\}$ ($i = 1, \dots, p$) form $p$ pairwise disjoint widening neighborhoods around $K_1,\dots,K_p$ (with $\bigcup_i V_i(a) = \{x \in T : d_1(x) < a d_2(x)\}$), while the \emph{distance-ratio bands} $\{a d_2(x) \le d_1(x) \le b d_2(x)\}$ separate them cleanly from the core exterior $\{d_1(x) > b d_2(x)\}$. Summing $e^{-c r}$ over any ratio band using \Cref{lem:setup-corner-count} yields $O(e^{-c' g})$ uniformly in $H_{\mathrm{side}}$.

\subsection{External Inputs Used in This Work}
\label{sec:setup-inputs}

We build upon four established results in quantum many-body theory and quantum information:
\begin{enumerate}[label=\textup{(I\arabic*)}]
  \item \emph{All-temperature global Markov property and one-leaf MED}~\cite{Kim2026} (independent 2D proof in~\cite{NishikawaKuwahara2026}): for any finite-range bounded-strength $H$ on a finite box at inverse temperature $\beta > 0$ and any tripartition $A \sqcup B \sqcup C$ of the box where $B$ separates $A$ from $C$ by distance $r > r_H$,
  \[
    I(A : C \mid B)_{\rho_\beta} \le M(1 + \beta J)\,\abs{\partial A}\left(\frac{\beta J}{1 + \beta J}\right)^{c r},
  \]
  and the corresponding one-leaf Markov entropy decomposition (MED) relaxation gap obeys the same exponential bound. A complete, self-contained proof---including our extension allowing arbitrary exterior terms---is given in \Cref{app:kim}.
  \item \emph{2D Gaussian-gauge quantum belief propagation}~\cite{Hastings2007,NishikawaKuwahara2026}: along a one-dimensional ordered interface in 2D, the cut-and-restore QBP operators admit a Gaussian gauge whose per-bond generator truncation error is linear in the bond strength and exponentially small in strip radius (with total cut-error scaling in the total strength $\sum_e \opnorm{v_e}$ of the restored bonds).
  \item \emph{Full-LOCC / PPT measurement-doubling de~Finetti theorem}~\cite{JeronimoWuXu2026}: provides an LOCC/PPT-norm de~Finetti bound for $N$-extendible states; in \Cref{sec:separability} we combine this with Gibbs-specific local recovery and partial-transpose doubling (not as a generic trace-norm inference, which fails on the antisymmetric state) to obtain dimension-free trace-norm separability for thermal states.
  \item \emph{Universal recovery and tight conditional entropy continuity}: the averaged rotated Petz recovery map of Junge--Renner--Sutter--Wilde--Winter~\cite{JungeRennerSutterWildeWinter2018} and Winter's tight Alicki--Fannes--Winter (AFW) continuity bound for conditional von Neumann entropy~\cite{Winter2016}.
\end{enumerate}

\section{Reduction to a Local Comparison on Boundary Strips}\label{sec:engine}

We give two sufficient local hypotheses. The first concerns positive
order on individual outcomes. The second charges a mean error, measured
on the inputs supplied by the surrounding lattice. The distinction matters
because taking a small additive error at each tile and summing over tiles
would require much better accuracy than the local separation permits.

Write $\ell=\log(100n/\eps)$, $m=\lceil\ell\rceil$,
$b=\lceil a\log\ell\rceil$, $t=\lfloor b/100\rfloor$ and $g=b/4$.
A tile has both side lengths comparable to $H_{\rm side}$, a sufficiently large
fixed power of $\ell$ chosen after $a$. A contact is a subset of a strip
of thickness at most $4t$ on a side. There are at most six contacts,
at most two on each vertical side and one on each horizontal side,
with mutual distance at least $g$ and same-side longitudinal
intervals separated by at least $g$. We use the widening geometry of the
setup. In particular the number of sites within distance $r$ of two
contacts is $O((1+r)^2)$ for $r\ge g/2$. For adjacent sides these sites
are near the corner, for one side near the intervening gap, and for
opposite sides the whole tile has side $O(r)$ if there are such sites.

\begin{theorem}[Planar reduction]\label{thm:engine}
Consider an open square of $n$ spins at fixed positive temperature.
Either of the following uniform hypotheses suffices for preparation
with error $\eps$ and range $\polylog(n/\eps)$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item On every allowed tile core $D$ let $\rho_D=e^{-\beta H_D}/Z(\beta H_D)$.
Here $H_D$ is the restriction to the notched core constructed below,
and isolated sites may be used to pad it to a rectangle. Require
$\rho_D=\sum_u\omega_u$ with $\omega_u\ge0$. Writing
$K=\bigcup_i K_i$ and using subscripts for partial traces, require
\begin{equation}\label{eq:engine-order}
 \sum_{u\ {\rm bad}}(\omega_u)_K\le q\rho_{D,K},\qquad
 (1-\delta)\bigotimes_i \sigma_{iu}\le(\omega_u)_K
       \le(1+\delta)\bigotimes_i \sigma_{iu}\quad(u\ {\rm good})
\end{equation}
with $\sigma_{iu}\ge0$, sufficiently small constant $q$, and
$\delta\le c_0\ell^{-3}$ for sufficiently small $c_0$.
\item For the actual transfer tests defined below on the remaining
clean tiles, require
\begin{equation}\label{eq:engine-dual24}
 d_{\rho_D}((Q_X+Q_Y)/2)\le C(1+g+\log H_{\rm side})^\nu e^{-cg}.
\end{equation}
Here the comparison is on $\rho_{D,U}$, with
$U_i=V_i(1/3)$ in the notation of \Cref{sec:separability}.
The input $X$ is shielded and $Y$ is an unrestricted exterior
penalty test. Both weights have expectation one in $\rho_D$.
The polynomial and the positive decay rate must be independent
of the subsequent choice of $a$.
\end{enumerate}
In (b) take $a$ sufficiently large. A stronger, purely local hypothesis
suffices as well. For every allowed local cut and \emph{all} nonzero
positive operators $X,X'$ on its incoming legs require
\[
 d_{\rho_D}\big((Q_X+Q_{X'})/2\big)
      \le C(1+g+\log H_{\rm side})^\nu e^{-cg},
\]
with $Q$ given by \eqref{eq:engine-transfer} and its normalization.
This alternative uses no exterior network or choice of shield.
In both cases the classical mixing law is unrestricted.
\end{theorem}

We prove this theorem in stages. All scalar normalizations of positive
weights are included in their eventual trace probabilities. We may
assume $\ell$ exceeds any fixed threshold used below, since a bounded
square can be prepared in one gate.

\paragraph{Order of choices and proof structure.}
The interaction bounds and geometric constants are fixed first.
The gap probability below has the form $p_b= e^{-4C_b b}/16$
with $C_b$ independent of $a$. In (b) the required exponent in
\eqref{eq:engine-shield} will be fixed by a bounded coloring before
choosing $a$. The tile power may then depend on $a$. All
inverse-power thinning accuracies are imposed last.
\Cref{lem:engine-cut,lem:engine-parallel,lem:engine-split,lem:engine-thin,lem:engine-defects}
give a common resource decomposition. After \Cref{lem:engine-effects},
case (a) goes directly to \Cref{prop:engine-gap,prop:engine-gates}.
Case (b) first uses the mean estimate and the group construction.

\subsection{Line Evolutions and Thermal Cuts}

\begin{lemma}[Conjugation along lines]\label{lem:engine-lines}
Consider a bounded number of bounded-time evolutions $P'=D(s)P$,
including inverses and adjoints, with no Hermiticity requirement.
Suppose their generators are sums of terms with bounded total strength
per center, supported in shells of radius $O(1+j)$ at those centers,
with norm bounded by the strength times $C_\lambda e^{-\lambda j}$
for every fixed $\lambda>0$. Suppose each Manhattan distance level
about any site has boundedly many centers, counting a fixed-width
neighborhood of each of finitely many axis-parallel lines as allowed.
For an operator $O$ in a radius-$r$ ball, conjugation by the product
has norm at most $e^{C(1+r)}\norm{O}$. The result has a ball expansion
of radii $r+j$ bounded termwise by
$C_\lambda e^{C(1+r)-\lambda j}\norm{O}$, with $C$ independent of
$\lambda$.
\end{lemma}
\begin{proof}
Group sites by distance from the ball center. Every interaction is
contained in an interval of levels. Its length is bounded by a constant
times its shell radius plus one. Thus for every $\xi\ge0$,
$M_\xi=\sup_{s,y}\sum_{I\ni y}e^{\xi |I|}\norm{D_I(s)}<\infty$.
Concatenate the time intervals, reversing and changing generators for
the indicated inverses and adjoints. In the evolution by commutators
of a seed on an interval $J$, integrate exactly the evolution internal
to the current interval until the next term enlarging it. This is the
Duhamel expansion obtained by subtracting the restricted evolution at
each step. An enlarging interval meets an endpoint. For a sequence
$I_1,\ldots,I_k$ of enlargements the internal evolutions together
cost at most
$\exp(2M_0 T(|J|+\sum_j |I_j|))$ over total time $T$.
Each commutator costs $2\norm{D_{I_j}}$. To exit the $h$-enlargement
requires $\sum_j |I_j|\ge h$. The sum of these paths is bounded by
\[
 \norm{O}\exp\{2M_0T |J|-\xi h+4T M_{2M_0T+\xi}\},
\]
by the ordered time simplex and the two endpoints. The paths staying
inside coincide for the restricted and full evolutions. Telescoping
the restrictions proves the assertions, as in the interval method
of \cite{Araki1969,NishikawaKuwahara2026}. Each line meets a level
in at most two sites. The planar restriction is used because the cuts
are lines and their junctions are points. A higher dimensional
interface may have unboundedly many centers on a level.
\end{proof}

\begin{lemma}[Gaussian thermal cut]\label{lem:engine-cut}
For a bounded-range interpolation restoring interactions of total
dimensionless strength $G$ along the lines of \Cref{lem:engine-lines},
the thermal roots admit \eqref{eq:engine-cut} with $U$ unitary and
$F$ invertible. Their generators have shell expansions at every
fixed exponential rate. Dropping shells beyond $r$ gives the
relative bound \eqref{eq:engine-ratio}, including in the conjugated
frames specified there.
\end{lemma}
\begin{proof}
For dimensionless Hamiltonians $J_s=J_0+sV$ write
$\Omega_s=e^{-J_s/2}$. We recall the Gaussian gauge of
\cite{NishikawaKuwahara2026}. Use a centered Gaussian density $p$
with Fourier transform $e^{-\nu^2}$, $\tau_v(O)=e^{ivJ_s}Oe^{-ivJ_s}$
and
\[
 U'_s=i\int p(u)\int_0^u \tau_v(V)\dd v\dd u\, U_s,\quad U_0=I,
 \qquad F_s(z)=e^{-zJ_s}U_s e^{zJ_0}.
\]
The left generator of $F_s(z)$ has multiplier
$(e^{-z\nu-\nu^2}-1)/\nu$ on an entry of $V$ with energy difference
$\nu$, by the product rule, with the continuous value at zero.
Equivalently replace $p(u)$ in the generator of $U_s$ by $p(u-iz)$.
For $z=1/2$ this gives at the endpoint
\begin{equation}\label{eq:engine-cut}
 \Omega_1=F\Omega_0 U^\dagger=U\Omega_0 F^\dagger .
\end{equation}
The absolute shifted kernel is a constant times $p(u)$.
Finite-range Lieb--Robinson bounds \cite{LiebRobinson1972} give shell
expansions about the local terms of $V$ at every fixed exponential
rate, by telescoping normalized conditional expectations on balls.
Indeed the error at radius $j$ is bounded by
$C_\lambda e^{v_\lambda |v|-\lambda j}$ times the seed norm before
Gaussian integration. These estimates apply also to restricted
generators obtained by dropping shell labels.

We record two consequences used repeatedly. For full and restricted
propagators $F,P$ with generators $D,D_0$, the ratio
$E(s)=P(1,s)F(1,s)^{-1}$ obeys
\[
 E(1)=I,\qquad E'(s)=P(1,s)(D-D_0)(s)P(1,s)^{-1}E(s).
\]
For a cut of total strength $G$, deletion beyond radius $r$ therefore
gives, also after conjugation by any fixed number of the line
evolutions of \Cref{lem:engine-lines},
\begin{equation}\label{eq:engine-ratio}
 \norm{E(0)-I},\ \norm{E(0)^{-1}-I}
       \le \exp(C_\lambda G e^{-\lambda r})-1.
\end{equation}
Apply the lemma to each deleted shell, choosing its initial rate after
the insertion cost is fixed, and integrate. Adjoint versions follow
by taking adjoints. An outer conjugation by disjoint factors of bounded
condition number spaced $10r_0$ apart along finitely many lines and
supported within $2r_0$ of their centers is also allowed. At most
$C(1+j/r_0)$ such factors meet a radius-$j$ ball.
\end{proof}

For bounded-strength Hermitian evolutions with these tails
we can extract geometric gates. With a range cutoff, split a long
strip into blocks by spaced transverse cuts, evolve the decoupled
blocks and then the interaction-picture corrections on disjoint
collars. The quantitative blocking estimate below also applies to
these unitary evolutions. It incurs arbitrarily small inverse powers
of $n/\eps$ at polylogarithmic gate range.

\subsection{Splitting One Interface into Positive Pieces}

\begin{lemma}[Parallel cuts]\label{lem:engine-parallel}
Removing the vertical crossing bonds gives, up to outer unitaries
and $o(\eps)$ trace error, independent positive interface weights
between the tensor product of strip roots and its adjoint.
The same relative amplitude estimate holds inside a strip in the
presence of the incident gap factors defined below.
\end{lemma}
\begin{proof}
Cut vertically into strips of widths between $H_{\rm side}$ and $2H_{\rm side}$. Use radii
$r=C\ell$ for the vertical cuts, $r_h=C'\ell$ for the later horizontal
cuts and an integer $r_0=C''\ell$ larger than both, rounding radii up.
At every step remove bonds by using \eqref{eq:engine-cut} in reverse
interpolation order, with the more decoupled Hamiltonian at $s=0$.
Take every ball restriction and shell difference inside the current
component being cut, intersecting the ambient balls with that component.
The exact interpolating evolution of each seed is confined to it,
as are all shell terms. This convention also applies to horizontal
cuts, so an earlier collar off the component commutes exactly.
Restrict $F$ to $P$ and $U$ to its unitary truncation. For clarity,
after $i$ steps the approximate amplitude is
\[
 (\widehat U_1\cdots\widehat U_i)\Omega^{(a)}
                 P_i^\dagger\cdots P_1^\dagger ,
\]
where $\Omega^{(a)}$ is the root for the $i$-cut Hamiltonian.
Writing $B=P_{i-1}^\dagger\cdots P_1^\dagger$, the right replacement
costs the norm of $B^{-1}((P_i F_i^{-1})^\dagger-I)B$ relative to the
old Hilbert--Schmidt norm. Only the two boundary collars of the
component being cut can enter. Apply \eqref{eq:engine-ratio}, and use
ordinary unitary norm on the left. The sum of cut strengths is $O(n)$,
so the net error is $o(\eps)$ for large constants, by multiplying the
relative bounds. Squaring amplitudes gives the middle weight
$\bigotimes P^\dagger P$ between strip roots after removing the outer
unitaries. Here and below relative amplitude error $x$ gives trace
error at most $2(2x+x^2)$ after normalization by the
Hilbert--Schmidt inequality. Relative order errors also pass through
any positive map and cost at most $2x$ in normalized trace norm for
an order comparison to within $1\pm x$.
\end{proof}

\begin{lemma}[Positive gap splitting]\label{lem:engine-split}
A vertical interface admits a positive expansion indexed by binary
gap outcomes and a discarded remainder of relative order $o(\eps/n)$
per trial. On every partial word, success at the next gap dominates
$p_b/2$ times the parent in positive order. The terminal weight of
each complete binary word is invariant under reordering the trials.
\end{lemma}
\begin{proof}
On each interface consider candidate gaps of $b$ consecutive rows,
centers spaced $10r_0$ apart. Write $P_S$ for the propagator obtained
by deleting generator intervals meeting gaps in $S$ (use the actual
row intervals of the retained shells). On the successful gaps it acts
as identity and it factors exactly on the intervening row segments.
For the next candidate $j$ set $A=P_{S\cup\{j\}}P_S^{-1}$ and let
$a_j$ be this ratio computed just in the $r_0$-enlargement of the
gap. Then
\[
 \norm{A},\norm{A^{-1}},\norm{a_j},\norm{a_j^{-1}}\le D_b=e^{Cb},
 \qquad \norm{A-a_j}\le C_\lambda e^{C_\lambda b-\lambda r_0}.
\]
Indeed the ratio equation involves just propagated intervals meeting
the gap. Summing their norms after conjugation costs $Cb$ by the
interval moments. For localization, intervals longer than half the
clearance have an arbitrary exponential tail. For shorter intervals
the propagation to the boundary has the same bound by the endpoint
expansion. Duhamel for the ratio then gives the displayed estimates.
The argument holds at every larger clearance with any old deletions
inside the restriction.

Put $c_b=1/(2D_b)$ and $B_j=(I-c_b^2 a_j^\dagger a_j)^{1/2}$.
The old failures $T$ contribute $B_T=\prod_{j\in T}B_j$ with disjoint
supports and individual condition numbers at most $2/\sqrt3$.
Telescoping the larger clearances, with the outer conjugation estimate,
gives $\norm{B_T A B_T^{-1}-a_j}\le \Delta_0=C_\lambda
e^{C_\lambda b-\lambda r_0}$. The two children of $P_S^\dagger B_T^2P_S$
are
\[
 c_b^2 P_{S\cup\{j\}}^\dagger B_T^2P_{S\cup\{j\}},
 \qquad P_S^\dagger B_{T\cup\{j\}}^2P_S .
\]
Conjugating the children by the inverse of the current frame $B_TP_S$
gives $c_b^2 C_j^\dagger C_j$ and $I-c_b^2a_j^\dagger a_j$,
respectively, with $C_j=B_T A B_T^{-1}$. The second identity uses
commutation of $B_j$ with the previous failure factors.
Their sum differs from identity by at most
$c_b^2(2D_b\Delta_0+\Delta_0^2)\le2\Delta_0$.
Since $\norm{a_j^{-1}}\le D_b$, the smallest singular value of
$C_j$ is at least $1/(2D_b)$ for $\Delta_0\le1/(2D_b)$.
The success child thus dominates $p_b I$ in this frame, with
$p_b=(16D_b^4)^{-1}$ and $D_b=e^{C_b b}$.
Multiply both children by a common $\lambda_0=(1+2\Delta_0)^{-1}$,
using one uniform upper bound $\Delta_0$ at all steps, and put the
remaining positive difference into a discarded branch. Its order
cost is at most $4\Delta_0$ times the parent. We can take
$\Delta_0=o(\eps/n)$ because $b=O_a(\log\ell)$ and $r_0=C''\ell$.

For any partial word without a discarded outcome the actual weight is
\begin{equation}\label{eq:engine-word}
 \lambda_0^{|S|+|T|} c_b^{2|S|}
       P_S^\dagger\Big(\prod_{j\in T} B_j^2\Big)P_S .
\end{equation}
This holds initially and follows inductively from the two child
formulas. The next success changes the deleted interval set from
$S$ to $S\cup\{j\}$. The next failure inserts $B_j^2$ in the middle.
Every interval in the restriction defining $a_j$ lies in its own
enlarged gap, disjoint from all other candidates. Thus previous
deletions cannot change $a_j$. The $B_j$ commute by disjointness
and the generator defining $P_S$ deletes a union of labels independent
of their order. This proves the word assertion without asserting
that the successive comparison frames coincide. The discarded
branches need not agree separately. Their sum equals the original
weight minus the sum of the binary words. Summing the order costs
over the trials gives $o(\eps)$ under the final positive contraction.
\end{proof}

\subsection{Tiles, Internal Cuts and Exceptional Components}

\begin{proposition}[Staggered rectangles]\label{prop:engine-tiles}
With $H_{\rm side}\ge C r_0p_b^{-2}\ell$ the retained configurations
give rectangular tiles with at most six neighbors. Up to outer
unitaries and $o(\eps)$ total error, their input consists of positive
vertical pair weights conjugated by disjoint horizontal cut factors.
\end{proposition}
\begin{proof}
Use common candidate heights on neighboring seams. Since
$p_b^{-2}\le C\ell^{8C_b a}$, we may set
$H_{\rm side}=\lceil\ell^{3+8C_b a}\rceil$ for sufficiently large
$\ell$. Take a single gate if the side is below $4H_{\rm side}$.
On alternating strips choose horizontal
cut windows of width $H_{\rm side}/8$ about grids of spacing $H_{\rm side}$, shifted by
$H_{\rm side}/2$ between neighbors. Omit centers within $H_{\rm side}/2$ of the ends.
In each window select one height successful on both adjacent seams
(one at an outer strip). For this window process the two trials at
each height consecutively. On each prefix, success on both dominates
$(p_b/2)^2$ times the parent by tensor order. All other retained
children together are therefore bounded by $1-(p_b/2)^2$ times
the parent. There are at least $c H_{\rm side}/r_0$ opportunities.
Iterating and summing remaining trials bounds the weight with no
simultaneous success by a fraction
$\exp(-c' H_{\rm side}p_b^2/r_0)$ of the original. This comparison
is made before choosing horizontal cuts, with a fixed positive
contraction against strip roots. By \eqref{eq:engine-word}, tensored
over seams, the sum over complete binary words for this event is
unchanged by the chosen order. Thus each window can be estimated
in its own order within one union bound. There are $O(n)$ windows,
so discarding defective configurations costs $o(\eps)$.
Heights of the resulting tiles are comparable to $H_{\rm side}$. Neighboring
cuts interlace, giving at most six neighbors. The vertical weights
split exactly by pairs of neighboring tiles, because successful gaps
have been deleted and the failure factors avoid them.

Remove the horizontal bonds in the strips by the same amplitude
argument, now with the square roots $P_S^\dagger B_T$ of the incident
vertical weights on the right (we use square root here to mean a
factor $B$ of $BB^\dagger$). The cut affects only its strip component,
its two adjoining seams and at most two old horizontal boundary
collars. Thus \eqref{eq:engine-ratio} applies with the extra outer
factors $B_T^{\pm1}$. For each vertical word the middle weight now
has the form
\[
 \Big(\prod_j P_j^\dagger\Big)\Big(\bigotimes_e W_e\Big)
          \Big(\prod_j P_j\Big)
\]
between tile roots. The horizontal collars are disjoint. The
approximations just made are uniform relative to each retained word,
so do not cost the number of words.
\end{proof}

\begin{lemma}[Local thinning]\label{lem:engine-thin}
For any fixed $N_0$ one can choose $z=\ell^{-N_0}$ and split in
three stages. Each attempted trial has a positive failure child
bounded by $2z$ times its unsplit output. Off the affected tiles
the remaining weights are independent pairs on disjoint thin legs,
and the tile acts by $F\Omega_0$ with $F$ relatively close to an
arm product as specified below.
\end{lemma}
\begin{proof}
We next record much smaller, local defects instead of discarding
every failure. Whenever $(1-z)Y\le Y_0\le(1+z)Y$, $0<z<1/4$, use
\begin{equation}\label{eq:engine-failure}
 Y=(1-z)Y_0+[Y-(1-z)Y_0],\qquad 0\le Y-(1-z)Y_0\le2zY .
\end{equation}
The bracket has conditional weight at most $2z$ after any positive
downstream operation, provided later branches sum to that operation.
In the next three uses $z$ can be any prescribed inverse power of
$\ell$ for large $\ell$. Indeed all affected lengths are $O(H_{\rm side})$,
and \eqref{eq:engine-ratio} allows the exponential rate at scale $t$
to be chosen after the tile power. More explicitly every fixed loss
$H_{\rm side}^j e^{-\lambda t/c_1}$ is $o(\ell^{-N_0})$ by choosing
$\lambda a/(100c_1)>N_0+j(3+8C_b a)+1$. The prefactor may then
depend on $a,N_0$ but is independent of $\ell$.

\paragraph{Vertical thinning.}
Keep only shells of radius at most a small fixed fraction of $t$,
including in both propagators defining each $a_j$. Preserve the gap
deletions. The new vertical factor is supported at depth at most $t$.
For the ratio of new to old $P_S$, conjugate by $B_T$ as above.
The change in each $a_j$ is of the form $D_1 a_j D_2^{-1}$ with
$D_i^{\pm1}$ close to identity by \eqref{eq:engine-ratio}. Thus the
change in $c_b a_j$ is equally small and $B_j^2\ge 3I/4$ gives
relative order control. There are $O(H_{\rm side})$ such factors per segment.
Use \eqref{eq:engine-failure} for the whole pair, marking a failed pair.

\paragraph{Horizontal thinning.}
Let $W=BB^\dagger$ be the product of the thinned incident weights
and identities. On a clean horizontal cut replace $P_j$ by its
depth-$t$ version $P'_j$. It avoids the vertical weights by the row
gaps. The estimate
$\norm{B^{-1}((P_j(P'_j)^{-1})^\dagger-I)B}\le z/4$
compares the two factors in the frame $(P'_j)^\dagger B$.
Thus a successful splitting gives a separate pair $(P'_j)^\dagger P'_j$,
leaving the vertical weights unchanged. Failure joins only the
incident resources. Use the following definite skip convention.
For a horizontal edge $e$ let $S_e$ consist of its endpoints and
their tile neighbors. Skip if $S_e$ intersects the support in tiles
of a vertical failure or a previously attempted horizontal failure.
Apply all skipped original congruences at the end of this stage.
They commute with the other horizontal congruences because their
supports are disjoint. No skip triggers a further skip.

\paragraph{Interior of a tile.}
Pad each leg to a depth-$t$ rectangle $A_i$ on its side interval,
deleting the vertical half-gaps at cut heights. Enlarge these to
$B_i$ by distance $t$ in the maximum metric, within the tile. Let $D$
be their complement. Cut all bonds between these collars and $D$ by
\eqref{eq:engine-cut}, writing
\[
 \Omega_T=F\Omega_0 U^\dagger,\qquad
 \Omega_0=(\bigotimes_i\Omega_{B_i})\otimes\Omega_D,\qquad
 F=(I+E)F_0,\qquad F_0=\bigotimes_i F_i .
\]
The interfaces are bounded unions of axis-parallel segments, including
the corners of the indentations. Restrict the generators to radii
$t/4$ to obtain $F_0,U_0$. Then $\norm{E}\le z/4$, $U_0$ avoids the
input legs, and $F_i$ reaches only the contact $K_i$ in $D$ within
$t/4+O(1)$ of the interface. The half-gaps give separation at least
$b/2-4t-O(1)\ge g$ even at adjacent sides, and all contacts fit
the stated thickness. On the same side the two half-gaps leave
$b-O(1)$ rows between the original legs. Each enlargement extends
the longitudinal projection by at most $t+t/4+O(1)$ per end, so
the projections of the resulting contacts remain separated by
at least $b-5t/2-O(1)\ge g$, as required by \Cref{lem:setup-corner-count}. For
$V=U_0U^\dagger$, \eqref{eq:engine-ratio} gives
$\norm{B^{-1}(V-I)B}\le z/4$ for the incident clean weights $BB^\dagger$.
Since $U_0$ fixes these weights by conjugation, split $U^\dagger W U$
with success weight $W$ itself up to scalar. The remaining congruence
uses $F\Omega_0$ on both outcomes. Failure can join all incident
resources. Skip an interior trial on a tile touched by a nonsimple
resource, including a postponed horizontal operation, or by an
earlier interior failure. Use the full unsplit tile root on a skip.
Input operations on distinct tiles are disjoint. The output
congruences are delayed until all trials finish, so a skip does
not propagate further. On success or failure the two children sum
to the action of the original tile by \eqref{eq:engine-cut}.
Padding $D$ back to a rectangle by isolated sites allows use of the
tile hypothesis, followed by tracing out the padding.
\end{proof}

\begin{lemma}[Defects after positive reweighting]\label{lem:engine-defects}
Mark the radius-ten neighborhoods of genuine failures in the original
tile graph, charging each pair trial to a fixed endpoint. If $q,z$
are sufficiently small constants, outside probability $O(\eps/100)$
each connected marked region, including its incident resources,
uses $O(\ell)$ tiles and has tile-graph diameter $O(\ell)$. These
regions can be absorbed into independent resources of physical
diameter $O(H_{\rm side}\ell)$ with $O(\ell)$ remaining tile neighbors.
The assertion includes any extra bad tile outcomes of case (a)
with the effect bound in \Cref{lem:engine-effects}.
\end{lemma}
\begin{proof}
Fix a vertical word and a deterministic trial order within each
stage. Pad skipped positions by a single outcome. For a partial
history let its mass be the trace after summing all continuations
before the component cutoff. By backward induction this is the
trace with the remaining exact operations unsplit. In fact at
the end we take the output trace. At a split the two positive
children add to the unsplit output under the common remaining
linear contraction. At a skip we still perform that same operation,
possibly later. A postponed horizontal congruence commutes past all
subsequent horizontal congruences and is executed before the interior
stage. The interior output factors can be delayed on the disjoint
tiles. Thus summing later histories removes their different skip
choices. In particular at an attempted trial the failure mass
is at most $2z$ times the prefix mass by \eqref{eq:engine-failure}.
The final instrument sums to the exact map at each tile and its bad
effect costs at most $2q$.

Repeat this induction with a prescribed list of $s$ failures.
At a requested position only the failure branch contributes, or
zero on a skip. At an unrestricted position sum the bounds for
the children. This gives $(2\max(z,q))^s$ times the original mass,
omitting $q$ in (b). There are boundedly many possible trials charged
to each tile. Summing over one witness per specified tile replaces
the bound by $(C\max(z,q))^s$. These bounds precede conditioning
on retention and hold also on averaging the initial words.

To check the marking radii, a vertical failure is within one step
of its charge. An attempted horizontal failure touches only $S_e$,
within two steps of its charge, since its incident vertical factors
are clean. A skipped edge has $S_e$ meeting such a failure support.
Every point of $S_e$ is then within five steps of a genuine charge,
since $\diam S_e\le3$ in the tile graph. This includes the endpoints
of all ordinary vertical pairs touched when the skip is executed.
Even if several postponed operations join resources, their union
uses only these sets and earlier failure supports. An attempted
interior failure adds only its own star, within one step of its
charge. An interior skip acts at a touched tile and may also use
its incident pairs, adding at most one further step. A final bad
tile outcome adds its own star. Thus radius ten covers all affected
sets with room to spare. Any connections made inside these sets
follow the original grid edges.

Two radius-ten balls overlap or have an edge between them only
if their centers are within $21$ steps. Join charges at that distance
or less, obtaining a graph of constant maximum degree $D_0$.
There are at most $n(D_0+1)^{2(s-1)}$ connected $s$-sets by a
spanning-tree walk. Take $q,z$ so small that
$(D_0+1)^2 C\max(z,q)\le1/2$. A union bound at
$s_*=\lceil\log_2(100n/\eps)\rceil$ gives the stated exception.
Every remaining component of charges has fewer than $s_*$ centers.
A radius-ten ball has constant size, so the marked union has
$O(s_*)$ tiles and diameter at most $21(s_*-1)+20$ in tile steps.
Taking incident edges adds at most two to the diameter. A pair
incident to two distinct marked regions would have adjacent marked
endpoints, joining the regions. Thus incident resources are disjoint
as sets of factors, even if their outgoing legs reach a common clean
tile. Absorb each region's maps and resources and purify the resulting
positive weight separately. Each outside tile still meets at most
six resources. In (b) carry out this step before choosing instruments.
\end{proof}

\subsection{Exact Effects and the Two Local Tests}

The remaining configuration consists of independent positive resources
$W=\bigotimes_e W_e$ and completely positive maps $\Phi_v$ on disjoint
input legs. The target is proportional to $(\bigotimes_v\Phi_v)(W)$.

\begin{lemma}[Tile instruments and effects]\label{lem:engine-effects}
The truncated effect is a product of completely copositive linear maps
applied to the contact marginal. Under \eqref{eq:engine-order} the
exact bad effect is bounded by $2q$ times the total effect. Each
remaining stack is an isometry times a filter within
$\delta+6\norm E$ of identity times a product of leg factors.
\end{lemma}
\begin{proof}
For one tile put $B=\bigcup B_i$, $A=\bigcup A_i$ and normalize the
core $\rho_D=\Omega_D^2/\Tr\Omega_D^2$, absorbing scalars elsewhere.
A decomposition $\sum_u\omega_u=\rho_D$ gives the instrument
\[
 \Phi_u(X)=F\big[\Omega_B(X\otimes I_{B\setminus A})\Omega_B
                       \otimes\omega_u\big]F^\dagger.
\]
Write $L_u$ for its Kraus stack with the environment retained, so
$G_u=L_u^\dagger L_u=\Phi_u^*(I)$, and $G=\sum_u G_u>0$.
Use superscript $0$ for the substitution $F_0$ for $F$.
Since $F=(I+E)F_0$, the two effects are within $1\pm3\norm E$
in positive order. For a positive input $X$ define
\begin{align}
 Y_X&=\Omega_B(X\otimes I)\Omega_B,\qquad
 \widetilde Q_X=\Tr_B[(Y_X\otimes I)F_0^\dagger F_0], \label{eq:engine-transfer}\\
 Q_X&=\widetilde Q_X/\Tr(\rho_D\widetilde Q_X).
\end{align}
The test is defined for $X\ne0$. We have
$\Tr X G_u^0=\Tr\widetilde Q_X(\omega_u)_K$.
To identify the map, put $C_i=B_i\setminus A_i$ and form
\[
 M_i=\Tr_{C_i}\big[(\Omega_{B_i}\otimes I_{K_i})F_i^\dagger F_i
                      (\Omega_{B_i}\otimes I_{K_i})\big],
 \qquad M=\bigotimes_i M_i.
\]
Each congruence and partial trace preserves positivity, including
with arbitrary spectators, so $M_i\ge0$. Tracing the output of
$\Phi_u^0$ first outside $K$ in the core and then over the unused
collar sites gives
\[
 G_u^0=\mathcal M((\omega_u)_K),\qquad
 \mathcal M(Z)=\Tr_K[M(I_A\otimes Z)] .
\]
In the matrix-unit expansion $M=\sum_{j,k}M_{jk}\otimes\ketbra jk$
on $A\otimes K$, the map $\mathcal M\circ T$ with $T$ full
transposition sends $\ketbra jk$ to $M_{jk}$. Thus its Choi matrix
in output-input order is exactly $M$. This proves complete
copositivity, including separately on each arm. The product formula
holds first on elementary tensors and hence by linearity on joint
inputs. In particular $\widetilde Q_X$ represents the trace
functional $Z\mapsto\Tr X\mathcal M(Z)$.
The ball estimate for all $Q_X$ follows in \Cref{cor:C-recovery}.

For (a), use \eqref{eq:engine-order}. The summed bad effect is at
most $2qG$ and each good effect is within $1\pm(\delta+6\norm E)$
of a product $G^0_{\rm prod}$. The actual word weights are the
traces of $W$ against the tensor products of the effects. Tensor
order thus gives $(2q)^s$ for any prescribed $s$ bad tiles even
after reweighting. This justifies their inclusion in the component
count above. Good product square roots can be absorbed leg by leg
into the resources, including those merged at bad tiles. On their
supports write $L_u=U_u T_u (G^0_{\rm prod})^{1/2}$ by polar
decomposition, with $U_u$ isometric and $\norm{T_u-I}\le\delta+6\norm E$.
Kernels cause no difficulty since the order inequalities identify
the supports. The remaining factors $T_u$ on different tiles commute
because they act on disjoint legs.
\end{proof}

For (b) absorb only the earlier defects and normalize
$\Tr W(\bigotimes_v G_v)=1$. Put
$\tau=(\bigotimes_v\sqrt{G_v})W(\bigotimes_v\sqrt{G_v})$.
At $v$ take the compact convex set of inputs
\[
 X=\frac{G_v^{-1/2}\Tr_{\ne v}[\tau(I\otimes Y')]G_v^{-1/2}}
             {\Tr\tau(I\otimes Y')},\qquad Y'\ge0,
\]
with nonzero denominator. For compactness restrict $Y'$ to the
support of the exterior marginal and fix the denominator to one.
Use these inputs as penalties, denoted by $Y$. For the shielded set
use only $Y'$ equal to identity on a fixed ring of other tiles
around $v$ tensored with an arbitrary positive operator farther out.
Compactness follows in the same way on that smaller exterior.
The ring can be the neighbors in the original tile graph restricted
to clean sites. Fix a coloring with $h=O(1)$ colors separating
every tile from its ring. The maps defining these sets use only total
effects. In particular their definition is independent of the
subsequent choices of instruments.

We seek comparisons $B_{vu}$ consisting of invertible leg factors
followed by a local isometry. Put
\[
 A_{vu}=L_{vu}-B_{vu},\quad D_v=\sum_u A_{vu}^\dagger A_{vu},
 \qquad J_v=\sum_u B_{vu}^\dagger B_{vu}.
\]

\begin{lemma}[Simultaneous mean bound]\label{lem:engine-mean}
For a fixed $a_0>2400h+2$, \eqref{eq:engine-shield} implies
\eqref{eq:engine-mean} for every prescribed tile set $P$ and large
$\ell$. The hypothesis is
\begin{equation}\label{eq:engine-shield}
 \sup_{X\ {\rm shielded}}\Tr X D_v<\ell^{-a_0},
 \qquad \sup_{Y\ {\rm penalty}}\Tr YJ_v<3 .
\end{equation}
The conclusion, with $\ket p$ a product purification of $W$ and
$w$ ranging over all instrument words, is
\begin{equation}\label{eq:engine-mean}
 \left(\sum_w \left\|
  \Big(\bigotimes_{v\in P} A_{v,w_v}\Big)
  \Big(\bigotimes_{v\notin P} L_{v,w_v}\Big)\ket p
 \right\|^2\right)^{1/2}\le \zeta^{|P|},\qquad \zeta=\ell^{-1200},
\end{equation}
where the left side is the square root of the sum of squared
vector norms.
\end{lemma}
\begin{proof}
For every admissible input, $\Tr XG_v=1$ by construction. The
triangle inequality for the direct sum of stacks gives
$\Tr YD_v\le (1+\sqrt3)^2=:C_1$ for every penalty test. Put
$\widehat D_v=G_v^{-1/2}D_vG_v^{-1/2}$. Squaring the left side of
\eqref{eq:engine-mean} and summing outcomes gives exactly
$\Tr\tau\prod_{v\in P}\widehat D_v$. For a largest color class
$P_0\subseteq P$, remove the tiles of $P\setminus P_0$ one at a time.
At each removal the remaining product is a positive exterior test,
so the cost is at most $C_1$. If the denominator vanishes, the tested
positive input is zero as well. For $P_0$ all remaining products
are identity on the relevant ring. Removing its tiles now costs
at most $\ell^{-a_0}$ each. Thus the squared norm is at most
$(C_1^{h-1}\ell^{-a_0})^{|P|/h}\le\ell^{-2400|P|}$.
\end{proof}

\begin{proposition}[A common instrument for all tests]\label{prop:engine-minimax}
Assume \eqref{eq:engine-dual24}. For every fixed $a_0$ as above
there is a choice of $a$ and a single instrument per clean tile
satisfying \eqref{eq:engine-shield}. This also follows from the
purely local all-input version of \Cref{thm:engine}.
\end{proposition}
\begin{proof}
Trace-norm separation of the congruenced separable cone by Hermitian
contractions proves \eqref{eq:dual-dQ}. Indeed the congruence is
invertible, and a functional bounded below on a cone must be
nonnegative there. Congruencing the contraction gives exactly the
block-positive witness in that equation.

Fix $X,Y$ at one tile. In \eqref{eq:engine-dual24} write $Q=(Q_X+Q_Y)/2$
and let $\sigma=\sum_u\sigma_u$ be a separable comparison on $U=KN$
of error $\eta$, with product summands. We use $U_i$ equal to the
$1/3$ cells and let $O$ denote the rest of the core. Since
$\norm{\sqrt{Q_Z} Q^{-1/2}}\le\sqrt2$ for $Z=X,Y$, both separate
weighted trace errors are at most $2\eta$. Write $P[Q]=\sqrt Q P\sqrt Q$
and $d_B^2(P,S)=\Tr(P+S)-2\trnorm{\sqrt P\sqrt S}$.
By \Cref{cor:C-recovery}, applied directly to $\rho_D[Q_X]$ of trace
one, a channel on $N$ recovering $NO$ gives
$\rho_D'=(\mathrm{id}_K\otimes\cR)(\rho_{D,U})$ with
$\trnorm{\rho_D[Q_X]-\rho_D'[Q_X]}\le C e^{-cg}$. Indeed the channel
commutes with the action on $K$. This does not multiply an
unweighted error by $\norm{Q_X}$. There is an exact
decomposition of the full core with
\begin{equation}\label{eq:engine-lift}
 \sum_u d_B^2((\omega_u)_K[Q_X],(\sigma_u)_K[Q_X])
 \le \big(\sqrt{C e^{-cg}}+\sqrt{2\eta}\big)^2 .
\end{equation}
Indeed purify $\rho_D$ and the recovered $\sigma$ with the latter's
labels retained in a reference. Weight both vectors on $K$ by
$\sqrt{Q_X}$ and align the first reference by Uhlmann's theorem.
The squared vector error is the squared Bures distance, bounded as
displayed by the triangle inequality, contractivity and
$d_B^2(P,S)\le\trnorm{P-S}$. Read the same label on the unweighted
first vector. Its decomposition sums to $\rho_D$, and tracing after
reading gives the bound since recovery and reference actions commute
with weighting.

For the product comparison effects $S_u=\Tr_K[M(I\otimes(\sigma_u)_K)]$,
the corresponding sum of squared distances between
$\sqrt X G_u^0\sqrt X$ and $\sqrt X S_u\sqrt X$ is bounded by
\eqref{eq:engine-lift} times $\Tr XG^0$. Indeed sandwiching the
map $\mathcal M$ of \Cref{lem:engine-effects} with $\sqrt X$
on its output and precomposing by congruence with
$\widetilde Q_X^{-1/2}$ gives a trace-preserving copositive map.
The trace identity follows by testing against $\widetilde Q_X$,
and the input congruence becomes a conjugated Kraus factor upon
transposition. Full transposition preserves Bures distance.
The scalar penalty is
$\Tr Y\sum S_u\le(1+2\eta)\Tr YG^0$. Both normalization factors are
$1+O(\norm E)$. Align the comparison isometries by polar decomposition.
The minimum squared vector error $\hsnorm{(L_u^0-B_u)\sqrt X}^2$ with
$B_u^\dagger B_u=S_u$ equals the above squared Bures distance, since
the maximum real cross term is $\trnorm{(G_u^0)^{1/2}X S_u^{1/2}}$.
Use common padded output spaces. The exact stacks are obtained by
applying $I+E$ on the output, adding at most $\norm E\sqrt{\Tr XG^0}$
to the square root of the summed error. Singular trial factors can
be perturbed to invertible ones with strict slack.
To quantify the choice of scales let $c_*$ be a positive lower
bound on the decay rates in \eqref{eq:engine-dual24} and the
weighted recovery estimate. Both rates are fixed independently
of $a$, since the line bound for $F_0$ uses the original uniform
shell moments even for restricted generators. Choose
$c_*a/4>a_0+2$. With the tile power in \Cref{prop:engine-tiles},
$\log H_{\rm side}=O_a(\log\ell)$, so
\[
 (1+g+\log H_{\rm side})^\nu e^{-c_*g}
 \le C_a(1+\log\ell)^\nu\ell^{-c_*a/4}=o(\ell^{-a_0}).
\]
Take $N_0>a_0+3$ in \Cref{lem:engine-thin}. The transfer and
stack errors then give strict slack for this pair at large $\ell$.

To choose one instrument, use the compact convex set of pairs
$((1-s)X,sY)$, $0\le s\le1$, and payoff
$(1-s)(\Tr XD_v-\ell^{-a_0})+s(\Tr YJ_v-3)$.
Each point has a strictly negative candidate. By compactness a
finite list suffices. Minimax gives a distribution on that list with
strictly negative payoff everywhere. Combine instruments by disjoint
outcome labels with both stacks scaled by square roots of the mixing
probabilities. This preserves the total map and realizes both endpoint
inequalities. We can do this independently at each tile.
\end{proof}

\subsection{Preparation from the Simultaneous Mean Bound}

We detail the passage from \eqref{eq:engine-mean} to a short circuit,
since an estimate for one replaced tile would not suffice. Condition
on a retained configuration of the cuts and defects in case (b).
Complete the resource merges before drawing the instrument word $w$.
Each resulting resource is a register. Join two registers used by the same tile, assign the
tile an anchor in its set $R_v$ of at most $d_0=6$ registers, and join
two tiles if their register sets meet. Both graphs, all the sets $R_v$
and the anchor choices are fixed throughout the sum over $w$.

\begin{lemma}[Growth after merging]\label{lem:engine-growth}
Each register ball of radius $1000m$ contains at most $\ell^k$
registers and tile anchors together, counting multiplicities, with
$k=6$ for large $\ell$.
\end{lemma}
\begin{proof}
By \Cref{lem:engine-defects}, the cutoff
$s_*=\lceil\log_2(100n/\eps)\rceil=O(\ell)$ bounds a merged
resource by $O(\ell)$ original tile steps in diameter. Two adjacent
registers have a tile in common, so one register step costs
$O(\ell)$ such steps including travel to chosen representatives.
Thus the ball and the tiles it represents are within $O(\ell^2)$
tile steps. In physical units the radius is $O(H_{\rm side}\ell^2)$.
Each original tile has area at least $cH_{\rm side}^2$, diameter
$O(H_{\rm side})$ and disjoint interior. Enlarging the physical
ball by one tile diameter and comparing areas gives $O(\ell^4)$
tiles. Each has at most six original incidences and one anchor,
and merging never increases the number of incidences. For large
$\ell$ the bound is at most $\ell^6$.
\end{proof}

\paragraph{The reference vector for each word.}
Undo the comparison isometries by extending them to unitaries,
assigning blank output coordinates to the respective anchors.
Pull out the invertible leg factors on the right. For a fixed word
$w$ the all-comparison vector is then $c_w\ket0$, a positive scalar
times a product of unit vectors on registers. The true vector is
$\Psi_w=c_w\prod_v(I+a_v)\ket0$, where $a_v$ is the transformed
difference divided on the right by those factors, extended by zero
off its own blank input. The $a_v$ act on disjoint legs and blank
coordinates. All these objects may depend on $w$. We have
$\sum_w\norm{\Psi_w}^2=1$. For disjoint sets $P,Q$ denote by
$\Psi(P,Q)$ the vector using differences on $P$, comparisons on $Q$
and actual maps elsewhere. With $\oplus$ denoting the square-sum norm
over words, expansion of $B=L-A$ gives
\begin{equation}\label{eq:engine-reset}
 \norm{\Psi(P,Q)}_\oplus\le\zeta^{|P|}(1+\zeta)^{|Q|}.
\end{equation}

\begin{lemma}[Rare large connected errors]\label{lem:engine-centers}
Except on words of total probability $o(\eps)$, all bad anchors
defined below are within $10m$ of a selected center. Centers lie
in components of fewer than $m$ members when joined up to $150m$,
and the unions of their $25m$ balls are disjoint across components.
\end{lemma}
\begin{proof}
Set $\eta_0=\ell^{-10k}$. Call register $x$ bad if a connected set
$S$ of at most $m$ tiles, with an anchor at $x$, satisfies
$\norm{\prod_{v\in S} a_v\ket0}>\eta_0^{|S|}$.
For $j$ prescribed registers at mutual distance greater than $10m$,
the probability all are bad is at most $\ell^{-100kj}$ under the
actual probabilities $\norm{\Psi_w}^2$. Indeed for a witness $S$
write $R(S)=\bigcup_{v\in S}R_v$. As its register cliques are joined
by overlaps, $\diam R(S)\le |S|$ in the register graph. Thus all
filters touching $R(S)$ have anchors within $m+1$ of $x$.
Fix the candidate locations and their disjoint patches of anchors
within $3m$ in this graph. Enumerate the candidate witness sets within
these patches independently of $w$. Which candidates violate the
bound, and hence which centers are selected, can depend on $w$.
Expand the maps
of each patch into the all-comparison term and the remainder with
at least one difference. By \eqref{eq:engine-reset} the cost per
remainder in direct-sum norm is at most
$(1+2\zeta)^{\ell^k}-(1+\zeta)^{\ell^k}\le3\ell^k\zeta$.
In an all-comparison patch the wordwise norm on a witness event is
at most $\eta_0^{-|S|}$ times the norm after inserting the differences
on $S$, since every tile touching its registers has been reset.
These factors multiply on the disjoint patches. Sum over witnesses
and drop the event restrictions after the comparison. The cost per
all-comparison patch is at most
\[
 (1+\zeta)^{\ell^k}\sum_{s=1}^m
     \ell^k [4(\ell^k+1)]^{s-1}(\zeta/\eta_0)^s .
\]
The count uses ordered rooted spanning trees and a neighbor choice
on each edge
on the tile intersection graph, whose degree is at most $\ell^k$
by \Cref{lem:engine-growth}. More explicitly, fix the $j$ locations,
then sum over the choices of remainder patches, nonempty subsets
within them and witnesses in the other patches. On each restricted
event insert the witnesses before taking the direct-sum norm.
The new norm can be bounded on all words by \eqref{eq:engine-reset}
for the union of the specified sets. Their disjointness makes the
resulting majorants multiply. Thus raising the sum of the two costs
to $j$ and squaring proves the assertion. The witness events themselves
need no independence.

For each word take a maximal collection of bad centers at mutual
distance greater than $10m$, breaking ties in a fixed order. Join
selected centers at distance at most $150m$. By
\Cref{lem:engine-growth} there are at most
$n[4(\ell^k+1)]^{m-1}$ candidate connected sets of $m$ centers.
For each prescribed set satisfying the spacing constraint use the
preceding probability bound with $j=m$. Their union thus has
probability $o(\eps)$. Discard those words. In each remaining
word the union $R$ of closed $25m$ balls about the centers of one
component is a group. Distinct components are more than $150m$
apart, so the groups are disjoint. Make every other register a
singleton group. Maximality gives the $10m$ coverage.
\end{proof}

\begin{lemma}[A compatible local logarithm]\label{lem:engine-log}
For each word there is a sum $K$ of commuting operators indexed
by connected labels of at most $m$ clean tiles. Its restriction
$K_M$ to labels contained in $M$ is obtained by the same construction
on $M$ alone. The sum of term norms with labels through any one tile
is at most $10e\,2^{d_0/2}\eta_0$.
For fixed disjoint tile sets $M,Q$ of total size at most
$\ell^{k+2}$, suppose no tile outside $M\cup Q$ touches a register
of $M$. With $Q$ reset to comparison maps, on the event $M$ is
clean the action in $M$ can be replaced by $e^{K_M}$ on the
comparison input with restricted direct-sum error at most
$\ell^{-2km}$.
\end{lemma}
\begin{proof}
Call a tile clean here if its anchor is not bad. For each nonempty
connected set $S$ of at most $m$ clean tiles expand
$\prod_{v\in S}a_v\ket0$ by the subset $J$ of their registers in the
orthogonal complements of their local reference vectors. Represent
each component $u_J$ by the creation $\ketbra{u_J}{0_J}$ on $J$,
including a scalar for $J=\varnothing$, and attach the label $S$.
Creations commute, since overlapping nonscalar ones multiply to zero.
Multiply labels by union. The sum of the component norms weighted
by $e^{|S|}$ is submultiplicative and dominates the operator norm after
forgetting labels. The element $w_S$ just defined has norm at most
$(e\,2^{d_0/2}\eta_0)^{|S|}$ by Cauchy--Schwarz.

On a set $M$ of clean tiles sum products of $x^{|S|}w_S$ over all
families with no overlaps or adjacencies in $M$, obtaining $Z_M(x)$.
On $|x|\le\ell^{4k}$ put $u=e\,2^{d_0/2}\eta_0\ell^{4k}$ and
$D=\ell^k$. Induction by isolating the member containing $v$ gives
\[
 \norm{Z_M Z_{M\setminus v}^{-1}-I}
 \le\sum_{s\ge1}[4(D+1)]^{s-1}u^s(1-4u)^{-(D+1)s}\le4u .
\]
Indeed after its removal the remaining set omits its closed
neighborhood, so the quotient uses at most $(D+1)s$ inverse ratios
on smaller sets. This proves invertibility starting from the empty
set. Telescope the power-series logarithms of the ratios. By
commutativity the result is the formal logarithm near zero, hence
independent of the order. Restriction to labels contained in a subset
is an algebra homomorphism, since a union lies in a subset exactly
when each factor does. It sends $Z$ to the subset polynomial and
commutes with the logarithm near zero, hence throughout the disk.
On restricting to a disconnected label the polynomial factors by
components and the logarithms add. No coefficient with that exact
label can occur. Deleting one vertex removes precisely the terms
whose labels contain it, and the logarithm of the corresponding
ratio has norm at most $5u$. These are coefficient-sum bounds
in the labelled algebra, before forgetting any labels.

Let $K$ be the logarithm on all clean tiles truncated through degree
$m$, evaluated at one, retaining scalars. Write $K_M$ for its restriction.
One filter occurrence contributes one degree, so a retained label
contains at most $m$ tiles. For $r_*=\ell^{4k}$ the norm of the
degree-$j$ part through one fixed tile is at most $5u r_*^{-j}$ by
Cauchy's formula. Summing $j=1,\ldots,m$ yields the asserted
$10e\,2^{d_0/2}\eta_0$ bound. For $|M|\le\ell^{k+2}$ the
truncated logarithm on the disk has norm at most $5(m+1)|M|u\le1$.
Its exponential has the same coefficients through degree $m$ as
$Z_M(x)$, which on $\ket0$ coincide through that degree with
$\prod_{v\in M}(I+xa_v)\ket0$ by expansion into connected components.
For degrees at most $m$ no connected component of a chosen subset
can exceed the size cutoff. Products on distinct components act
on disjoint registers, which proves the stated coefficient identity
including scalar components. The exponential tail at one costs at
most $e\sum_{j>m}r_*^{-j}\le\ell^{-3km}$. In the application to the
prescribed patch, the reset and disjointness conditions leave its
registers in their product reference input. The low-degree comparison
error therefore multiplies the all-reset patch vector, whose
direct-sum norm is at most two by \eqref{eq:engine-reset}.
The omitted true terms, with at least $m+1$ differences, cost at most
$2\sum_{j>m}\binom{|M|}{j}\zeta^j$ by that same estimate. Together
these are at most $\ell^{-2km}$. Only the low-degree comparison
uses cleanliness. Restricting the direct sum to the event in question
can only decrease the other bounds.
\end{proof}

\begin{lemma}[Cancellation across the boundary of a group]\label{lem:engine-cancel}
For a group $R$ let $K[R]$ contain the terms of $K$ whose label
$S$ has $R(S)\cap R\ne\varnothing$, including scalar terms.
On the retained words there are rank-one local directions in each
group such that the projections $Q_R$ off these directions satisfy
\eqref{eq:engine-parent}.
\end{lemma}
\begin{proof}
By \Cref{lem:engine-centers}, a nonsingleton group is the union of
fewer than $m$ balls of radius $25m$. For a candidate component
$\mathcal C$ put $d_{\mathcal C}(z)=\min_{x\in\mathcal C}\dist(z,x)$
in the register graph. Then $R=\{d_{\mathcal C}\le25m\}$, whether
or not its balls overlap. Any label through $R$ has an anchor within
one step of it. By \Cref{lem:engine-growth,lem:engine-log},
$\norm{K[R]}\le C\ell^{k+2}\eta_0$ and $\norm{e^{\pm K[R]}}\le2$.
Fix the component first and restrict to words producing it.
For $0\le j<m$ take the layers of tiles whose anchors have levels
\[
 [13m+4j,13m+4j+2]\quad\text{and}\quad
 [33m+4j,33m+4j+2]
\]
respectively in the inner and outer family. Every anchor from level
$13m$ through $37m$ is clean. It is farther than $10m$ from these
centers and at least $150m-37m$ from every other selected center.
A tile reaches at most one level beyond its anchor, so tiles strictly
on opposite sides of a layer have disjoint register sets.
Empty layers cause no problem. For the products $L_j,B_j$ in
either family, indexing its layers by $[m]$, use
\[
 \prod_j L_j=
 \sum_{\varnothing\ne S\subseteq[m]}(-1)^{|S|+1}
       \prod_{j\in S}B_j\prod_{j\notin S}L_j+\prod_j(L_j-B_j).
\]
The remainder costs at most $(3\ell^{k+2}\zeta)^m$ in direct-sum
norm by the nonempty expansion on each layer. Even with $2^m$ choices
in the other family the total remainder error is at most $\ell^{-10km}$.
Fix nonempty reset subsets $s,t$ in the two families.
Use the open middle $M$ strictly between the outermost inner reset
and the innermost outer reset. Its tile set and the reset set $Q$
are now fixed independently of the word. They have total size at
most $m\ell^k\le\ell^{k+2}$ by \Cref{lem:engine-growth}.
No tile outside $M\cup Q$ meets a register of $M$, by the layer
separation. All tiles in $M$ are clean on the component event.
Thus the replacement in \Cref{lem:engine-log} costs at most
$4^m\ell^{-2km}$ summed over pairs of reset choices.

Apply $e^{-K[R]}$. The middle exponential becomes $e^{K_M-K[R]}$
by commutativity. We detail the support argument, working with
labels before dropping scalar terms. For every connected retained
label $S$, a path along the overlapping register cliques gives
$\diam R(S)\le |S|\le m$. The function $d_{\mathcal C}$ is
$1$-Lipschitz. If $R(S)$ meets both $R$ and its complement, all
its levels, including those of its anchors, therefore lie in
$[24m,26m]$. The last possible inner reset ends below $17m$ and
the first possible outer reset starts at $33m$. Hence $S\subseteq M$.
Its coefficient in $K_M$ agrees with its coefficient in $K[R]$
by restriction compatibility, so it cancels exactly.

If $R(S)\subseteq R$, the coefficient left after subtraction is
zero unless $S$ was excluded from $M$ at its inner edge, a decision
depending only on $s$. If $R(S)\cap R=\varnothing$, membership in
$M$ depends only on $t$ and no subtraction occurs. These statements
also assign the scalar coefficients unambiguously. The untouched
inside factors depend only on $s$ and the outside ones only on $t$.
Consequently at each fixed word the resulting vector factors as
$c_w X_s\otimes Y_t$. The two signs in the layer expansion multiply,
so the sum over $s,t$ is one product vector, even in the presence
of cancellations. The discarded errors are multiplied by at most two
under the local inverse.

For a register outside all component balls use its own distance
and just one family starting at $3m+4j$. Every anchor up to $7m$
is clean by the $25m$ exclusion. Take as $M$ everything inside the
innermost chosen reset. Every label touching this register lies
within $m$ of it and cancels, leaving the reference direction.
If a component ball itself is a singleton the component argument
still applies.

Let $Q_R$ project off this local direction in each word, choosing an
arbitrary unit direction for a zero approximating vector. The error
per prescribed group is at most $\ell^{-km}$ in restricted direct-sum
norm. There are at most $n+n\sum_{j\le m}[4(\ell^k+1)]^{j-1}$
possible groups. Consequently on retained words
\begin{equation}\label{eq:engine-parent}
 \sum_w\sum_{R\ {\rm in}\ w}\norm{Q_R e^{-K[R]}\Psi_w}^2
        \le \eps^2/10^4
\end{equation}
for large $\ell$. Indeed the squared error per prescribed group is
at most $\ell^{-2km}$, and multiplication by the displayed group
count gives $o(\eps^2)$ since $m\ge\log(100n/\eps)$.
No choice of a group was made inside a bound for an unrestricted
direct sum.
\end{proof}

\subsection{Gapped Paths and Geometric Gates}

\begin{proposition}[Gapped parent paths]\label{prop:engine-gap}
For each retained word both constructions yield a differentiable
local positive parent path with a unique ground direction and gap
at least $1/2$. The initial direction is a product over groups.
The final direction represents the exact filtered vector in (a),
and in (b) replacing all retained vectors by these directions costs
at most $\eps/10$ in trace norm with their original probabilities.
\end{proposition}
\begin{proof}
For case (b) use commuting idempotents
\[
 D_R(s)=e^{sK}Q_R e^{-sK}=e^{sK[R]}Q_R e^{-sK[R]},\qquad
 \mathcal H(s)=\sum_R D_R(s)^\dagger D_R(s),\quad 0\le s\le1.
\]
Their common kernel is one-dimensional by similarity. Both
$\norm{D_R-Q_R}$ and $\norm{D_R'}$ are $O(\ell^{k+2}\eta_0)$.
The support is in the $m$-neighborhood of $R$ and meets at most
$\ell^{k+2}$ such supports by the ball count. Thus the maximum row
sum of $\norm{[D_R,D_S^\dagger]}$ is $O(\ell^{2k+4}\eta_0)$.
For any commuting idempotents,
\[
 \mathcal H^2=\sum_{R,S}(D_R D_S)^\dagger(D_R D_S)
             +\sum_{R,S}D_R^\dagger[D_R,D_S^\dagger]D_S .
\]
The diagonal of the first sum is $\mathcal H$. Apply the symmetric
row-sum bound to the numbers $\norm{D_R\psi}$ in the second sum.
This proves $\mathcal H^2\ge\mathcal H/2$.
By \eqref{eq:engine-parent} the total squared projection loss onto
the excited spaces at $s=1$ is at most $8\eps^2/10^4$.
Replacing each retained vector by the normalized ground vector with
the actual word probability costs at most twice the square root of
that loss in trace norm, by Cauchy--Schwarz before renormalization.

For (a) use the same idempotent proof directly on the resource
registers, with $Q_i$ projecting off their independent purifications
and similarity by $S(s)=\prod_v(I+s(T_v-I))$. Only $h_0=O(\ell)$
factors touch register $i$. All others commute with $Q_i$ and with
the touching factors. Put $\xi=\delta+6\norm E$ and denote the
touching product by $S_i$. Then
\[
 \norm{S_i-I}\le e^{h_0\xi}-1,\quad
 \norm{S_i^{-1}}\le(1-\xi)^{-h_0},\quad
 \norm{S_i'}\le h_0\xi e^{h_0\xi}.
\]
Hence $S_iQ_iS_i^{-1}$ differs from $Q_i$ by $O(h_0\xi)$ and
its derivative has that same bound. Its support is the closed
neighborhood in a register graph of degree at most $d_0h_0$.
There are at most $(1+d_0h_0)^2$ overlapping supports, giving
commutator row sum $O(h_0^3\xi)$. Thus small enough $c_0$ in
\eqref{eq:engine-order} and $z=o(\ell^{-3})$ give the same gap.
Here the final kernel contains the exact filtered vector.
\end{proof}

\begin{proposition}[Gate extraction]\label{prop:engine-gates}
The paths of \Cref{prop:engine-gap} yield a bounded number of gate
layers of range $\polylog(n/\eps)$ preparing the final ground
directions from product states with trace error at most $\eps/10$.
No bound on the Hilbert dimensions of resource registers is required.
\end{proposition}
\begin{proof}
Anchor each resource in its geometric support, allowing several
registers at a site. In either construction the term diameters,
norms, derivative norms, weighted overlap and local anchor densities
are at most polylogarithmic. Let $\gamma_0=1/2$,
$B=1+\sum_i\sup_s\norm{\mathcal H_i'(s)}$,
$L=\log(10^4 B(n+1)/\eps)$, $\sigma=\sqrt{2L}/\gamma_0$,
$T=2\sigma\sqrt L$. For a centered Gaussian density $f_\sigma$ of
variance $\sigma^2$ use the spectral flow \cite{HastingsWen2005}
\[
 K_s=\int f_\sigma(t)\int_0^t e^{iu\mathcal H(s)}
      \mathcal H'(s)e^{-iu\mathcal H(s)}\dd u\dd t.
\]
On the ground vector in parallel phase, the matrix elements of $iK_s$
to energy $E>0$ have multiplier $-(1-e^{-\sigma^2E^2/2})/E$
on $\mathcal H'$, and the ground entry vanishes. Differentiating the
ground equation bounds the vector residual by $B e^{-L}/\gamma_0$.
Truncating $|t|>T$ costs at most $B\sigma\sqrt{2/\pi}e^{-2L}$.

For a finite-range propagator let $\chi$ bound the sum of supremum
term norms meeting any term support or the initial seed. The
Lieb--Robinson iteration bounds the commutator with a unit exterior
operator by twice the seed norm times
$\sum_{j\ge l}(2\chi |u|)^j/j!\le e^{2e\chi|u|-l}$ if at least $l$
successive supports are required. Indeed remove the commutator with
terms meeting the current support by unitary conjugation and iterate
the remaining integral over touching terms. Haar averaging on the
exterior gives the same truncation bound. Localize each evolved
derivative to $(\lceil 2e\chi T+3L\rceil+2)$ term diameters.
The integrated error is at most $2BT e^{-3L}$. The new generator
has polylogarithmic range $r_1$, weighted overlap $\chi_1$ and
total norm sum at most $BT$.

Split its unit-time evolution by vertical cuts spaced between $4w$
and $8w$ with $w=(\lceil2e\chi_1+3L\rceil+5)r_1$. Use the strip
evolutions and the interaction-picture evolution of the deleted terms,
localizing each conjugated seed to a radius $w$ neighborhood of its
support (increase spacing by a fixed factor if needed). This costs
at most $2BT e^{-3L}$ and leaves disjoint correction strips. The
localized terms retain polylogarithmic weighted overlap by anchor
density. Repeat in the transverse direction for both layers with
the new bounds, at additional cost at most $4BT e^{-3L}$. This gives
at most four layers of polylogarithmic rectangles for the flow alone.
The integrated flow errors above, doubled for pure-state trace
distance, total less than $\eps/10$ with the displayed $L$,
since $T=O(L)$ and $B e^{-L}\le\eps/(10^4(n+1))$.
\end{proof}

\begin{proof}[Conclusion of the proof of \Cref{thm:engine}]
The positive splitting and percolation estimates reduce the square
to the retained resource configurations. In (a) use
\Cref{lem:engine-effects} and the direct filter path. In (b)
\Cref{prop:engine-minimax} and \Cref{lem:engine-mean} give the simultaneous
estimate, and \Cref{lem:engine-centers,lem:engine-log,lem:engine-cancel}
give the input to the grouped path. In both cases use
\Cref{prop:engine-gap,prop:engine-gates}. Resource preparation,
routing and restoration of the isometries require a bounded number
of additional layers by grouping anchors in squares comparable to
the largest diameter and coloring their enlargements. For the
earlier extracted rotations use the same two-direction blocking on
the truncated Hermitian generators, with duration one, total norm
sum $O(n)$, polylogarithmic range and overlap. Take their errors
and the cut and discard costs together below $\eps/5$ by enlarging
the fixed cutoff constants. Renormalizing retained probabilities
costs at most twice the discarded mass. Averaging the branch
preparations with their trace weights and discarding environments
now gives total error less than $\eps$. The purely local all-input
condition implies (b) by inclusion of the two input sets.
\end{proof}

\subsection{Auxiliary Comparisons for the Local Problem}

\begin{lemma}[Product penalty and two tests]\label{lem:engine-quantile}
Let $\gamma$ be a density within trace norm $\eta$ of a separable
density $\tau$ on $p$ parties. Let $W=\bigotimes_i W_i>0$ satisfy
$\Tr W\gamma=1$. For $L>0$, $0<\kappa<1$ there is a separable
subnormalized $\tau'$ supported on $W\le L$ with
\[
 \trnorm{\gamma-\tau'}\le \eta+
 \frac{\eta+\Tr\gamma\,1_{W>L}}{\kappa^p}+2\sqrt{p\kappa},
 \qquad \Tr W\tau'\le1+L\eta .
\]
If $Q_0,Q_1$ are normalized product tests on a state $\rho_U$, both
tilted states $\gamma_i=\sqrt{Q_i}\rho_U\sqrt{Q_i}$ have such
comparisons and $\mu=\trnorm{\sqrt{Q_0}\rho_U\sqrt{Q_1}}$, then
\[
 d_\rho((Q_0+Q_1)/2)\le C_p\max(\eta,\mu)^{1/(8p)}.
\]
\end{lemma}
\begin{proof}
In each product branch of $\tau$ choose upper $\kappa$-quantiles
$\lambda_i$ of the local spectral laws (mass above at most $\kappa$,
mass at or above at least $\kappa$). Discard branches with
$\prod\lambda_i>L$. Their probability is bounded by the second term
by independence. On each remaining branch apply the product projection
onto $W_i\le\lambda_i$. Gentle projection costs $2\sqrt{p\kappa}$.
Each compressed $W$ is bounded by the same $\min(W,L I)$, giving
the penalty after summation.

For the second assertion apply this to $\gamma_i$ and
$W=Q_i^{-1/2}Q_{1-i}Q_i^{-1/2}$. Polar decomposition gives
$\Tr\gamma_i\sqrt W\le\trnorm{\sqrt W\gamma_i}=\mu$.
Thus the tail is at most $\mu/\sqrt L$. Undo each local filter
on its truncated comparison and add the resulting two separable
operators. Each contributes mass at most $L$ to the opposite test,
by support, and off-diagonal trace norm at most $\sqrt L$ by
Cauchy--Schwarz. For any Hermitian error $Z$ its joint weighted norm
equals half the trace norm of the block matrix
$[\sqrt{Q_i}Z\sqrt{Q_j}]_{i,j=0,1}$, by the polar decomposition of
the vertical stack of the roots. Hence the cost is at most the first
displayed error plus $L+\mu+2\sqrt L$. Take $L=\max(\eta,\mu)$
and $\kappa=L^{1/(4p)}$ when $0<L<1$, using the trivial bound or
a limit at the endpoints.
\end{proof}

For a product input test and a product penalty, taking
$L=\eta^{-1/2}$ and $\kappa=\eta^{1/(4p)}$ in the first assertion
works since $\Tr\gamma\,1_{W>L}\le1/L$. This gives accurate
approximation under the first test and bounded mass under the second.
Product inputs alone do not form the convex set in the minimax proof.

The following auxiliary estimate illustrates the cost of reattaching
a cut. It is independent of the proof of \Cref{thm:engine}.

\begin{proposition}[Auxiliary transport of a signed witness]\label{prop:engine-signed}
Let $\Omega=\bigotimes_i e^{-H_i/2}$ on disjoint sectors with the
usual bounded local interactions. Let $Q>0$ on the union of the
terminals $U_i$ satisfy \Cref{def:ball-bound} and $W$ be block-positive there
with $-Q\le W\le Q$. For probe regions $B_i$ distant by $g$ from
$U_i$ in each sector, put
\[
 Z=\Tr Q\Omega^2,\quad L_B=Z^{-1}\Tr_{B^c}\Omega W\Omega,\quad
 S_B=Z^{-1}\Tr_{B^c}\Omega Q\Omega .
\]
Then $-S_B\le L_B\le S_B$, $L_B$ is block-positive and its distance
to the positive separable cone is at most $C(1+n)^k e^{-cg}$ for
fixed $p$. With widening separation (at most $O(r^2)$ sites within
distance $r$ of both $U_i$ and $B_i$ for $r\ge g/2$ in each sector)
and $Q$ a sum of $j$ products of
positive operators the bound is $C(1+\sqrt{\log(2j)})e^{-cg}$.
\end{proposition}
\begin{proof}
Product tests pull back to positive products. For the quantitative
assertion form a classical bit with blocks $\Omega T_\pm\Omega/(2Z)$,
$T_\pm=Q\pm W/2$. Its difference on $B$ is $L_B/2$. Both roots have
the ball bound by $Q/2\le T_\pm\le3Q/2$, since
$O^\dagger T_\pm O\le 3 e^{2C(1+r)}\norm O^2 T_\pm$
for a radius-$r$ insertion. By the joint boundary estimate
\eqref{eq:C-local} of \Cref{thm:C}, on the
exterior of inner terminal collars this flagged density is exponentially
close to a Gibbs state with a single additional term on the terminals
and flag. Indeed for $H_0=\sum_i H_i$ and
$P_\pm=P(H_0,\sqrt{T_\pm})$ the blocks before normalization obey
\[
 \Omega T_\pm\Omega=P_\pm^\dagger
        \sqrt{T_\pm}\,\Omega^2\sqrt{T_\pm}P_\pm .
\]
Localize each $P_\pm$ on the traced collars and combine the two
localized logarithm corrections diagonally in the flag. A single
joint correction on the entire union is allowed. In ordinary
geometry take collars of radius $g/12$, and in widening geometry
take $8\dist(x,U_i)<\dist(x,B_i)$. The sum in the localization
estimate costs a polynomial volume factor in the first case and
only $C e^{-cg}$ in the second. The unitary error is applied to the
normalized blocks. For the logarithm error use the Gibbs variational
bound and Pinsker on the combined flagged state. No product splitting
of the joint $T_\pm$ is used.

Use the local list construction of \Cref{sec:separability} on the
$B_i$ with the flag untouched. Choose all channels on the approximating
Gibbs state and start on the true flagged source. The initial error
is paid once by trace contractivity. The exceptional interaction is
in the exterior for every recovery and half-time comparison. The
source information is at most $2n\log d+2\log2$, or $\log j+2\log2$
in the second case, since dropping the bit gives a mixture of $j$
product states across sectors. Every operation on the lists acts
separately by sector, so the signed difference on entire lists remains
block-positive at every stage. In the infinite exchangeable limit the
two positive blocks have measures on tuples of single-copy densities.
Their difference integrates every product of nonnegative continuous
functions nonnegatively. Indeed on each list measure an informationally
complete observable on each copy and evaluate the function of the
empirical frequencies, using a continuous nonnegative extension from
the compact image of the density space. The law of large numbers gives
the assertion. Product partitions of unity then give a positive
difference measure. The final local channels preserve its separability.
The trace costs in \Cref{sec:separability} applied before taking the
bit difference give the stated estimates.
\end{proof}
Testing this last bound on a positive seam operator $Y$ costs a
factor $\norm Y$. It supplies no uniform estimate relative to
$\Tr Y S_B$, which can be very small.

\section{Separability of Distant Thermal Regions}\label{sec:separability}

Here $\gamma=e^{-J}/Z(J)$, with temperature absorbed into $J$.
We call the distance to the trace-one separable states $\delta_{\rm sep}$.
Constants below may change when a fixed fraction of a buffer is spent.
We use the following estimate, including in situations where the
individual regions have exponentially large Hilbert dimension.

\begin{theorem}[A]\label{thm:A}
On a finite lattice in fixed dimension, for regions at mutual distance
$r$,
\[
 \delta_{\rm sep}(\gamma_{\cup_i A_i})\le C(1+n)^q e^{-cr}.
\]
For the planar corner geometry and regions inside the $1/3$ cells
containing the contacts, the bound for fixed $p$ improves to
$C(1+g+\log(2H_{\rm side}))^q e^{-cg}$. Both estimates allow arbitrary
additional Hermitian terms separately inside the target regions.
They also hold for the corresponding marginals of $\ket{\sqrt\gamma}$
on the doubled regions. For an ordinary local Hamiltonian one may
instead apply a product filter obeying \eqref{eq:setup-ball} on the
contacts, normalizing afterwards. This gives the same bounds for
the filtered density, and for the distance \eqref{eq:def-dQ} for
that normalized product weight. The ordinary single-copy estimate
allows $p\le n$ at $r\ge C_0\log(2n)$.
\end{theorem}

A region can be enlarged first and then traced down. We take all
cells large enough to contain any indicated exceptional interactions.
For ordinary separation the collars below use successive small fixed
fractions of $r$. For widening separation write
$V_i(a)=\{d_i\le a b_i\}$ with $d_i$ distance to $K_i$ and $b_i$
distance to the other contacts. For $0<a<b<1$, $x\in V_i(a)$,
$y\notin V_i(b)$ imply
$(b-a)b_i(x)\le(1+b)\dist(x,y)$, and $b_i(x)\ge g/(1+a)$.
Thus the successive boundaries at distinct fixed ratios are separated
by $\Omega(g)$. Sites within $u$ of both boundaries number $O((1+u)^2)$
by \Cref{sec:setup-widening}. These observations apply on either side
of an annular band. They justify all the midpoint counts below.

\subsection{Two Consequences of the Ordered Real-Time Estimate}

For a partition $D,B,C$ with mediator $B$, use the ordered factor norm
of \Cref{app:kim}, with left factors in $DB$ and right factors in $BC$.
Write
\[
 E=\int_\R\frac{\pi\log\norm{\gamma^{it}}_{\rm ord}}
                      {\sinh^2(\pi t)}\dd t .
\]
We recall the quantitative form used here. Let $U(t)=e^{-itJ}$.
Split $B=B_L\sqcup B_R$ and put $L=DB_L$, $M=B_R C$.
Require that every term crossing $L,M$ be supported wholly inside
$B$, with no term meeting both terminals. Write $\mathcal W$ for
the crossing supports, $W=\sum_{X\in\mathcal W}h_X$ and
$r_X=\dist(X,D\cup C)$. In each application take the distance
bisector inside the buffer. For separation $r$ between the terminals,
the two distance functions are $1$-Lipschitz and their sum is at
least $r$. On a crossing support their difference is at most twice
the interaction range, so $r_X\ge r/2-r_H$. Thus all crossings
lie more than $2r_H$ from both terminals once $r>6r_H$.
All uses below have this clearance for sufficiently large separation.
Arbitrary extra terms stay within individual terminals.
Consequently $J=J_L+J_M+W$ and $J_{BC}=J_{B_L}+J_M+W$
as required by \Cref{ass:kim-geometry}. We have
\begin{align}
 I_0(t)&=C_1\sum_{X\in\mathcal W}\norm{h_X}
   \int_0^{|t|}\min(1,vs e^{vs-\mu r_X})\dd s, \notag\\
 \log\norm{U(t)}_{\rm ord}&\le I_0(t),\qquad
 \norm{U(t)-U_0(t)}_{\rm ord}\le e^{I_0(t)}-1 ,
 \label{eq:A-ordered}
\end{align}
where $U_0=U_L U_{B_L}^\dagger U_{BC}$ uses restricted evolutions.
For precision, the variation-of-constants estimate in \Cref{lem:kim-factor}
can be made in the stronger norm with left factors on $L$ and right
ones on $BC$. Left multiplication by either an $L$ or $M$ unitary
and right multiplication by a $BC$ unitary preserve it. For
$P=U_L U_M$, $Q=(U_{B_L}U_M)^\dagger U_{BC}$, the derivative of
$P^\dagger UQ^\dagger$ is $-iP^\dagger(WU-U\tau_t^{BC}(W))Q^\dagger$.
Write $G(t)$ for the stronger-norm supremum over the time-dependent
class of \Cref{lem:kim-lr}. In the recursion \eqref{eq:kim-iter}
the active site stays in $B$ until the commutator with $J-J_{BC}$
terminates the branch, or until the first visit to $C$. In the
latter case expand the defining difference into its two terms and
stop before commuting with any exceptional term. Moving product
unitaries to the left conjugates the intervening Hamiltonians inside
the same class. The time intervals partition $[0,t]$, so a stopped
branch costs at most $2G(t)$ times its coefficient. A branch from
$X$ requires at least $r_X/r_H$ steps. The ordered simplex sum gives
$C\norm{h_X}G(t) vt e^{vt-\mu r_X}$, while expanding the two original
terms immediately gives $C\norm{h_X}G(t)$. Taking the smaller yields
$G(t)\le1+\int_0^t I_0'(s)G(s)\dd s$ for $t\ge0$.
Gr\"onwall gives $G(t)\le e^{I_0(t)}$ and the integrated difference
is at most $\int_0^t I_0'(s)e^{I_0(s)}\dd s=e^{I_0(t)}-1$.
Use $-J$ for negative times. This is the midpoint version of
\Cref{prop:kim-growth}. Integration with the kernel defining $E$
gives $E\le C\sum_{X\in\mathcal W}\norm{h_X}e^{-c r_X}$
by \Cref{thm:kim-midpoint},
splitting the integral for each $X$ at $\mu r_X/(2v)$.

\paragraph{Rotated amplitudes.}
Set $\sigma=\gamma_B$, $s=1/2+it$ and
$f(z)=\Tr(\sigma^{z-1}\gamma_{DB}^{1-z}\gamma^z\gamma_{BC}^{1-z})$.
By the ordered interpolation of \cite{Kim2026} in \Cref{prop:kim-analytic},
$f(0)=1$, $f'(0)=I(D:C|B)_\gamma$ and
$|f(it)|\le\norm{\gamma^{it}}_{\rm ord}$. On the other edge
$f(s)=\Tr(P_s^\dagger\gamma^s)$ for
$P_s=\gamma_{DB}^s\sigma^{-s}\gamma_{BC}^s$.
Both matrices have unit Hilbert--Schmidt norm by tracing $D,C$.
Keeping both Poisson kernels gives
\begin{equation}\label{eq:A-poisson}
 I(D:C|B)_\gamma+
 \int_\R\frac{-\pi\log|f(1/2+it)|}{\cosh^2(\pi t)}\dd t\le E .
\end{equation}
Indeed the right-edge kernel at $x$ is
$\sin(2\pi x)/(\cosh(2\pi t)+\cos(2\pi x))$. Divide by $x$ and
apply Fatou to its nonpositive log term with sign reversed, using
dominated convergence for the left majorant. Boundary zeros follow
by subharmonic regularization. Averaging both signs on $[-1,1]$
gives a common $t$ for which, up to independent phases,
\begin{equation}\label{eq:A-amplitude}
 \gamma^s\simeq\gamma_{DB}^s\sigma^{-s}\gamma_{BC}^s,\qquad
 \gamma^s\simeq\gamma_{BC}^s\sigma^{-s}\gamma_{DB}^s
\end{equation}
to Hilbert--Schmidt error $u=C\sqrt E$. The second uses the adjoint
at $-t$. For finitely many splits use the sum of the nonnegative
defects divided by their respective bounds, taking a limit for zero
bounds. This retains the individual rates with an amplitude constant
growing as the square root of the number of splits, as in
\Cref{cor:kim-amplitude}. For growing $p$ in the single-copy estimate
we choose the time separately for each channel.

\paragraph{A half-time estimate.}
For separated $A,B$ write $X_s$ for the marginal on $A,B'$ of
$\ket{\gamma^s}$, where primes denote the reference in a product
vectorization basis. In ordinary geometry restrict this intermediate
estimate to $r\ge C_0\log(2n)$. We claim, uniformly for $|t|\le1$,
\begin{equation}\label{eq:A-kms}
 \trnorm{X_s^{T_{B'}}-\gamma_{AB}}\le e_0,
 \qquad e_0=C e^{-cg}\ \text{or}\ C(1+n)^q e^{-cr}
\end{equation}
in the two geometries. For this paragraph $A,B$ are the two terminals
in \eqref{eq:A-ordered}. Include any other exceptional supports in
the far terminal before tracing them out. For a joint contraction
$W=\sum_j A_j\otimes B_j$ form
$f_W(z)=\sum_j\Tr\gamma U(z)A_j U(-z) B_j$.
The value at $x+i$ has $B_j$ on the left of $U(x)A_jU(-x)$ by
cyclicity. For an ordered term $LR$ of $U(x)$ the two requisite
identities are
\[
 \sum_j A_j R^\dagger L^\dagger B_j=R^\dagger W L^\dagger,
 \qquad \sum_j B_j L R A_j=L W R.
\]
Thus each edge value has modulus at most $e^{I_0(x)}$. Replacing
$U$ by $U_0$ in each costs at most $2(e^{I_0(x)}-1)$ by using
the ordered bound on the inside factor and ordinary norm outside.
The resulting values coincide since the evolved $A_j$ commute with
$B_j$. In particular $f_W(i)=f_W(0)$.

In the widening case $I_0(x)\le C(1+|x|)^3$ by splitting the sum
at $r_X=2v|x|/\mu$, and $I_0(x)\le Cx^2 e^{-cg}$ for $|x|\le2T$,
$T=\alpha g$ with sufficiently small $\alpha>0$. On the strip
$0\le y\le1$ the harmonic majorant
\[
 \log 2+C' e^{-T}\cosh x\cos(y-1/2)
\]
dominates $\log|f_W(x+iy)|$ on the horizontal edges and on sufficiently
distant vertical ends by finite-volume boundedness. Hence the function
is uniformly bounded on the two vertical sides at $\pm T$.
In ordinary geometry use $T=\alpha r$, a factor $n$ in the edge
estimates and the second majorant term, and sides at $\pm T/2$.
If $n e^{-T/2}$ or the short-time bound is too large the asserted
polynomial-times-exponential bound for the application below can
instead be obtained by taking the trivial separability estimate for
that range of $r$. For \eqref{eq:A-kms} itself we use only the
regime $r\ge C_0\log(2n)$ in ordinary geometry.

Integrate $(f_W(z)-f_W(0))/\sinh(2\pi z)$ on this rectangle.
The only interior pole is at $i/2$ with residue
$-(f_W(i/2)-f_W(0))/(2\pi)$. The paired horizontal integrals use
the edge difference $O(x^2 e^{-cg})$ and the vertical contributions
are exponentially small. To cover real shifts integrate
$f_W(z)/\sinh^2(\pi(z-a-i/2))$ for $|a|\le1$. The residue is
$f_W'(a+i/2)/\pi^2$ and the denominator on both edges is
$-\cosh^2(\pi(x-a))$. This bounds the derivative at the same rate.
Finally $f_W(-t+i/2)=\Tr X_s W^{T_B}$ and $f_W(0)=\Tr\gamma_{AB}W$,
proving \eqref{eq:A-kms} by duality in the stated regime.

\subsection{A Channel with a Bounded Transpose}

Return to $A\subset D$ with $B$ the surrounding mediator of the
split $D,B,C$. In applying \eqref{eq:A-kms} this same $B$ is the
distant terminal relative to the smaller target $A$, with the
intervening part of $D$ providing the buffer. The channel
from $B$ appending identity on $D$, acting by congruence with
$\gamma_{DB}^s\sigma^{-s}$, then retaining $A$, preserves trace by
$\Tr_D\gamma_{DB}=\sigma$. The first comparison in
\eqref{eq:A-amplitude} gives error at most $2u$ on $\gamma_{BC}$
against $\gamma_{AC}$. On $\ket{\sigma^s}$ its weighted Choi state
is the $A,B'$ marginal of $\ket{\gamma_{DB}^s}$. By the second
comparison this is within $2u$ of $X_s$, since
$\gamma_{BC}^s\sigma^{-s}$ with a pair appended on $C,C'$ acts
isometrically on the first copy. The channel $\Lambda$ defined
instead by weighted Choi $X_s$ therefore has error at most $4u$
on the same input. Indeed every extension of $\sigma$ is obtained
by a channel on the purifying register. Switching to $\ket{\sqrt\sigma}$
just conjugates the weighted Choi by a reference unitary, preserving
the negative mass after partial transposition.

Denote this last weighted Choi by $X$, the ordinary Choi by
$J=(I\otimes\sigma^{-T/2})X(I\otimes\sigma^{-T/2})$ and put
\[
 N=(X^{T_{B'}})_-,\quad E_0=(I\otimes\sigma^{-1/2})N
        (I\otimes\sigma^{-1/2}),\quad Z_0=\Tr_A E_0 .
\]
Here $\Tr\sigma Z_0=\Tr N\le e_0$ by \eqref{eq:A-kms} and
$J^{T_{B'}}+E_0\ge0$. For $P=1_{Z_0\le\sqrt{e_0}}$ replace the
channel by
$\Lambda_1(Y)=\Lambda(PYP)+\Tr((I-P)Y)\xi$, with $\xi$ any density.
On any extension of $\sigma$ this costs at most $3e_0^{1/4}$ by
gentle projection. The Choi of the channel composed with input
transpose is
\[
 (I\otimes P)J^{T_{B'}}(I\otimes P)+\xi\otimes(I-P).
\]
Adding the compression of $E_0$ makes it positive, and the added
operator has output partial trace at most $\sqrt{e_0}I$. The
transposed channel is thus a difference of completely positive maps
whose adjoints have completely bounded norms at most $1+\sqrt{e_0}$
and $\sqrt{e_0}$. This follows from the norm of a completely positive
map on identity. Pullback of a joint contraction through the local
channels remains bounded after any subset transpose on the inputs
by $\prod_i(1+2\sqrt{e_i})$, where $e_i$ denotes the local $e_0$.

\subsection{Lists and the Dependence on Mutual Information}

Take disjoint neighborhoods $D_i\subset T_i=D_i B_i\subset T_i N_i$,
where adjoining symbols denote unions of disjoint registers.
Recover $T_i$ from $N_i$ against its whole exterior with trace error
$w_i$ by \Cref{app:kim} and \cite{JungeRennerSutterWildeWinter2018}.
Use $k=6l$ successive recoveries on each $N_i$, retaining fresh
$B_i$ outputs and symmetrizing the lists. A one-from-each marginal
is within $k\sum_i w_i$ of the original mediator marginal. Later
trace-preserving steps are invisible after tracing their outputs,
and each earlier step with outputs discarded costs $w_i$ on the
unconditional input. Telescope across the disjoint neighborhoods by
contractivity. The same hybrid through $\Lambda_{1,i}$ costs a further
$\sum_i(4u_i+3e_i^{1/4})$ for the desired targets, since every
individual estimate retains the whole exterior.

\begin{lemma}[One output of measurement doubling]\label{lem:A-doubling}
Suppose a state on $U B^{6l}$ is exchangeable on the $B$ systems
and $I(U:B^{6l})\le J_0$. There is a channel on the list alone
giving an exchangeable list of length $12l$. For an arbitrary
binary measurement $\mathsf M$ on $U$ and one selected system $B$,
with both effects positive under partial transposition on $B$,
the initial outcome law and the final law tested by
$\mathsf M^{T_B}$ differ in $\ell^1$ norm by at most $\sqrt{2J_0/l}$.
The channel depends only on the input list marginal.
\end{lemma}
\begin{proof}
We retain the intermediate information sum in the proof of
\cite[Proposition~5.1]{JeronimoWuXu2026}, using the partial-transpose
version of \cite[Lemma~6.2 and Corollary~6.3]{JeronimoWuXu2026}.
For clarity, divide the original list into three groups of $2l$.
In each group choose independently and uniformly a prefix length
$j$ from $0,\ldots,l-1$, retain the prefix, discard the rest and
apply the forging channel of that proposition with the template
given by the marginal on $j+4l$ original sites. It returns $4l$
sites per group. Uniformly permute the $12l$ outputs.
For a single selected output only the channel on the group
containing it matters. All other channels are trace preserving with
outputs discarded. By exchangeability and the sublist property of
the forging channel, its template for this output is the marginal
on $B_1\cdots B_j B_{j+1}$ of that group. The original test may be
taken on $U B_{j+1}$. Lemma~6.2 of that work bounds the relative
entropy between its outcome law and the forged law with the
transposed test by $I(U:B_{j+1}\mid B_1\cdots B_j)$.
Pinsker, convexity under averaging and Cauchy--Schwarz give
\[
 \frac1l\sum_{j=0}^{l-1}\sqrt{2I(U:B_{j+1}\mid B_1\cdots B_j)}
 \le\sqrt{\frac{2I(U:B_1\cdots B_l)}{l}}
 \le\sqrt{2J_0/l}.
\]
The first inequality sums the conditional informations by the
chain rule. The last follows by discarding the remaining sites.
\end{proof}

Suppose each whole list has mutual information at most $J_0$ with
all other lists and the untouched side information. Double one list
at a time using \Cref{lem:A-doubling}, with $U$ consisting of the
other selected systems and any spectator. The lemma applies by data
processing. Measurements remaining positive after every subset
transpose are closed under each required transpose. The whole-list
information bounds persist since each channel is local to one list.
After $j$ complete rounds the next round costs at most
$p\sqrt{2J_0/(2^j l)}$ in outcome distance. Summing the geometric
series gives $O(p\sqrt{J_0/l})$.

Take a subsequence of even rounds so the transposes cancel. Compactness
at fixed dimensions gives consistent limiting states on all finite
sublists, separately exchangeable in each list. The infinite quantum
de Finetti theorem applied successively gives a mixture of products
of tensor powers, possibly with a residual spectator. Equivalently
one may first measure an informationally complete observable on one
infinite list, disintegrate over limiting frequencies, and repeat on
the others. For detail, the classical exchangeable outcome law has
a mixing measure obtained as a limit of empirical frequencies,
since sampling finitely many entries without replacement differs
from independent sampling by $O(k'^2/N)$ for $k'$ entries among $N$.
For several lists take their joint empirical law. The linear inverse
of the informationally complete measurement gives trace-one Hermitian
matrices almost surely (linear relations follow from their zero
second moments). Testing one further copy with a positive effect
and the others with nonnegative continuous functions of the empirical
frequencies shows positivity almost surely, using a countable dense
family of effects. The same argument with a spectator effect gives a
positive operator-valued mixing measure. Tomography now gives the
asserted representation. No dimension-dependent rate for this limit
is needed.

Pull an arbitrary output contraction back through the $\Lambda_{1,i}$.
After division by $\prod_i(1+2\sqrt{e_i})$ its two effects formed by
adding and subtracting it from identity and dividing by two are legal
measurements. Full transposition also allows a spectator transpose.
The resulting trace distance to a separable comparison is at most
\begin{equation}\label{eq:A-cost}
 \sum_i (k w_i+4u_i+3e_i^{1/4})
 + C p\prod_i(1+2\sqrt{e_i})\sqrt{J_0/l}.
\end{equation}
For a classical decomposition of the input on the $N_i$, the last
step may be applied conditionally with $J_0$ an upper bound on the
mean of the sum of the list informations by Jensen. The comparisons
to the original marginals before doubling use only the unconditional
state.

\subsection{Ordinary and Widening Buffers}

In ordinary geometry use radii $r/12,2r/12,3r/12$ for $D_i,T_i,T_iN_i$
about each $A_i$. The midpoint bounds, \eqref{eq:A-poisson} and
\eqref{eq:A-kms} give polynomial times exponential errors throughout,
with $J_0=2n\log d$ by the input dimension. Take $l=\lceil e^{c'r}\rceil$
for small $c'>0$. For $r\ge C_0\log(2n)$ the product in
\eqref{eq:A-cost} is at most two even for $p\le n$ by increasing
$C_0$. Below that scale use $\delta_{\rm sep}\le2$ with a larger
polynomial exponent.

For the planar bound $p$ is fixed and $n=O(H_{\rm side}^2)$.
Take $A_i=V_i(1/3)$,
$D_i=V_i(2/5)$, $T_i=V_i(1/2)$ and $T_i N_i=V_i(2/3)$.
The midpoint counts give $u_i,w_i,e_i\le Ce^{-cg}$ uniformly
even with separate terms in $A_i$. In the half-time argument put the
other exceptional supports on the far side together with $B_i$.
It remains to reduce the input information in \eqref{eq:A-cost}.

Let $h=M(g+\log(2H_{\rm side}))$ with $M$ large. In $N_i$ retain
$F_i=\{x\in N_i:d_i(x)>h\}$. The omitted pieces have $O(h^2)$
sites in total. The $F_i$ are separated from one another and from
all exceptional terms by $\Omega(h)$ by the ratio inequalities.
Thicken them by a sufficiently small fixed fraction of $h$.
Their joint thickened marginal is within $(1+n)^{-12}e^{-6g}$
of separable by the ordinary estimate, increasing $M$. When
exceptional terms are present all of them are in the exterior in
each recovery and in the far party of each half-time estimate.
The same error bound holds for the conditional information between
$\bigcup F_i$ and the exterior given the added collars.
Recover the exterior from the collars on the separable comparison.
The full state error is at most the initial error plus twice the
square root of the information bound. Align purifications and read
the comparison labels on the actual purification as in
\eqref{eq:engine-lift}. This gives an exact ensemble of $\gamma$ in
which the mean trace distance on $\bigcup F_i$ to products is
$O((1+n)^{-3}e^{-g})$, allowing a factor two to adjust label probabilities.
Entropy continuity \cite{Winter2016} and Jensen give bounded mean
mutual information for each far piece against the other far pieces.
Adding the omitted registers costs at most twice their log dimension
by the chain rule. Thus $J_0=O(1+h^2)$ suffices. Taking
$l=\lceil e^{c'g}\rceil$ gives the claimed widening bound.
The same proof works with annular targets lying in fixed disjoint
ratio bands, using nested bands enlarged on both sides, whenever
the successive boundaries have the stated separation and counts.

For product filters use the splitting of \Cref{thm:C} below, proved
from real-time locality independently of separability. The filtered
Gibbs Hamiltonian agrees to exponentially small norm error with
the original plus separate terminal terms. A perturbation of norm
$\delta$ changes the Gibbs density by at most $2\sqrt\delta$ in
trace norm, by the variational formula for log partition functions
and Pinsker. Inverting a product congruence on the comparison
preserves the separable cone, giving \eqref{eq:def-dQ}.

\subsection{Several Disjoint Shields and the Thermofield Double}

\begin{proposition}[Simultaneous entropy and amplitude bounds]\label{prop:A-star}
Let disjoint leaves $D_i$ have disjoint shields $B_i$ in their
complement $R$. Each split $D_i,B_i,(D_iB_i)^c$ admits the midpoint
estimate with error $\delta_i$ as in \eqref{eq:A-ordered} after
integration. Allow arbitrary separate terms inside each $D_i$ and on
$R\setminus\bigcup_i B_i$. Put $\delta_*=\sum_i\delta_i$.
For densities on $R$ and $D_i B_i$ agreeing on every $B_i$,
\begin{equation}\label{eq:A-star}
 S(\mu_R)+\sum_i S(D_i|B_i)_\mu-\mu(J)\le\log Z(J)+\delta_* .
\end{equation}
The energy uses just those marginals. For some $s=1/2+it$, $|t|\le1$,
up to phase,
\begin{equation}\label{eq:A-star-amplitude}
 \left\|\gamma^s-
   \Big(\prod_i\gamma_{D_i B_i}^s\gamma_{B_i}^{-s}\Big)
       \gamma_R^s\right\|_2\le C_p\sqrt{\delta_*}.
\end{equation}
\end{proposition}
\begin{proof}
Eliminate $D_1$ by the one-leaf entropy bound of \Cref{cor:kim-oneleaf},
keeping the prescribed leaf and optimizing the remainder subject
to its $B_1$ marginal $b_1$. For the Hamiltonian $J'$ remaining
after assigning every term meeting $D_1$ to the leaf, the constrained
maximum of entropy minus energy is
\[
 \inf_{Y_1=Y_1^\dagger\ {\rm on}\ B_1}
     [\log Z(J'+Y_1)+\Tr b_1Y_1].
\]
This is closed concave duality, since the constrained maximum is
concave and upper semicontinuous on the compact marginal space.
It holds also with several disjoint prescribed marginals and separate
multipliers, including singular marginals. For each $Y_1$ apply
induction to the remaining leaves. The added field lies entirely in
their exterior and its expectation cancels. This proves
\eqref{eq:A-star} with the ordinary variational principle as base.

Let $\xi_j$ be the true marginal on $R_j$ after the first $j$ removals
and $J_j$ the corresponding restriction. Its constrained entropy
minus energy deficit, fixing the first $j$ shield marginals, is at
most $\sum_{i\le j}\delta_i$. Indeed use \eqref{eq:A-star} for just
those leaves with their actual marginals and the optimizing remainder.
For the original state the same entropy sum is at least the full
entropy by strong subadditivity. Taking an approximate dual minimizer
as above thus gives a Gibbs state $\kappa_j$ for $J_j$ plus separate
fields on the removed leaves' shields, with
$D(\xi_j\Vert\kappa_j)\le\sum_{i\le j}\delta_i+\delta'$ for arbitrary
$\delta'>0$. Take $\kappa_0=\gamma$.

Apply \eqref{eq:A-amplitude} on $\kappa_j$ to leaf $i=j+1$ at a
common $t$. It identifies $\ket{\kappa_j^s}$ to the indicated error
with the isometric image of $\ket{[(\kappa_j)_{R_{j+1}}]^s}$,
appending a pair on $D_iD_i'$ and applying
$(\kappa_j)_{D_iB_i}^s(\kappa_j)_{B_i}^{-s}$ on the physical copy.
For densities $a,b$,
\[
 \hsnorm{a^s-b^s}\le|1+2it|\,\hsnorm{\sqrt a-\sqrt b}
      \le |1+2it|\sqrt{D(a\Vert b)}.
\]
The first estimate is scalar Lipschitz continuity between the two
eigenbases. The second follows by Jensen on probabilities
$a_k|\braket{k}{l}|^2,b_l|\braket{k}{l}|^2$ in those bases.
Thus both vectors can use the true marginals instead by data
processing. The isometry can likewise use the true marginals.
Indeed its replacement error on the input vector depends only on
the $B_i$ marginal, so test it on $\ket{\gamma_{B_i}^s}$. The true
isometry produces $\ket{\gamma_{D_iB_i}^s}$, and its counterpart
does the same for the corresponding $\kappa_j$ vectors. The last
inequality bounds both changes. Telescope and let $\delta'\to0$
along a convergent subsequence of times and phases.
For any fixed number of geometries we may choose a common $t$
by averaging the normalized defects as after \eqref{eq:A-amplitude}.
\end{proof}

The marginal on the doubled leaves in $\ket{\gamma^s}$ is thus within
$2C_p\sqrt{\delta_*}$ of a product of local channels on the ordinary
shield marginal $\gamma_{\cup B_i}$. Indeed the physical input of
the isometries has exactly that marginal. Use the preceding ordinary
or widening estimates on the shields, with room for their own collars.
For this comparison first enlarge each shield target by its leaf
and hence by the entire support of its own exceptional interaction.
The enlarged targets still have separated outer buffers. Obtain the
comparison there and trace back down to the shields. The cost for
the doubled assertion here is for fixed $p$.
To pass to $\ket{\sqrt\gamma}$, first enlarge the doubled targets by
another fixed fraction of the gap, or by a slightly larger ratio.
Undo the real time on the physical copy over $|t|\le1$. Cutting
between the original targets and the enlarged exteriors changes
their joint marginal by exponentially little. By Duhamel, evolve
each local cutting term under the cut Hamiltonian and commute it
with a joint target contraction, stopping the ordinary path estimate
on first arrival at a target or exceptional term. The reference is
a spectator, and the midpoint sum gives the asserted cost. After
cutting this evolution is separate on the enlarged targets.
This finishes the doubled assertion of \Cref{thm:A}.

\subsection{Strips, Grids and Erasing Faces}

\begin{corollary}\label{cor:A-strips}
The Gibbs state of a width-$w$ strip carrying its own bounded-strength
finite-range Hamiltonian has preparation range $O(w+\log(n/\eps))$.
The same holds on a grid of strips of width $w$ with separated
junctions and its own bounded-strength finite-range Hamiltonian,
for the grid spacing described below. Both assertions require the
Hamiltonian on the indicated lattice. Taking a marginal of a Gibbs
state on a larger lattice need not preserve this hypothesis.
\end{corollary}
\begin{proof}
Put $r=C\log(2n/\eps)$. Alternate retained blocks of length $2r$
and missing intervals of lengths between $r$ and $3r$, absorbing
short ends by bounded enlargements. The retained marginal is
$\eps/2$-close to fully separable by \Cref{thm:A} with growing $p$.
Prepare this mixture on disjoint blocks. Each missing interval can
be recovered using the two adjacent half-blocks by \Cref{app:kim}
and \cite{JungeRennerSutterWildeWinter2018}. These collars are
disjoint and the sum of errors is below $\eps/2$ for large $C$.
Indeed recover one interval against the full exterior and trace out
the other still missing intervals, then telescope by contractivity.
Stinespring dilation implements the parallel channels.

On a grid take filled junction squares of side $6(w+r)$ and
corridors of width $w$ centered on their respective sides. Take
corridor lengths between $2r$ and $O(w+r)$, or subdivide longer
corridors by retained blocks with the same spacing bounds. At each
end of a missing corridor take the \emph{full} radius-$r$ neighborhood
of the entire opening inside the junction, including both lateral
ends. The distance between openings on adjacent sides is at least
$6(w+r)-w-O(1)$ and opposite sides are farther apart. Thus the
neighborhoods are disjoint for large $r$. Every junction site at
distance less than $r$ from a missing corridor lies in its end
collar, and other corridors are separated by the junction layout.
The midpoint estimate of \Cref{thm:kim-midpoint} thus applies to
each such erasure on the grid, without any box-boundary estimate.
Use the same two layers, each with error budget $\eps/2$.
For intersections of uniform strips retain the corresponding
crosses and intersect these same neighborhoods with the grid.
\end{proof}

For the full square, take a grid $E$ of thickness at least $2r$
with face diameters $O(r)$ and separated open faces. Here
$r=\lceil C\log(2n/\eps)\rceil$. Assign the full radius-$r$ collars
of the faces in $E$ disjointly, increasing thickness by a constant
for lattice rounding. If the square is too small use one gate.
Parallel recovery from the exact marginal on $E$ costs at most
$\eps/2$ in trace norm by the same telescoping argument. A circuit
for that marginal at error $\eps/2$ therefore gives a full
preparation at error $\eps$ with $O(r)$ extra range. Conversely discarding faces preserves any preparation bound on the ambient square; to obtain a circuit defined strictly on $E$ itself, relocate each discarded face register into ancillas on a nearby skeleton site at distance $O(r)$ (permitted under our unbounded ancillary-dimension convention) and apply bounded-color square blocking to handle gates becoming incident to the same skeleton site, enlarging gate diameters by $O(r)$. This establishes the equivalence for this choice of grid and error budgets.
The grid corollary concerns the Gibbs state of the grid's own
Hamiltonian. Eliminating faces from a larger system can induce
interactions along the entire face boundary.

\setcounter{section}{6}

\section{Locality under Boundary Filters}\label{sec:modular}

Let $H$ be dimensionless and let $R>0$ on $K$ satisfy
\eqref{eq:setup-ball}. Define
\[
 H'=-\log(R e^{-H} R),\quad V(H,R)=H'-H,\qquad
 P(H,R)=e^{-H'/2} R^{-1} e^{H/2}.
\]
The last operator is unitary, since $P^\dagger P=I$. We have
$e^{-H'/2}=R e^{-H/2}P^\dagger$. In this section constants can depend
on the ball exponent. They do not depend on the condition number of
the entire filter.

\begin{theorem}[C]\label{thm:C}
For a single-site operator $A$ farther than twice the interaction
range from $K$,
\begin{equation}\label{eq:C-local}
 \norm{[V(H,R),A]}+\norm{[P(H,R),A]}
       \le C e^{-c\dist(\supp A,K)}\norm A.
\end{equation}
Both operators change by at most $Ce^{-cr}$ in norm if a bounded
local bond is changed at distance $r$ sufficiently large. In the
widening geometry a product filter splits the logarithm correction
into a sum, and the polar unitary into a product, up to $Ce^{-cg}$.
The switch estimate extends to arbitrary remote interactions under
the covering condition in \Cref{prop:C-remote}. Every nonzero positive
transfer input in \eqref{eq:engine-transfer} yields the ball bound
uniformly, and the resulting tilted state admits the recovery
in \Cref{cor:C-recovery}. The coherence and information estimates
are given in \Cref{prop:C-mirror,prop:C-bridges}.
\end{theorem}

\subsection{An Analytic Strip for the Relative Evolution}

Normalize $\norm A=1$ and put $d=\dist(\supp A,K)$.
Real-time Lieb--Robinson bounds at any fixed rate give
\begin{equation}\label{eq:C-real}
 \norm{R^{\pm1}\tau_{-t}^H(A)R^{\mp1}-\tau_{-t}^H(A)}
     \le C t^2 e^{v|t|-\mu d}.
\end{equation}
Indeed subtract $A-it[H,A]$, which commutes with $R$, and integrate
the evolution of the bounded local double commutator twice. In its
ball expansion the shell of radius $j$ costs
$C_a e^{v_a |t|-aj}$ for any fixed $a$. Only shells reaching $K$
contribute. Choose $a$ above the ball exponent and sum. In particular
the log of each conjugated norm grows at most linearly in $1+|t|$.

On $0\le\Im z\le1$ consider the entire function
\[
 f(z)=\tau_z^{H'}\big(R^{-1}\tau_{-z}^H(A)R\big).
\]
Using $e^{-H'}=R e^{-H}R$ gives
$f(t+i)=\tau_t^{H'}(R\tau_{-t}^H(A)R^{-1})$. Therefore
\[
 f(0)=f(i)=A,\quad f'(0)=f'(i)=i[V(H,R),A],\qquad
 f(i/2)=P(H,R)A P(H,R)^\dagger .
\]
On both edges the difference from $\tau_t^{H'}(\tau_{-t}^H(A))$
is bounded by \eqref{eq:C-real}. There is no real-time locality
assumption on $H'$.

Take $T=\alpha d\ge1$ with $2v\alpha<\mu/2$. For large $d$ the
two edge norms are at most two on $|t|\le2T$. The harmonic function
$\log2+C_1e^{-T}\cosh(t)\cos(y-1/2)$ dominates the logarithm of the
modulus of each unit matrix element of $f(t+iy)$ on both horizontal
edges, using linear growth beyond $2T$. In a fixed volume $f$ is
bounded on the strip, so the same holds at sufficiently distant
vertical ends. The maximum principle bounds $\norm f$ uniformly
at $t=\pm T$. Integrate
$(f(z)-A)/\sinh^2(\pi z)$ on this rectangle with small inward
semicircles excluding $0,i$. Each indentation contributes
$-i f'(0)/\pi$ in the limit. The vertical edges cost $O(e^{-2\pi T})$,
and the paired horizontal ones cost at most
\[
 C e^{vT-\mu d}\int_\R t^2/\sinh^2(\pi t)\dd t.
\]
For the polar estimate integrate instead $(f(z)-A)/\sinh(2\pi z)$,
with removable edge singularities and a single pole at $i/2$.
This proves \eqref{eq:C-local}. Bounded $d$ above the support threshold
uses $T=1$ and enlarged constants.

Conditional expectation by averaging over site unitaries outside
$L$ approximates each of $V,P$ by an operator on $L$ to error
$C\sum_{x\notin L}e^{-c\dist(x,K)}$ when $L$ contains the
twice-range neighborhood. For $P$ one may take the unitary polar
part at twice the error if the error is small. To change one distant
bond $h$ add a control spin and use $H+h\otimes\ketbra11$.
The commutator with Pauli $X$ is the off-diagonal difference of
the two blocks. Applying \eqref{eq:C-local} proves the switch
estimate for both operators. The ball hypothesis extends to the
extra spin by expanding its four matrix entries.

In the planar corner geometry take $L_i=V_i(1/8)$, $L=\bigcup_i L_i$.
Delete all crossing bonds at these boundaries. Their distances from
$K$ are $\Omega(g)$ and the number up to distance $u$ is
$O((1+u)^2)$, combining terms at a given anchor. Summing the
single-bond estimate costs $Ce^{-cg}$. For $R=\bigotimes_i R_i$
the decoupled corrections are exactly
\[
 \sum_i V(H_{L_i},R_i),\qquad \bigotimes_i P(H_{L_i},R_i)
\]
extended by identities on unused systems, with the usual additive
embedding in the first expression. In ordinary separated geometry
the identical argument gives a polynomial volume prefactor. For
joint $R$ the decoupled correction need only be supported on the union.

\subsection{Remote Interactions of Arbitrary Strength}

\begin{proposition}\label{prop:C-remote}
Let $M$ be at distance $h$ from $K$ and suppose
$K(r)=\{x\in K:\dist(x,M)\le r\}$ is covered by a bounded number of
balls of radius $C r$ for every $r\ge h$. For $h$ sufficiently large
and every Hermitian $Y$ on $M$,
\[
 \norm{V(H+Y,R)-V(H,R)}+\norm{P(H+Y,R)-P(H,R)}
          \le C' e^{-ch}.
\]
This holds in fixed dimension. The covering condition includes a
filter on inner ratio cells and $M$ outside strictly larger cells
in the widening geometry.
\end{proposition}
\begin{proof}
Write $Q=R^2$. Partition $K(r)$ into pieces in the covering balls
and twirl $Q$ by independent unitaries on these pieces. Successive
order bounds from \eqref{eq:setup-ball} put the result $\overline Q$
between $e^{\pm C_1(1+r)}Q$. For any $O$ supported off
$K\setminus K(r)$, even with arbitrary spectators,
$O^\dagger\overline Q O\le\norm O^2\overline Q$ by commutation.
Thus $\norm{R^{\pm1}O R^{\mp1}}\le e^{C_1(1+r)}\norm O$.

Use $J=H+Y\otimes\ketbra11$ with a control bit and let $A$ be its
Pauli $X$. For $B(t)=\tau_{-t}^J(A)$ and any unit operator $D_x$ at
$x\in K$,
\[
 \norm{[B(t),D_x]}\le C_a t^2 e^{v_a|t|-a\dist(x,M)}
\]
for any fixed $a>0$. Evolve $D_x$ instead and compare with the
evolution decoupling $M$ by deleting only the ordinary crossing bonds.
In that evolution $Y$ is invisible and the evolved $D_x$ commutes
with $A$. Duhamel bounds the difference by the integral of the
commutators with the deleted bonds. They vanish initially. Integrate
the bounded local derivative of $D_x$ once more and use an ordinary
Lieb--Robinson rate larger than $a$, summing the polynomial number
of bonds per distance shell. The full evolution acts by unitaries
in the comparison, independently of $\norm Y$.

Now average $B(t)$ only over sites of $K\setminus K(r)$ and
telescope in $r$. The first term for $r=h-1$ commutes with $R$.
Each increment has the preceding commutator bound times a polynomial
in $r$ and avoids $K\setminus K(r)$. Using the twirled estimate
and choosing $a>C_1+2$ proves \eqref{eq:C-real} with $h$ in place
of $d$ and $J$ in place of $H$. Both $A$ and $[J,A]$ commute with
$R$. The same strip argument now gives the two block differences.
\end{proof}

\begin{corollary}[Recovery with the filter present]\label{cor:C-recovery}
In the planar geometry set $U=\bigcup_i V_i(1/3)=KN$, $O=U^c$.
For $Q_X$ in \eqref{eq:engine-transfer} with any nonzero input
$X\ge0$, let $\gamma=R\rho R$ with $R=\sqrt{Q_X}$ and
$\Tr Q_X\rho=1$. Then
\[
 I(K:O\mid N)_\gamma\le Ce^{-cg}.
\]
There is a channel $N\to NO$ with trace error at most
$2\sqrt C e^{-cg/2}$ acting on $\gamma_{KN}$. This bound is uniform
in $X$ and the side length. The channel itself may depend on $X$.
\end{corollary}
\begin{proof}
For an operator $D$ on a radius-$j$ ball,
$\norm{F_0 D F_0^{-1}}\le e^{C(1+j)}\norm D$ by
\Cref{lem:engine-lines}. Square this as an order inequality against
$F_0^\dagger F_0$ and take the positive partial expectation in
\eqref{eq:engine-transfer}. This map contracts the collar against
$Y_X\ge0$, sends identity to $(\Tr Y_X)I$ with $\Tr Y_X>0$, and
allows the retained $D^\dagger,D$ to be pulled out on the two sides.
This gives the ball bound on $R$, the
inverse sign following by adjoints. Strict positivity follows from
$F_0^\dagger F_0\ge\norm{F_0^{-1}}^{-2} I$.
Use the localized correction $V_L$ on $L=\bigcup_i V_i(1/8)$ above
and put $\sigma=e^{-H-V_L}/Z(H+V_L)$. By the variational formula,
$D(\gamma\Vert\sigma)\le 2\norm{V(H,R)-V_L}\le Ce^{-cg}$.
Apply \Cref{thm:kim-midpoint}(ii) to the actual state $\gamma$
with reference $\sigma$ for the split $L,U\setminus L,O$. This gives
\[
 I(K:O\mid N)_\gamma\le I(L:O\mid U\setminus L)_\gamma
       \le D(\gamma\Vert\sigma)+\eps_{\mathcal W}.
\]
The first inequality follows by the chain rule. The joint, possibly
nonlocal $V_L$ lies wholly in the left terminal. At the distance
bisector the ordinary crossing supports lie in $U\setminus L$,
as verified before \eqref{eq:A-ordered}. Thus the path expansion
stops before reaching any exceptional interaction. Keeping the
distance-weighted sum in \eqref{eq:kim-midpoint} and applying
\Cref{lem:setup-corner-count} gives $\eps_{\mathcal W}\le Ce^{-cg}$.
The stated trace bound follows from
\cite[Corollary~4.1]{JungeRennerSutterWildeWinter2018}.
The channel commutes with the filter because their supports are disjoint.
\end{proof}

\subsection{A Reference Observable and Macroscopic Coherence}

\begin{proposition}\label{prop:C-mirror}
Let $A=\sum_{j=1}^m A_j$ be a sum of fixed-radius Hermitian contractions
with bounded multiplicity on the lines of \Cref{lem:engine-lines}.
If $[A,R]=0$ and $\Psi=R e^{-H/2}/\hsnorm{R e^{-H/2}}$, then for
any $u\in\R$ and fixed $\alpha>0$,
\[
 \trnorm{1_{A\le u}\Psi\Psi^\dagger 1_{A\ge u+\alpha m}}
       \le C_\alpha e^{-c_\alpha m}.
\]
Spectators may be included in the two blocks.
\end{proposition}
\begin{proof}
Let $G_\sigma$ average the real-time evolution under $H$ against
the centered Gaussian density $f_\sigma$ of variance $\sigma^2$.
Set $\Omega=e^{-H/2}$, $\bar A=G_\sigma(A)$,
$B=\Omega^{-1}\bar A\Omega$, $D=\Herm(B)$. Each term of $B$
has a ball expansion at every exponential rate, since its integral
uses $f_\sigma(t+i/2)$ with modulus $e^{1/(8\sigma^2)}f_\sigma(t)$,
as follows in the energy basis. The terms of $A-\bar A$ have shell
bounds $C_a\sigma e^{-ar}$ for $0<\sigma\le1$, by integrating the
initial local commutator once before Gaussian averaging. For real
$|s|\le1$ factor exactly
\[
 e^{sA}\Psi e^{-sD}
   =(e^{sA} R e^{-s\bar A} R^{-1})\Psi(e^{sB}e^{-sD}).
\]
The first bracket has left logarithmic derivative
$R e^{sA}(A-\bar A)e^{-sA}R^{-1}$, of norm at most $C\sigma m$
by \Cref{lem:engine-lines} and the ball bound with sufficiently fast
initial shell decay. The second has right logarithmic derivative
$e^{sD}(B-D)e^{-sD}$, anti-Hermitian at zero. Its derivative has
norm at most $C_\sigma m$. Indeed in the commutator $[D,B-D]$
shells of radii $j,k$ can meet only for centers within $j+k$,
giving polynomially many partners per center. For fixed $\sigma$,
$D$ itself satisfies \Cref{lem:engine-lines}, since the shifted
Gaussian gives every exponential shell moment and the centers are
unchanged. The lemma applies on the whole interval $|s|\le1$ to
both signs of $D$. Conjugation of the commutator costs
$e^{C_\sigma(1+2j+2k)}$, absorbed by taking higher fixed shell
rates after fixing this constant. Integrating the Hermitian parts gives
\[
 \hsnorm{e^{sA}\Psi e^{-sD}}^2
      \le \exp(2C\sigma m |s|+2C_\sigma m s^2).
\]
This is the moment of $2s$ times the difference between $A$ and
the reference $D^T$ in $\ket\Psi$. Choose $\sigma$ and then $s>0$
small enough that $2C\sigma+2C_\sigma s<\alpha/2$. Applying the
bound with both signs makes mismatch by $\alpha m/2$ exponentially
unlikely. Insert the two projections of $D$ at $u+\alpha m/2$
between $\Psi$ and $\Psi^\dagger$ in the claimed block. In each
term one squared Hilbert--Schmidt norm is bounded by that mismatch
probability and the other by one. Cauchy--Schwarz proves the claim.
\end{proof}

\subsection{Information in Separated Doubled Bridges}

\begin{proposition}\label{prop:C-bridges}
Let $AV$ be a region with complementary gaps $X_i$ having disjoint
collars $B_i=M_i N_i$, $M_i\subset A$, $N_i\subset V$. Use consecutive
fixed widening bands, with any additional interactions well inside
$A,V$ separately. Choose central bands $D_i$ with widening buffers
inside $X_i$. For the Gibbs density $\gamma$ there is a common
$|t|\le1$, $s=1/2+it$, such that any separate measurements on the
doubled $R_i=D_iD_i'$ of $\ket{\gamma^s}$, yielding outcomes $L_i$
and labelled hub state $\xi$, satisfy
\begin{equation}\label{eq:C-bridges}
 b_*(\xi)=\sum_i I(L_i:AV\setminus B_i\mid B_i L_{<i})_\xi
       \le C(1+g+\log n)^q e^{-cg}.
\end{equation}
Here $n$ counts the local volume. Reference-only measurements also
preserve the full physical state on averaging.
\end{proposition}
\begin{proof}
By data processing and the chain rule it suffices to bound
$I(R_i:(AV\setminus B_i)R_{-i}\mid B_i)$.
Apply \eqref{eq:A-star-amplitude} with collars inside the gaps.
The joint marginal on $AV$ and all doubled bands is simulated in
unhalved trace norm to error $e\le Ce^{-cg}$ by product channels
$X_i\to R_i$ on the actual physical state, leaving $AV$ intact.
Indeed the input on the physical complement of the $D_i$ in
\eqref{eq:A-star-amplitude} is exactly the corresponding marginal
of $\gamma$. Each channel ignores $D_i$, applies the isometry of
\Cref{prop:A-star} on its collar and discards the unused output
systems. No channel acts on the hub. The simulated conditional information is
at most $I(X_i:(X_i B_i)^c\mid B_i)_\gamma$, exponentially small
by the one-leaf bound.

For a second simulation put $h=C_0(g+\log(2n))$ and take the far
portion of $D_i$ at distance at least $c_0 h$ from the exterior
of $X_i$. Let $(a,b)$ be the distance-ratio interval defining $X_i$
and take the interval defining $D_i$ inside $[a+\lambda,b-\lambda]$
for fixed $\lambda>0$. Both $d_i-a b_i$ and $b b_i-d_i$ have
Lipschitz constant at most two, and at $x\in D_i$ each is at least
$\lambda b_i(x)$, in the distance notation of \Cref{sec:separability}.
Thus a near site has $b_i(x)\le 2c_0 h/\lambda$ and lies within
$O(h)$ of two contacts. By \Cref{lem:setup-corner-count} there
are $O(h^2)$ such sites. Denote the doubled far and near parts
by $R_i^f,R_i^n$.
Apply \eqref{eq:A-star-amplitude} on just the far portions with collars
of a smaller fixed fraction of $h$. The error is
$e_f\le C n^q e^{-c'h}\le n^{-6}e^{-g}$ for large $C_0$.
To see that the simulations use the same time, let $f_j$ run over
the edge functions of both applications of \Cref{prop:A-star},
including all their successive leaf removals. Put
$q_j(t)=-\log|f_j(1/2+it)|$ and let $E_j$ be the corresponding
ordered integral bound. By \eqref{eq:A-poisson} and
\Cref{cor:kim-amplitude}, for each of the two index sets
$\mathcal J$ (full or far) and $\delta>0$,
\[
 \int_{-1}^1\frac{\pi}{\cosh^2(\pi t)}
      \sum_{j\in\mathcal J}\frac{q_j(t)+q_j(-t)}{E_j+\delta}
       \dd t\le 2|\mathcal J|.
\]
Add these inequalities and average with the same positive measure.
Since $p$ is fixed, a common $t$ gives $q_j(\pm t)\le C_p(E_j+\delta)$
for all $j$. Let $\delta$ and the dual slacks tend to zero as in
\Cref{prop:A-star}. The choice precedes the measurements.

Write $U=(AV\setminus B_i)R_{-i}^f$. The information to be bounded
is the sum
\begin{align*}
 &I(R_i^f:U\mid B_i)+I(R_i^f:R_{-i}^n\mid B_i U)\\
 &\hspace{20mm}{}+I(R_i^n:U R_{-i}^n\mid B_i R_i^f).
\end{align*}
Use the far simulation in the first term and the full simulation
in the last two. Each of the latter terms is bounded in the full
simulation by the full chain sum. For conditional entropy continuity
\cite{Winter2016} use the parameter $\tfrac12\trnorm{\rho-\sigma}$
for each pair of compared marginals. Use $R_{-i}^n$ in the middle
term and $R_i^n$ in the last, at cost $O(h^2e+h_2(e/2))$.
The first term costs $O(e_f\log\dim\cH_{R_i^f}+h_2(e_f/2))$,
where the log dimension is at most $2n\log d$ and vanishes for
an empty far portion. Thus \eqref{eq:C-bridges} retains only a
polynomial in $g+\log(2n)$, with no polynomial volume factor and
no dependence on the record dimension. The estimate alone does
not imply that the collars are product conditional on the record.
\end{proof}

\appendix

\section{Self-Contained Proof of the All-Temperature Markov Bounds}
\label{app:kim}

This appendix gives a complete exposition of Kim's proof of the global Markov property of quantum Gibbs states at every temperature~\cite{Kim2026}, in the generality needed in the body of the paper. An independent two-dimensional route, via quasi-locality of quantum belief propagation, is due to Nishikawa and Kuwahara~\cite{NishikawaKuwahara2026}. All key ideas below are Kim's: the analytic comparison between the Markov entropy decomposition (MED)~\cite{PoulinHastings2011} and real-time dynamics (\Cref{prop:kim-analytic}), and the ordered-norm locality estimate (\Cref{lem:kim-lr}). We add three things, all used in the main text:
\begin{enumerate}[label=\textup{(\roman*)}]
  \item the analytic inequality is kept in its \emph{two-edge} form, which also controls the right edge of the strip (\Cref{prop:kim-analytic} and \Cref{cor:kim-amplitude});
  \item the locality estimate is proved in a \emph{midpoint geometry} that allows arbitrary, unbounded interactions inside the two terminal regions (\Cref{thm:kim-midpoint}); this yields the one-leaf MED estimate with arbitrary exterior terms (\Cref{cor:kim-oneleaf});
  \item all constants are made explicit up to dimensional factors (in particular the condition $v_0 \ge a e^2$ of \Cref{lem:kim-lr}).
\end{enumerate}

\subsection{Setting}
\label{sec:kim-setting}

Throughout this appendix $\beta > 0$ is absorbed into the Hamiltonian: $K := \beta H$ denotes a dimensionless Hermitian operator on $\cH_\Lambda$, and $\gamma := e^{-K}/Z(K)$ its Gibbs state (so $\gamma = \rho_\beta$ of \Cref{sec:setup-lattice}). Letters $\rho, \omega$ denote arbitrary states. For $Y \subseteq \Lambda$ write $\mathfrak{A}_Y := \cB(\cH_Y)$, identified with $\mathfrak{A}_Y \otimes \Id$ inside $\mathfrak{A}_\Lambda$.
As in \Cref{sec:setup-lattice}, $\Lambda$ is a finite subset of $\Z^D$ with the $\ell^1$ graph distance, local dimension at most $d$, and range $r_H \ge 1$. For $A \subseteq \Lambda$, the \emph{range-$r_H$ inner boundary} is $\partial^{\mathrm{in}}_{r_H}A := \{x \in A : \dist(x, \Lambda\setminus A) \le r_H\}$; it is used on arbitrary finite $\Lambda$. On boxes we also use the nearest-neighbour boundary $\partial A$, the set of sites of $A$ with a nearest neighbour in $\Lambda\setminus A$. Scalar multiples of the identity are discarded from $K$; they change neither $\gamma$ nor any free-energy difference below. All constants $a, C_0, C_1, \dots, M$ below depend only on $(D, d, r_H)$; this includes $v_0 := ae^2$, fixed in \Cref{lem:kim-lr}.

Fix a partition $\Lambda = A \sqcup B \sqcup C$. We allow $K$ of the form
\begin{equation}
\label{eq:kim-K}
  K = K_A + K_{C'} + \sum_{Z \in \mathcal{Z}} k_Z, \qquad K_A \in \mathfrak{A}_A,\quad K_{C'} \in \mathfrak{A}_{C'},\quad \supp k_Z \subseteq Z,\quad \diam Z \le r_H,
\end{equation}
where $C' \subseteq C$ is specified below, $K_A$ and $K_{C'}$ are \emph{arbitrary} Hermitian operators (of arbitrarily large finite norm and any range within $A$, resp.\ $C'$), and the \emph{bounded terms} $k_Z$ (indexed by their supports $Z \in \mathcal{Z}$) obey $\opnorm{k_Z} \le \kappa_Z$, where $\kappa > 0$ is a fixed number with
\begin{equation}
\label{eq:kim-kappa}
  \sup_{x \in \Lambda} \sum_{Z \ni x} \kappa_Z \le \kappa .
\end{equation}
For a physical Hamiltonian as in \Cref{sec:setup-lattice} one may take $\kappa_Z = \beta \opnorm{h_Z}$ and $\kappa = \beta J$. Write $L_\kappa := \log(1 + 1/\kappa)$ and note $\kappa L_\kappa \le 1$.

\paragraph{Free energies.}
For a state $\rho$ let $F(\rho) := \rho(K) - S(\rho)$. Its minimum is $F^\star := F(\gamma) = -\log Z(K)$, and
\begin{equation}
\label{eq:kim-D}
  D(\rho \Vert \gamma) = F(\rho) - F^\star .
\end{equation}
Assume that no term of $K$ meets both $A$ and $C$. Then $K = K_L + K_R$ with $K_L \in \mathfrak{A}_{AB}$ and $K_R \in \mathfrak{A}_{BC}$; for definiteness, terms supported in $B$ may be placed in either summand. Density matrices $\omega_{AB}$ and $\omega_{BC}$ are \emph{consistent} if $\Tr_A \omega_{AB} = \Tr_C \omega_{BC} =: \omega_B$; such a pair need not have a joint extension. The \emph{MED free energy} is
\begin{equation}
\label{eq:kim-FMED}
  F_{A:C|B}(\omega_{AB}, \omega_{BC}) := \omega_{AB}(K_L) + \omega_{BC}(K_R) - S(\omega_{AB}) - S(\omega_{BC}) + S(\omega_B),
\end{equation}
and $F^\star_{A:C|B}$ is its minimum over all consistent pairs. Since the two marginals agree on $B$, the value of~\eqref{eq:kim-FMED} does not depend on how terms supported in $B$ are split between $K_L$ and $K_R$.

\begin{lemma}[MED identity~\cite{PoulinHastings2011,Kim2026}]
\label{lem:kim-med}
For every state $\rho$ on $ABC$,
\begin{equation}
\label{eq:kim-med-identity}
  F_{A:C|B}(\rho_{AB}, \rho_{BC}) = F(\rho) - I(A:C|B)_\rho .
\end{equation}
Consequently $F^\star_{A:C|B} \le F^\star$, and for every state $\rho$,
\begin{equation}
\label{eq:kim-cmi-from-gap}
  I(A:C|B)_\rho = D(\rho\Vert\gamma) + F^\star - F_{A:C|B}(\rho_{AB},\rho_{BC}) \le D(\rho\Vert\gamma) + \bigl(F^\star - F^\star_{A:C|B}\bigr).
\end{equation}
\end{lemma}

\begin{proof}
The energies agree: $\rho_{AB}(K_L) + \rho_{BC}(K_R) = \rho(K)$. The entropies differ by $S(\rho_{AB}) + S(\rho_{BC}) - S(\rho_B) - S(\rho) = I(A:C|B)_\rho$. This is~\eqref{eq:kim-med-identity}. Minimizing~\eqref{eq:kim-med-identity} over $\rho$ and using $I \ge 0$ gives $F^\star_{A:C|B} \le F^\star$. Finally~\eqref{eq:kim-cmi-from-gap} follows from~\eqref{eq:kim-med-identity} and~\eqref{eq:kim-D}.
\end{proof}

\subsection{The Ordered Norm}
\label{sec:kim-ordered}

\begin{definition}[Ordered norm]
\label{def:kim-ordered}
Let $\mathsf{L}$ be a \emph{left region} with $A \subseteq \mathsf{L} \subseteq A \cup B$, and put $\mathsf{M} := \Lambda \setminus \mathsf{L} \subseteq B \cup C$. For $X \in \mathfrak{A}_\Lambda$ define
\[
  \norm{X}_{\mathsf{L}} := \inf\Bigl\{ \sum_j \opnorm{L_j}\,\opnorm{R_j} \;:\; X = \sum_j L_j R_j,\ L_j \in \mathfrak{A}_{\mathsf{L}},\ R_j \in \mathfrak{A}_{BC} \Bigr\}.
\]
For $\mathsf{L} = A \cup B$ this is Kim's ordered norm~\cite{Kim2026}, which we write $\norm{X}_{A:C|B}$.
\end{definition}

\begin{lemma}[Properties of the ordered norm]
\label{lem:kim-ordered}
\begin{enumerate}[label=\textup{(\alph*)}]
  \item The ordered norm is a norm, and it dominates the operator norm: $\opnorm{X} \le \norm{X}_{\mathsf{L}}$. Conversely, $\norm{X}_{\mathsf{L}} \le C_{\Lambda}\opnorm{X}$, where the constant $C_\Lambda$ depends on the (finite) system.
  \item $\norm{O X O'}_{\mathsf{L}} \le \opnorm{O}\,\norm{X}_{\mathsf{L}}\,\opnorm{O'}$ whenever $O' \in \mathfrak{A}_{BC}$ and $O = O_{\mathsf{L}} O_{\mathsf{M}}$ with $O_{\mathsf{L}} \in \mathfrak{A}_{\mathsf{L}}$, $O_{\mathsf{M}} \in \mathfrak{A}_{\mathsf{M}}$ (with $\opnorm{O}$ replaced by $\opnorm{O_{\mathsf{L}}}\opnorm{O_{\mathsf{M}}}$). In particular $\norm{\cdot}_{\mathsf{L}}$ is invariant under left multiplication by products $U_{\mathsf{L}}U_{\mathsf{M}}$ of unitaries, by products of single-site unitaries, and under right multiplication by unitaries in $\mathfrak{A}_{BC}$.
  \item If $\mathsf{L} \subseteq \mathsf{L}'$ then $\norm{X}_{\mathsf{L}'} \le \norm{X}_{\mathsf{L}}$; in particular $\norm{X}_{A:C|B} \le \norm{X}_{\mathsf{L}}$.
  \item If a linear functional $\ell$ satisfies $\abs{\ell(LR)} \le \opnorm{L}\opnorm{R}$ for all $L \in \mathfrak{A}_{AB}$, $R \in \mathfrak{A}_{BC}$, then $\abs{\ell(X)} \le \norm{X}_{A:C|B}$ for all $X$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Products $LR$ span $\mathfrak{A}_\Lambda$, so the infimum is finite; concatenating decompositions gives the triangle inequality; $\opnorm{\sum_j L_j R_j} \le \sum_j \opnorm{L_j}\opnorm{R_j}$ gives the lower bound, hence definiteness. The upper bound is equivalence of norms in finite dimension.
(b) $O_{\mathsf{M}}$ commutes with $\mathfrak{A}_{\mathsf{L}}$ and $\mathsf{M} \subseteq BC$, so $O L_j R_j O' = (O_{\mathsf{L}} L_j)(O_{\mathsf{M}} R_j O')$ is again an admissible decomposition. A product of single-site unitaries splits as $U_{\mathsf{L}}U_{\mathsf{M}}$. For unitaries, apply the bound also to the inverses.
(c) Every decomposition admissible for $\mathsf{L}$ is admissible for $\mathsf{L}'$.
(d) Sum the bound over any decomposition $X = \sum_j L_j R_j$ and take the infimum.
\end{proof}

\subsection{From Real-Time Dynamics to the MED Gap}
\label{sec:kim-analytic}

For a consistent pair of \emph{full-rank} densities $(\omega_{AB}, \omega_{BC})$ and $z$ in the closed strip $\mathbb{S} := \{0 \le \operatorname{Re} z \le \tfrac12\}$, define
\begin{equation}
\label{eq:kim-ellz}
  \ell_z(X) := \Tr\bigl(\omega_B^{z-1}\, \omega_{AB}^{1-z}\, X\, \omega_{BC}^{1-z}\bigr), \qquad f(z) := \ell_z(\gamma^z).
\end{equation}
This is the functional of~\cite[Eq.~(11)]{Kim2026}, with the order of the factors written out explicitly. Here $\omega_{AB}^{w}$ stands for $\omega_{AB}^{w} \otimes \Id_C$, and so on.

\begin{proposition}[Kim's analytic inequality, two-edge form]
\label{prop:kim-analytic}
Assume no term of $K$ meets both $A$ and $C$, and put
\begin{equation}
\label{eq:kim-E}
  E(K) := \int_{\R} \frac{\pi}{\sinh^2(\pi t)}\, \log \norm{e^{-itK}}_{A:C|B}\, \dd t \;\in [0,\infty).
\end{equation}
Then for every consistent pair of full-rank densities $(\omega_{AB},\omega_{BC})$,
\begin{equation}
\label{eq:kim-two-edge}
  F^\star - F_{A:C|B}(\omega_{AB},\omega_{BC}) + \int_{\R} \frac{\pi}{\cosh^2(\pi t)}\,\Bigl[-\log\abs{f(\tfrac12 + it)}\Bigr]\dd t \;\le\; E(K),
\end{equation}
and the bracket is nonnegative. In particular $F^\star - F^\star_{A:C|B} \le E(K)$, and by~\eqref{eq:kim-cmi-from-gap}, $I(A:C|B)_\rho \le D(\rho\Vert\gamma) + E(K)$ for every state $\rho$.
No locality of $K$ and no bound on its norm is used.
\end{proposition}

\begin{proof}
\emph{Step 1 (analyticity).} In finite dimension and for full-rank densities, every factor in~\eqref{eq:kim-ellz} is an entire function of $z$ that is bounded on $\mathbb{S}$, because $\abs{\lambda^z} = \lambda^{\operatorname{Re} z}$ for $\lambda > 0$. Hence $f$ is entire and bounded on $\mathbb{S}$, and $\log\abs{f}$ is subharmonic.

\emph{Step 2 ($f(0)$ and $f'(0)$).} Partial traces give $f(0) = \Tr(\omega_B^{-1}\omega_{AB}\,\omega_{BC}) = \Tr_{BC}(\omega_B^{-1}\omega_B\,\omega_{BC}) = 1$. Differentiating the four $z$-dependent factors at $z = 0$ and evaluating each term by partial traces and cyclicity gives
\begin{align*}
  \tfrac{\dd}{\dd z}\omega_B^{z-1}: &\quad \Tr(\omega_{BC}\log\omega_B) = -S(\omega_B),\\
  \tfrac{\dd}{\dd z}\omega_{AB}^{1-z}: &\quad -\Tr(\omega_{AB}\log\omega_{AB}) = S(\omega_{AB}),\\
  \tfrac{\dd}{\dd z}\gamma^{z}: &\quad \Tr(\omega_B^{-1}\omega_{AB}\,(-K - \log Z)\,\omega_{BC}) = -\omega_{AB}(K_L) - \omega_{BC}(K_R) - \log Z,\\
  \tfrac{\dd}{\dd z}\omega_{BC}^{1-z}: &\quad -\Tr(\omega_{BC}\log\omega_{BC}) = S(\omega_{BC}).
\end{align*}
In the third line we traced out $C$ for the $K_L$ term and $A$ for the $K_R$ term. Summing, $f'(0) = F^\star - F_{A:C|B}(\omega_{AB},\omega_{BC})$, which is real.

\emph{Step 3 (left edge).} Let $L \in \mathfrak{A}_{AB}$ and $R \in \mathfrak{A}_{BC}$. Put $P := \omega_B^{-1/2}\Tr_A(\omega_{AB}^{1-it}L)$ and $Q := \Tr_C(R\,\omega_{BC}^{1-it})\,\omega_B^{-1/2}$. By cyclicity, $\ell_{it}(LR) = \Tr_B(\omega_B^{it} P Q)$. The map $\Phi(Y) := \omega_B^{-1/2}\Tr_A(\omega_{AB}^{1/2} Y)$ has Hilbert--Schmidt adjoint $\Phi^*(Y') = \omega_{AB}^{1/2}\omega_B^{-1/2}Y'$. This adjoint is an isometry, since $\Tr_A\omega_{AB} = \omega_B$, so $\Phi$ is a Hilbert--Schmidt contraction. Applying $\Phi$ to $\omega_{AB}^{1/2-it}L$ gives $\hsnorm{P} \le \hsnorm{\omega_{AB}^{1/2}L} \le \opnorm{L}$. Symmetrically $\hsnorm{Q} \le \opnorm{R}$, so $\abs{\ell_{it}(LR)} \le \opnorm{L}\opnorm{R}$. By \Cref{lem:kim-ordered}(d) and $\gamma^{it} = Z^{-it}e^{-itK}$,
\[
  \abs{f(it)} \le \norm{e^{-itK}}_{A:C|B}.
\]

\emph{Step 4 (right edge).} Let $s = \tfrac12 + it$, so $1 - s = \bar s$. Then $f(s) = \langle P_s, \gamma^s\rangle_{\mathrm{HS}}$ with
\[
  P_s := \omega_{AB}^{s}\,\omega_B^{-s}\,\omega_{BC}^{s}, \qquad \hsnorm{\gamma^s}^2 = \Tr\gamma = 1, \qquad \hsnorm{P_s}^2 = \Tr\bigl(\omega_{BC}\,\omega_B^{s-1}\,\omega_{AB}\,\omega_B^{-s}\bigr) = 1.
\]
The last identity follows by tracing out $A$ and then using $\Tr_C\omega_{BC} = \omega_B$. Hence $\abs{f(\tfrac12 + it)} \le 1$, and the bracket in~\eqref{eq:kim-two-edge} is nonnegative.

\emph{Step 5 (Poisson--Jensen on the strip).} For a function subharmonic near $\mathbb{S}$ and bounded above, the Poisson inequality of the strip of width $\tfrac12$ (Hirschman's refinement of the three-lines theorem, as used in~\cite{JungeRennerSutterWildeWinter2018}) gives, for $0 < x < \tfrac12$,
\[
  \log\abs{f(x)} \le \int_{\R} \frac{\sin 2\pi x}{\cosh 2\pi t - \cos 2\pi x}\log\abs{f(it)}\,\dd t + \int_{\R} \frac{\sin 2\pi x}{\cosh 2\pi t + \cos 2\pi x}\log\abs{f(\tfrac12 + it)}\,\dd t .
\]
In the first integral, $\log\abs{f(it)} \le \log\norm{e^{-itK}}_{A:C|B}$, which is nonnegative by \Cref{lem:kim-ordered}(a). The kernel divided by $x$ is at most $\pi/\sinh^2(\pi t)$, since $\sin 2\pi x \le 2\pi x$ and $\cosh 2\pi t - \cos 2\pi x \ge 2\sinh^2\pi t$. So the first integral divided by $x$ is at most $E(K)$. The integrand of the second integral is nonpositive (possibly $-\infty$ at isolated boundary zeros of $f$), and its kernel divided by $x$ converges pointwise to $\pi/\cosh^2(\pi t)$. Divide by $x$ and let $x \downarrow 0$. On the left, $\log\abs{f(x)}/x \to f'(0)$, because $f(0) = 1$ and $f'(0) \in \R$. On the right, apply Fatou's lemma to the \emph{negative} of the second integrand, which is nonnegative. This gives~\eqref{eq:kim-two-edge}.

\emph{Step 6 (finiteness of $E$; singular pairs).} We have $e^{-itK} - e^{-itK_L}e^{-itK_R} = O(t^2)$ in operator norm, and $\norm{e^{-itK_L}e^{-itK_R}}_{A:C|B} = 1$. With \Cref{lem:kim-ordered}(a), $0 \le \log\norm{e^{-itK}}_{A:C|B} \le C_\Lambda' t^2$ near $t = 0$, and the integrand is bounded for all $t$. Since $\pi/\sinh^2(\pi t)$ decays exponentially, $E(K) < \infty$. For a singular consistent pair, replace $\omega_{XY}$ by $(1-\epsilon)\omega_{XY} + \epsilon\,\Id_{XY}/\dim\cH_{XY}$. This keeps the pair consistent and full rank, and $F_{A:C|B}$ is continuous; hence $F^\star - F^\star_{A:C|B} \le E(K)$.
\end{proof}

\begin{remark}
\label{rem:kim-analytic}
\Cref{prop:kim-analytic} without the right-edge term is~\cite[Proposition~1]{Kim2026}. Retaining the right-edge term costs nothing and gives the amplitude estimate below, which is what the doubled (thermofield) constructions of \Cref{sec:separability} use.
\end{remark}

\begin{corollary}[Amplitude comparison]
\label{cor:kim-amplitude}
Let $k_1 := \pi/\cosh^2\pi$.
Take the actual marginals $\omega_{AB} = \gamma_{AB}$, $\omega_{BC} = \gamma_{BC}$ in \Cref{prop:kim-analytic}. Then there exist $t \in [0,1]$ and phases $\alpha, \alpha'$ such that, with $s = \tfrac12 + it$,
\begin{equation}
\label{eq:kim-amplitude}
  \hsnorm{\gamma^s - \alpha\,\gamma_{AB}^{s}\gamma_B^{-s}\gamma_{BC}^{s}} \le \sqrt{2E(K)/k_1}, \qquad
  \hsnorm{\gamma^s - \alpha'\,\gamma_{BC}^{s}\gamma_B^{-s}\gamma_{AB}^{s}} \le \sqrt{2E(K)/k_1}.
\end{equation}
More generally, consider $m$ such estimates, for different partitions or Hamiltonians, with values $E_1,\dots,E_m$. Then one common $t \in [0,1]$ works for all of them, with $E_j$ replaced by $mE_j$ in~\eqref{eq:kim-amplitude}.
\end{corollary}

\begin{proof}
For the actual marginals, \eqref{eq:kim-med-identity} gives $f'(0) = I(A:C|B)_\gamma \ge 0$. Put
\[
  g(t) := -\log\abs{f(\tfrac12+it)} \ge 0 .
\] Then~\eqref{eq:kim-two-edge} gives $\int_{-1}^{1} g \le E/k_1$, because $\pi/\cosh^2(\pi t) \ge k_1$ on $[-1,1]$. Hence some $t \in [0,1]$ satisfies $g(t) + g(-t) \le E/k_1$.
For unit vectors $u, w$ in Hilbert--Schmidt space with $\abs{\langle u, w\rangle} \ge e^{-g}$, a suitable phase $\alpha$ gives $\hsnorm{w - \alpha u}^2 = 2 - 2\abs{\langle u,w\rangle} \le 2g$. Apply this at $t$ with $u = P_s$ and $w = \gamma^s$.
Apply it also at $-t$ and take adjoints. Since $(\gamma^{\bar s})^\dagger = \gamma^{s}$ and $P_{\bar s}^\dagger = \gamma_{BC}^{s}\gamma_B^{-s}\gamma_{AB}^{s}$, this gives the second bound.
For $m$ estimates, average $\sum_j [g_j(t) + g_j(-t)]/E_j$ over $t \in [0,1]$, omitting indices with $E_j = 0$. For those, $g_j \ge 0$ is continuous with vanishing integral against a positive kernel, so $g_j \equiv 0$ on $[-1,1]$.
\end{proof}

\subsection{Ordered-Norm Locality of Real-Time Evolution}
\label{sec:kim-locality}

\begin{assumption}[Geometry]
\label{ass:kim-geometry}
Fix a \emph{free region} $F$ with $B \subseteq F \subseteq B \cup C$, and a left region $\mathsf{L}$ with $A \subseteq \mathsf{L} \subseteq A \cup B$; put $\mathsf{M} := \Lambda \setminus \mathsf{L}$. Assume:
\begin{enumerate}[label=\textup{(H\arabic*)}]
  \item $K$ has the form~\eqref{eq:kim-K} with $C' := C \setminus F$, and every $Z \in \mathcal{Z}$ meets $F$. Thus every term meeting $F$ is bounded, and the arbitrary terms live in $A$ and in $C \setminus F$.
  \item No $Z \in \mathcal{Z}$ meets both $A$ and $C$.
  \item Every $Z \in \mathcal{Z}$ that meets both $\mathsf{L}$ and $\mathsf{M}$ is contained in $F$. Write $\mathcal{W}$ for the set of these \emph{crossing} supports, $W := \sum_{Z\in\mathcal{W}} k_Z$, and $d_Z := \dist(Z, \Lambda\setminus F)$.
\end{enumerate}
\end{assumption}

The two cases used are:
\begin{itemize}
  \item the \emph{midpoint case}: $F = B$ and $\mathsf{L} = A \cup B_{\mathrm{L}}$, where $B = B_{\mathrm{L}} \sqcup B_{\mathrm{R}}$ is cut at an interface such that every bounded term crossing the cut lies inside $B$. Arbitrary terms are then allowed in both $A$ and $C$, and $d_Z = \dist(Z, A\cup C)$.
  \item \emph{Kim's case}: $F = B\cup C$ and $\mathsf{L} = A \cup B$. Here all terms meeting $B \cup C$ are bounded, $\mathcal{W}$ consists of the terms meeting both $B$ and $C$, and $d_Z = \dist(Z, A)$.
\end{itemize}
In both cases (H3) forces every $Z \in \mathcal{Z}$ that meets $A$ to lie in $\mathsf{L}$. Otherwise $Z$ would be crossing, hence contained in $F \subseteq B\cup C$.

For $Y \subseteq \Lambda$, let $K_Y$ be the sum of those terms in~\eqref{eq:kim-K} whose support set ($A$ for $K_A$, $C'$ for $K_{C'}$, $Z$ for $k_Z$) is contained in $Y$. By (H1)--(H3),
\begin{equation}
\label{eq:kim-split}
  K = K_{\mathsf{L}} + K_{\mathsf{M}} + W, \qquad K_{BC} = K_{\mathsf{L}\cap BC} + K_{\mathsf{M}} + W .
\end{equation}

\paragraph{The time-dependent class.} Let $\mathcal{K}$ be the set of piecewise continuous families $s \mapsto K(s)$ of the form~\eqref{eq:kim-K}, with the same $\mathcal{Z}$ and bounds $\opnorm{k_Z(s)} \le \kappa_Z$, and with $K_A(s) \in \mathfrak{A}_A$ and $K_{C'}(s) \in \mathfrak{A}_{C'}$ arbitrary. For $Y \subseteq \Lambda$, let $U_Y(t)$ solve $U_Y'(t) = -iK_Y(t)U_Y(t)$ with $U_Y(0) = \Id$, and write $U := U_\Lambda$ and $U(t,s) := U(t)U(s)^\dagger$. Set
\[
  G(t) := \sup_{K(\cdot)\in\mathcal{K}} \norm{U(t)}_{\mathsf{L}} \qquad (t \ge 0).
\]
$G(t)$ is finite by \Cref{lem:kim-ordered}(a). It is nondecreasing, since one may set $K(s) = 0$ for $s > t$. The class $\mathcal{K}$ is closed under $K \mapsto -K$, under concatenation in time, and under conjugation $K(s) \mapsto P^\dagger K(s) P$ by products $P$ of single-site unitaries, because supports and norms are preserved. For $X \in \mathfrak{A}_{BC}$ put
\[
  \tau_t(X) := U_{BC}(t)^\dagger X U_{BC}(t), \qquad D_X(t) := X U(t) - U(t)\tau_t(X).
\]

\begin{lemma}[Factorization]
\label{lem:kim-factor}
For $K(\cdot) \in \mathcal{K}$, let $P := U_{\mathsf{L}}U_{\mathsf{M}}$ and $Q := (U_{\mathsf{L}\cap BC}U_{\mathsf{M}})^\dagger U_{BC}$. Then $\frac{\dd}{\dd t}\bigl(P^\dagger U Q^\dagger\bigr) = -i P^\dagger D_{W(t)}(t) Q^\dagger$. Consequently
\begin{equation}
\label{eq:kim-factor}
  \norm{U(t)}_{\mathsf{L}} \le 1 + \int_0^t \sum_{Z\in\mathcal{W}} \norm{D_{k_Z(s)}(s)}_{\mathsf{L}}\,\dd s .
\end{equation}
\end{lemma}

\begin{proof}
By~\eqref{eq:kim-split}, $P' = -i(K_{\mathsf{L}} + K_{\mathsf{M}})P$ and $(Q^\dagger)' = iU_{BC}^\dagger W U_{\mathsf{L}\cap BC}U_{\mathsf{M}} = i\tau_t(W)Q^\dagger$. Hence
\[
  (P^\dagger U Q^\dagger)' = P^\dagger\bigl[i(K_{\mathsf{L}}+K_{\mathsf{M}}) - iK\bigr]UQ^\dagger + iP^\dagger U\tau_t(W)Q^\dagger = -iP^\dagger D_W Q^\dagger .
\]
Integrate from $0$, where $P^\dagger UQ^\dagger = \Id$. Then $U(t) = P(t)\bigl[\Id - i\int_0^t P^\dagger D_W Q^\dagger\bigr]Q(t)$. Here $P$ and $P^\dagger$ are products of unitaries in $\mathfrak{A}_{\mathsf{L}}$ and $\mathfrak{A}_{\mathsf{M}}$, and $Q, Q^\dagger \in \mathfrak{A}_{BC}$. \Cref{lem:kim-ordered}(b) and linearity of $X \mapsto D_X$ give~\eqref{eq:kim-factor}.
\end{proof}

\begin{lemma}[Ordered-norm Lieb--Robinson bound; Kim's Lemma~1, generalized]
\label{lem:kim-lr}
Let $a = a(D,d,r_H)$ be the per-step constant defined in the proof. Fix $v_0 := a e^2$ (any larger value also works) and set
\begin{equation}
\label{eq:kim-v-mu}
  v := v_0(1 + \kappa), \qquad \mu := \frac{2 + L_\kappa}{r_H}, \qquad\text{so that}\qquad \kappa\, e^{\mu r_H} = e^2(1+\kappa).
\end{equation}
Then for $K(\cdot)\in\mathcal{K}$, $Z \in \mathcal{W}$, $X \in \mathfrak{A}_Z$ and $t \ge 0$,
\begin{equation}
\label{eq:kim-lr}
  \norm{D_X(t)}_{\mathsf{L}} \le C_0\,\opnorm{X}\, G(t)\, \min\bigl\{1,\; vt\,e^{vt - \mu d_Z}\bigr\}.
\end{equation}
\end{lemma}

\begin{proof}
\emph{Evolution identity.} For a fixed operator $X \in \mathfrak{A}_{BC}$, differentiate $s \mapsto U(t,s)D_X(s)$, using $\partial_s U(t,s) = iU(t,s)K(s)$ and $\partial_s\tau_s(X) = i\tau_s([K_{BC}(s),X])$. Since $D_X(0) = 0$, this gives
\begin{equation}
\label{eq:kim-iter}
  D_X(t) = -i\int_0^t U(t,s)\Bigl[D_{[X,K_{BC}(s)]}(s) + [X, K(s) - K_{BC}(s)]\,U(s)\Bigr]\dd s,
\end{equation}
together with the product rule
\begin{equation}
\label{eq:kim-product}
  D_{X_1X_2}(s) = X_1 D_{X_2}(s) + D_{X_1}(s)\,\tau_s(X_2).
\end{equation}

\emph{Local expansion.} An operator $O$ supported on a set $Y$ of diameter at most $r_H$ expands in a product basis of single-site unitaries (e.g.\ clock-and-shift) as $O = \sum_\alpha c_\alpha \bigotimes_{y\in Y}u_{\alpha,y}$. Each $\abs{c_\alpha}$ is at most $\opnorm{O}$, and there are at most $d^{2(2r_H+1)^D}$ terms. So $\sum_\alpha\abs{c_\alpha} \le C_b\opnorm{O}$. Telescoping~\eqref{eq:kim-product} writes $D_{\otimes_y u_y}$ as a sum of $\abs{Y}$ terms $P\,D_{u_y}\,R$. In each term, $P$ is a product of single-site unitaries and $R = \tau_s(\cdot)$ is a unitary in $\mathfrak{A}_{BC}$.

\emph{One step.} Let $u$ be a single-site unitary at an \emph{active site} $x \in F$. The arbitrary terms commute with $u$, since $x \notin A \cup C'$. Hence
\[
  [u, K_{BC}(s)] = \sum_{Y\ni x,\ Y\subseteq BC} [u, k_Y(s)], \qquad [u, K(s)-K_{BC}(s)] = \sum_{Y\ni x,\ Y\cap A\neq\emptyset}[u,k_Y(s)].
\]
Terms of the second kind lie in $\mathfrak{A}_{\mathsf{L}}$, by the remark after \Cref{ass:kim-geometry}. Insert the first sum into $D_{[u,K_{BC}]}$ and expand by the local expansion. This produces new single-site factors $D_{u'}$ at sites $x' \in Y$, with $\dist(x,x') \le r_H$, and total coefficient at most $a\kappa$, where $a := 2C_b(2r_H+1)^D$.

\emph{Iteration and stopping.} Expand $X$ itself first; this costs $C_b\abs{Z}\opnorm{X}$. Then iterate~\eqref{eq:kim-iter} on every factor $D_{u}$ whose active site lies in $F$. A branch \emph{stops} in two ways:
\begin{itemize}
  \item it produces a commutator term with $K - K_{BC}$, which happens only if the current term meets $A$;
  \item it lands on a site $x' \in C \setminus F$. There we expand $D_{u'} = u'U(s) - U(s)\tau_s(u')$ exactly and stop. In Kim's case $C\setminus F = \emptyset$, so this rule never applies.
\end{itemize}
A stopped branch at step $n$ has the form
\[
  U(t,s_1)P_1U(s_1,s_2)P_2\cdots P_n\,U(s_n)\,R, \qquad t \ge s_1 \ge \dots \ge s_n \ge 0.
\]
Here the $P_j$ are products of single-site unitaries, possibly multiplied by the $\mathfrak{A}_{\mathsf{L}}$-operator of the stopping commutator, which is expanded in the same way. $R$ is a unitary in $\mathfrak{A}_{BC}$.
Move each $P_j$ to the far left, using $U'P_j = P_j(P_j^\dagger U'P_j)$ for every propagator $U'$ to the left of the insertion. This replaces those propagators by evolutions of conjugated Hamiltonians, which stay in $\mathcal{K}$. The time intervals $[s_1,t],[s_2,s_1],\dots,[0,s_n]$ partition $[0,t]$, so the product of propagators is \emph{one} evolution in $\mathcal{K}$ over $[0,t]$. By \Cref{lem:kim-ordered}(b), each stopped branch therefore contributes at most $2\,G(t)$ times its coefficient, whatever $n$ is.
After $N$ steps, the unexpanded remainder is bounded in the same way by $2C_b\abs{Z}\opnorm{X}\,G(t)(a\kappa t)^N/N!$, which tends to $0$.

\emph{Counting.} Each step moves the active site by at most $r_H$, and stopping requires reaching $\Lambda\setminus F$ (or a term meeting $A$). So a branch stopping at step $n$ has $n r_H \ge d_Z$. The time-ordered integrals give $t^n/n!$, so
\[
  \norm{D_X(t)}_{\mathsf{L}} \le 2C_b\abs{Z}\opnorm{X}\,G(t)\!\!\sum_{n\ge \max(1,\,d_Z/r_H)}\!\!\frac{(a\kappa t)^n}{n!}
  \le 2C_b\abs{Z}\opnorm{X}\,G(t)\,e^{-\mu d_Z}\bigl(e^{a\kappa e^{\mu r_H}t} - 1\bigr).
\]
By~\eqref{eq:kim-v-mu}, $a\kappa e^{\mu r_H} = ae^2(1+\kappa) \le v$. Using $e^x - 1 \le xe^x$ gives the second branch of~\eqref{eq:kim-lr}. The first branch comes from bounding the two terms of $D_X(t)$ directly after the local expansion of $X$. Set $C_0 := 2C_b(2r_H+1)^D$.
\end{proof}

\begin{remark}
\label{rem:kim-v0}
In~\cite{Kim2026}, $v_0$ is ``a sufficiently large numerical constant''. The proof shows that $v_0 \ge a e^2$ suffices. Here $a$ bounds the coefficient sum of one commutator step per unit $\kappa$.
The midpoint case differs from Kim's Lemma~1 in two ways. Branches also stop on reaching $C\setminus F$. And the ordered norm uses the smaller left region $\mathsf{L}$, so that $U_{\mathsf{M}}$ may be moved across. As a result, neither $K_A$ nor $K_{C'}$ ever enters a commutator, and their size is irrelevant.
\end{remark}

\begin{proposition}[Growth bounds]
\label{prop:kim-growth}
Under \Cref{ass:kim-geometry}, for all $t \in \R$:
\begin{enumerate}[label=\textup{(\alph*)}]
  \item $\displaystyle \log\norm{e^{-itK}}_{\mathsf{L}} \le \log G(\abs{t}) \le C_0\sum_{Z\in\mathcal{W}}\kappa_Z\,\min\bigl\{\abs{t},\; v t^2 e^{v\abs{t} - \mu d_Z}\bigr\}$.
  \item In Kim's case ($\mathsf{L} = A\cup B$), also $\log G(\abs{t}) \le C_1\kappa_{\partial A}\abs{t}$, where $\kappa_{\partial A} := \sum_{Z\in\mathcal{Z},\,Z\cap A\ne\emptyset}\kappa_Z \le \kappa\,\abs{\partial^{\mathrm{in}}_{r_H}A}$.
  \item (Difference estimate.) For $K(\cdot)\in\mathcal{K}$ and $t \ge 0$, let $U_0(t) := U_{\mathsf{L}}(t)\,U_{\mathsf{L}\cap BC}(t)^\dagger\,U_{BC}(t)$ and $I_0(t) := C_0\sum_{Z\in\mathcal{W}}\kappa_Z\int_0^{t}\min\{1, vse^{vs-\mu d_Z}\}\dd s$. Then
  \[
    \norm{U(t) - U_0(t)}_{\mathsf{L}} \le e^{I_0(t)} - 1 .
  \]
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Combine~\eqref{eq:kim-factor} with~\eqref{eq:kim-lr}, and take the supremum over $\mathcal{K}$. This gives $G(t) \le 1 + \int_0^t \alpha(s)G(s)\,\dd s$, with $\alpha(s) := C_0\sum_{Z\in\mathcal{W}}\kappa_Z\min\{1, vse^{vs-\mu d_Z}\}$. Gronwall's inequality gives $\log G(t) \le \int_0^t\alpha$. Then use $\int_0^t vse^{vs}\,\dd s \le vt^2e^{vt}$. For $t < 0$, use $-K \in \mathcal{K}$.
(b) Write $K = K_A + K_{BC} + W_A$, where $W_A := \sum_{Z\cap A\ne\emptyset}k_Z$. By (H2) these terms meet $A$ and $B$ only. Pass to the interaction picture: $U = U_AU_{BC}V$ with $V' = -i\widetilde W_A V$ and $\widetilde W_A := (U_AU_{BC})^\dagger W_A(U_AU_{BC})$.
Expand each $k_Z$ in single-site products; each is a product of an $A$-part and a $BC$-part. Conjugation by $U_AU_{BC}$ and multiplication preserve this product form, because $A$-parts commute with $BC$-parts. So the $n$-th Dyson term of $V$ is a sum of products $L R$ with $L \in \mathfrak{A}_A$ and $R \in \mathfrak{A}_{BC}$, of total coefficient at most $(C_b\kappa_{\partial A}t)^n/n!$.
Finally $U_A$ multiplies the $L$'s, and $U_{BC}$ commutes with them and multiplies the $R$'s. Hence $\norm{U(t)}_{A:C|B} \le e^{C_b\kappa_{\partial A}t}$ uniformly over $\mathcal{K}$.
For the bound on $\kappa_{\partial A}$: by (H1) every such $Z$ also meets $F \subseteq \Lambda\setminus A$, and $\diam Z \le r_H$. So each site of $Z\cap A$ lies in $\partial^{\mathrm{in}}_{r_H}A$. Charge $\kappa_Z$ to one such site and use~\eqref{eq:kim-kappa}.
(c) With $P, Q$ as in \Cref{lem:kim-factor}, $PQ = U_0$, so $U - U_0 = P\,(P^\dagger UQ^\dagger - \Id)\,Q$. By \Cref{lem:kim-factor}, \Cref{lem:kim-lr} and (a), $\norm{P^\dagger UQ^\dagger - \Id}_{\mathsf{L}} \le \int_0^t \alpha(s)G(s)\,\dd s \le \int_0^t\alpha(s)e^{I_0(s)}\dd s = e^{I_0(t)} - 1$, where $I_0 = \int_0^t\alpha$. \Cref{lem:kim-ordered}(b) removes $P$ and $Q$.
\end{proof}

\subsection{Consequences}
\label{sec:kim-consequences}

\begin{lemma}[Kernel integral]
\label{lem:kim-kernel}
There is a numerical constant $C_2$ such that, for $v \ge 1$ and $\mu, d \ge 0$,
\[
  \int_{\R}\frac{\pi}{\sinh^2(\pi t)}\,\min\bigl\{\abs{t},\; vt^2e^{v\abs{t}-\mu d}\bigr\}\dd t \le C_2\, v\, e^{-\mu d/(4v)} .
\]
\end{lemma}

\begin{proof}
Let $T := \mu d/(2v)$, so that $vT - \mu d = -vT$.

Suppose first $T \ge 1$. On $\abs{t}\le T$, the integrand is at most $(\pi t^2/\sinh^2\pi t)\,ve^{-vT}$, and $\int_{\R}\pi t^2/\sinh^2(\pi t)\,\dd t < \infty$. On $\abs{t} > T$, the integrand is at most $C\abs{t}e^{-2\pi\abs{t}}$, whose integral is at most $C'e^{-T}$. So the total is at most $C''ve^{-T}$, using $v \ge 1$.

Suppose next $T < 1$. Use $vt^2e^{v\abs{t}}$ on $\abs{t} \le 1/v$, which contributes at most $2e$. Use $\abs{t}$ elsewhere, which contributes at most $(2/\pi)\log v + C$. So the total is at most $C(1+\log v) \le C'v \le C'e^{1/2}ve^{-T/2}$.

In both cases the bound is at most $C_2ve^{-T/2}$.
\end{proof}

\begin{theorem}[Markov bounds with arbitrary terminal interactions]
\label{thm:kim-midpoint}
Assume \Cref{ass:kim-geometry} and $\kappa > 0$, and let $c := 1/(4r_Hv_0)$. Then
\begin{equation}
\label{eq:kim-midpoint}
  E(K) \le \eps_{\mathcal{W}} := M\,(1+\kappa)\sum_{Z\in\mathcal{W}}\kappa_Z\Bigl(\frac{\kappa}{1+\kappa}\Bigr)^{c\,d_Z}.
\end{equation}
Consequently:
\begin{enumerate}[label=\textup{(\roman*)}]
  \item $F^\star - F^\star_{A:C|B} \le \eps_{\mathcal{W}}$;
  \item $I(A:C|B)_\rho \le D(\rho\Vert\gamma) + \eps_{\mathcal{W}}$ for every state $\rho$, in particular $I(A:C|B)_\gamma \le \eps_{\mathcal{W}}$;
  \item the amplitude comparison~\eqref{eq:kim-amplitude} holds with $E(K)$ replaced by $\eps_{\mathcal{W}}$.
\end{enumerate}
The bound does not depend on $K_A$ or $K_{C\setminus F}$, and it carries no extra system-size prefactor beyond the sum over crossing supports in~\eqref{eq:kim-midpoint}.
\end{theorem}

\begin{proof}
By \Cref{lem:kim-ordered}(c) and \Cref{prop:kim-growth}(a),
\[
  \log\norm{e^{-itK}}_{A:C|B} \le C_0\sum_{Z\in\mathcal{W}}\kappa_Z\min\bigl\{\abs{t},\ vt^2e^{v\abs{t}-\mu d_Z}\bigr\}.
\]
Apply \Cref{lem:kim-kernel} term by term. Finally,
\[
  \frac{\mu}{v} = \frac{2 + L_\kappa}{r_Hv_0(1+\kappa)} \ge \frac{L_\kappa}{r_Hv_0},
\]
because $2 + L_\kappa \ge (1+\kappa)L_\kappa$ is equivalent to $\kappa L_\kappa \le 2$. Hence $v e^{-\mu d/(4v)} \le v_0(1+\kappa)\,(\kappa/(1+\kappa))^{c d}$, with $M := C_0C_2v_0$. Items (i)--(iii) follow from \Cref{prop:kim-analytic}, \Cref{lem:kim-med}, and \Cref{cor:kim-amplitude}.
\end{proof}

\begin{corollary}[One-leaf MED with arbitrary exterior]
\label{cor:kim-oneleaf}
Let $\Lambda = A \sqcup R$, where the \emph{leaf} $A$ is surrounded by a collar $B \subseteq R$. Put $C := R \setminus B$, and choose a cut of $B$ so that the midpoint case of \Cref{ass:kim-geometry} holds.
Let $\mu_{AB}$ and $\mu_R$ be density matrices with the same marginal $\mu_{B}$; they need not have a joint extension. Let $\mu(K)$ denote the energy of $K$ assigned by support: terms inside $A \cup B$ are evaluated in $\mu_{AB}$, and all other terms in $\mu_R$. Then
\begin{equation}
\label{eq:kim-oneleaf}
  S(\mu_R) + S(\mu_{AB}) - S(\mu_{B}) - \mu(K) \le \log Z(K) + \eps_{\mathcal{W}}.
\end{equation}
This holds for arbitrary interactions inside $A$ and inside $R \setminus B$; only the bounded terms crossing the cut enter $\eps_{\mathcal{W}}$.
\end{corollary}

\begin{proof}
With $\omega_{AB} = \mu_{AB}$ and $\omega_{BC} = \mu_R$, the left side of~\eqref{eq:kim-oneleaf} minus $\log Z(K)$ equals $F^\star - F_{A:C|B}(\omega_{AB},\omega_{BC})$. Now apply \Cref{thm:kim-midpoint}(i).
\end{proof}

\Cref{cor:kim-oneleaf} is the one-leaf input of the star construction in \Cref{sec:separability}, where it is iterated over the leaves $A_1,\dots,A_p$ with pairwise disjoint collars $B_1,\dots,B_p$. Each step adds a Hermitian field supported on a collar $B_i$. For every later leaf $A_j$, the support $B_i$ is disjoint from $A_j \cup B_j$, so it lies entirely in $C\setminus F = \Lambda\setminus(A_j\cup B_j)$ for the application to $A_j$. The field is then an admissible arbitrary term $K_{C'}$ in \Cref{ass:kim-geometry}, and it leaves the bounded-term data $(\mathcal{Z},\kappa_Z)$, the cut, and hence $\eps_{\mathcal{W}}$ for leaf $A_j$ unchanged.

\begin{theorem}[Global Markov property at every temperature~\cite{Kim2026}]
\label{thm:kim-global}
Let the lattice be a box, $\Lambda = \prod_{\ell=1}^D\{1,\dots,L_\ell\}$, so that $\ell^1$ distances are realized by nearest-neighbour paths inside $\Lambda$. Let $K = \beta H$, where $H$ is finite-range with range $r_H$ and local strength $J$ as in \Cref{sec:setup-lattice}, and let $\kappa = \beta J > 0$. Let $\Lambda = A\sqcup B\sqcup C$ with $r := \dist(A,C)$, and let $c = 1/(4r_Hv_0)$. There is $M = M(D,d,r_H)$ such that:
\begin{enumerate}[label=\textup{(\alph*)}]
  \item if $r > r_H$, then $F^\star - F^\star_{A:C|B} \le M(1+\beta J)\abs{\partial A}\bigl(\tfrac{\beta J}{1+\beta J}\bigr)^{c r}$;
  \item for every state $\rho$ and every $r \ge 1$, $I(A:C|B)_\rho \le D(\rho\Vert\gamma) + M(1+\beta J)\abs{\partial A}\bigl(\tfrac{\beta J}{1+\beta J}\bigr)^{c r}$;
  \item in particular, $I(A:C|B)_\gamma \le M(1+\beta J)\abs{\partial A}\bigl(\tfrac{\beta J}{1+\beta J}\bigr)^{c r}$.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{(a)} Use Kim's case ($F = B\cup C$, $\mathsf{L} = A\cup B$). First absorb \emph{all} terms of $K$ supported in $A$ into $K_A$ (bounded or not). Every remaining term then meets $F$, so (H1) holds with $\mathcal{Z}$ the remaining supports. Since $r > r_H$, (H2) holds, and (H3) is automatic in this case. Here $\mathcal{W}$ consists of the terms meeting $B$ and $C$, and $d_Z = \dist(Z,A)$. Each $Z\in\mathcal{W}$ contains some $y\in C$ with $\dist(Z,A) \ge \dist(y,A) - r_H$, and each site lies in at most $C_3$ supports.

A site of $A$ closest to $y \notin A$ lies in $\partial A$. Write $\eta := \mu - 1/r_H = (1+L_\kappa)/r_H$, so that $e^{-\mu\,\dist(y,A)} \le e^{-\eta r}e^{-\dist(x,y)/r_H}$ for that closest site $x$. Hence
\[
  \sum_{Z\in\mathcal{W}}e^{-\mu d_Z} \le C_3e^{\mu r_H}\sum_{y\in C}e^{-\mu\,\dist(y,A)} \le C_3e^{\mu r_H}e^{-\eta r}\sum_{x\in\partial A}\sum_{y\in\Lambda}e^{-\dist(x,y)/r_H} \le C_4\,e^{\mu r_H}\abs{\partial A}\,e^{-\eta r}.
\]
With $\kappa_Z \le \kappa$ and $\kappa e^{\mu r_H} = e^2(1+\kappa) \le v$, \Cref{prop:kim-growth}(a) gives $\log\norm{e^{-itK}}_{A:C|B} \le C_5\abs{\partial A}(vt)^2e^{v\abs{t}-\eta r}$. \Cref{prop:kim-growth}(b) gives $\log\norm{e^{-itK}}_{A:C|B} \le C_1\kappa_{\partial A}\abs{t}$. On the box, a shortest nearest-neighbour path from $x \in \partial^{\mathrm{in}}_{r_H}A$ to $\Lambda\setminus A$ stays in $\Lambda$ and leaves $A$ through a site of $\partial A$. Hence $\abs{\partial^{\mathrm{in}}_{r_H}A} \le (2r_H+1)^D\abs{\partial A}$ and $\kappa_{\partial A} \le C\kappa\abs{\partial A}$. Let $T := \eta r/(2v)$.

\emph{Case $T \ge 1$.} Split the integral $E(K)$ at $\abs{t} = T$. The quadratic bound gives at most $C\abs{\partial A}v^2e^{-vT} \le C'\abs{\partial A}ve^{-T/2}$, since $v, T \ge 1$. The linear bound gives at most $C\kappa_{\partial A}e^{-T} \le C'\abs{\partial A}ve^{-T/2}$.

\emph{Case $T < 1$.} Use the trial state $\tau := \omega_A\otimes\omega_{BC}$ for a consistent pair, where $\omega_A := \Tr_B\omega_{AB}$. By subadditivity, $S(\omega_{AB}) - S(\omega_B) \le S(\omega_A)$. Only terms meeting $A$ have different energies, provided they are placed in $K_L$. Hence
\[
  F^\star - F_{A:C|B}(\omega_{AB},\omega_{BC}) \le F(\tau) - F_{A:C|B}(\omega_{AB},\omega_{BC}) \le 2\kappa_{\partial A} \le C\abs{\partial A}ve^{-T/2}.
\]

In both cases $F^\star - F^\star_{A:C|B} \le C\abs{\partial A}\,v_0(1+\kappa)\,e^{-\eta r/(4v)}$. Finally, $\eta/v \ge L_\kappa/(r_Hv_0)$, because $1 + L_\kappa \ge (1+\kappa)L_\kappa$ is equivalent to $\kappa L_\kappa \le 1$. This gives (a).

\emph{(b)} If $r > r_H$, combine (a) with~\eqref{eq:kim-cmi-from-gap}. If $r \le r_H$, use $I(A:C|B)_\rho \le I(A:BC)_\rho$ (chain rule) and the variational principle with the trial state $\rho_A\otimes\rho_{BC}$:
\begin{align*}
  I(A:BC)_\rho &= S(\rho_A)+S(\rho_{BC})-S(\rho) \le (\rho_A\otimes\rho_{BC})(K) - F^\star - S(\rho)\\
  &= D(\rho\Vert\gamma) + \bigl[(\rho_A\otimes\rho_{BC})(K) - \rho(K)\bigr].
\end{align*}
Only terms meeting both $A$ and $\Lambda\setminus A$ contribute to the bracket. So the bracket is at most twice the sum of $\beta\opnorm{h_Z}$ over those terms, which is at most $C\kappa\abs{\partial A}$. Since $cr \le cr_H \le 1$, we have $(1+\kappa)(\kappa/(1+\kappa))^{cr} \ge \kappa$, and (b) follows after enlarging $M$.
\emph{(c)} Take $\rho = \gamma$ in (b).
\end{proof}

\begin{remark}[Temperature dependence; relation to the literature]
\label{rem:kim-temperature}
The decay rate in \Cref{thm:kim-midpoint,thm:kim-global} is $cL_{\beta J} = c\log(1 + 1/(\beta J))$. At low temperature this is about $c/(\beta J)$, so the Markov length grows at most linearly in $\beta$. This is the $\beta$-dependence carried through Litmus Test~L2. \Cref{thm:kim-global} is~\cite[Theorems~1--3]{Kim2026}; the argument above follows Kim's proof, with the explicit choices recorded in \Cref{rem:kim-v0}. \Cref{thm:kim-midpoint} and \Cref{cor:kim-oneleaf} are the arbitrary-exterior forms used in \Cref{sec:separability,sec:modular}. They are stated through crossing supports and do not use $\partial A$. So they apply on any finite $\Lambda \subset \Z^D$, including notched cores and grids. The box hypothesis in \Cref{thm:kim-global} is needed only for the boundary count in terms of $\abs{\partial A}$. (On $\Lambda = \{0,2\}\subset\Z$ with $H = -JZ_0Z_2$, the nearest-neighbour boundary of $A = \{0\}$ is empty, yet $I(A:C) > 0$.) In two dimensions, the exponential decay of conditional mutual information at every fixed temperature, for cuts admitting a one-dimensional ordering, was also obtained independently by Nishikawa and Kuwahara~\cite{NishikawaKuwahara2026}.
\end{remark}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and/or steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author stands behind every claim in this paper and assumes full responsibility for its correctness.

\newcommand{\etalchar}[1]{$^{#1}$}

\end{document}